\documentclass[11pt]{amsart}
\usepackage{fullpage}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools,booktabs}
\usepackage{algorithm}
\usepackage[noend]{algpseudocode}
\usepackage{xcolor,tikz}
\definecolor{CiteRose}{RGB}{158,55,76}
\definecolor{figblue}{RGB}{0,68,136}
\definecolor{figrose}{RGB}{187,85,102}
\definecolor{figcharcoal}{RGB}{40,40,40}
\usepackage[colorlinks=true,citecolor=CiteRose,linkcolor=figblue,urlcolor=figblue,pdftitle={A subquadratic approximation scheme for planar two-terminal unreliability}]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\defeq}{:=}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\Var}{Var}
\newcommand{\softO}{\widetilde O}
\crefname{algorithm}{algorithm}{algorithms}
\Crefname{algorithm}{Algorithm}{Algorithms}
\makeatletter
\providecommand*{\theHALG@line}{}
\renewcommand*{\theHALG@line}{\thealgorithm.\arabic{ALG@line}}
\makeatother
\title[Planar two-terminal unreliability]{A subquadratic approximation scheme for planar two-terminal unreliability}
\begin{document}
\begin{abstract}
We give a fully polynomial randomised approximation scheme for the probability that two arbitrary vertices of an undirected planar multigraph are disconnected after independent edge failures.
In terms of the vertex count $|V|$, the input bit length $N_{\mathrm{in}}$, the relative error $\varepsilon$, and the failure probability $\delta$, the algorithm runs in worst-case bit time $\softO(N_{\mathrm{in}}+|V|^{2-c}\varepsilon^{-2}\log(1/\delta))$ for an absolute constant $c>0$, handling arbitrary terminal faces and improving upon the $\softO(|E|+|V|^2\varepsilon^{-2})$ running time known for general undirected two-terminal reliability (Feng, Fu, and Guo, 2026).
Selecting a canonical separating cycle in the planar dual annulus reduces disconnection to ordinary connection events in a two-sheeted cover.
We estimate planar connection probabilities in subquadratic time by cancelling low-order fluctuations along spliced medial percolation contours, and we recombine long and short segments of a separating cycle across random periodic height cuts by retaining a single open component.
\end{abstract}
\maketitle

\section{Introduction}

Computing the probability that two terminals remain connected or become disconnected in a network subject to random edge failures is one of Valiant's original $\mathsf{\#P}$-complete counting problems~\cite{Val79}, and exact computation remains $\mathsf{\#P}$-complete even on planar graphs of maximum degree three~\cite{Pro86}.
Let $G=(V,E)$ be an undirected planar multigraph with two distinct terminals $s,t\in V$.
Independently for each edge $e\in E$, delete $e$ with rational failure probability $p_e\in[0,1]$, and retain $e$ with probability $1-p_e$.
We seek a relative-error approximation to the two-terminal unreliability
\begin{align*}
 U \defeq \Pr[s\nleftrightarrow t].
\end{align*}
Throughout the paper, $\log_2$ denotes the base-$2$ logarithm and $\ln$ the natural logarithm.
Whenever $0<U<1$, we let $H\defeq -\log_2 U$.

On general undirected graphs, Feng, Fu, and Guo~\cite[Theorem~2]{FFG26} recently gave a fully polynomial randomised approximation scheme (FPRAS) for the complementary two-terminal reliability $1-U=\Pr[s\leftrightarrow t]$ running in time $\softO(|E|+|V|^2\varepsilon^{-2})$, while showing that approximating two-terminal unreliability $U$ on general undirected graphs is $\mathsf{\#BIS}$-hard~\cite[Theorem~3]{FFG26}.
Approximating $1-U$ and subtracting from $1$ loses all relative accuracy whenever $U$ is small.
To see the obstacle on a concrete example, consider two terminals $s$ and $t$ joined by $r$ parallel edges, each failing independently with probability $1/2$.
Here $U=2^{-r}$, so a $1/100$ relative estimate of $1-U=1-2^{-r}$ carries an additive error of order $1/100$, exceeding $U$ by an exponential factor.
Direct Monte Carlo sampling of the disconnection indicator $\mathbf{1}\{s\nleftrightarrow t\}$ likewise requires $\Theta(U^{-1}\varepsilon^{-2})$ trials for relative error $\varepsilon$.
On planar graphs, if $s$ and $t$ happen to share a face, planar duality immediately turns $s$-$t$ disconnection into a single two-terminal connection query in the dual graph, which~\cite[Theorem~2]{FFG26} solves in quadratic time $\softO(|V|^2\varepsilon^{-2})$.
When $s$ and $t$ lie in distinct faces, duality yields a separating-cycle event rather than a two-terminal connection query, and even when $s$ and $t$ share a face no subquadratic dependence on $|V|$ was previously known.

Let $N_{\mathrm{in}}$ denote the bit length of the input, counting the binary numerators and denominators of $p_e$ for every parallel edge.
In asymptotic running-time bounds, $\softO(\cdot)$ suppresses polylogarithmic factors in $|V|$, $N_{\mathrm{in}}$, $1/\varepsilon$, and $1/\delta$.

\begin{theorem}\label{thm:main}
There is an absolute constant $c>0$ such that for every undirected planar multigraph $G=(V,E)$ with distinct terminals $s,t\in V$, rational edge failure probabilities $(p_e)_{e\in E}$, and parameters $0<\varepsilon,\delta<1/4$, \Cref{alg:main} amplified by the median of $O(\log(1/\delta))$ independent runs returns an estimate $\widehat U$ satisfying
\begin{align*}
 \Pr\bigl[(1-\varepsilon)U\le \widehat U\le (1+\varepsilon)U\bigr] \ge 1-\delta
\end{align*}
in worst-case bit time $\softO(N_{\mathrm{in}}+|V|^{2-c}\varepsilon^{-2}\log(1/\delta))$.
The terminals $s$ and $t$ need not share a face.
\end{theorem}

We note several features and caveats of \Cref{thm:main} immediately.
First, the exponent saving $c$ is purely asymptotic.
In terms of the subquadratic saving $c_0>0$ obtained for single-source planar connection probabilities in \Cref{thm:stream}, we may take
\begin{align*}
 &\gamma \defeq \frac{c_0}{32}, &
 &\chi \defeq \frac{\gamma}{40}, &
 &c \defeq \frac{\chi}{16} = \frac{c_0}{20480},
\end{align*}
where $c_0$ itself is very small because it rests on a high-order variance-cancellation expansion in \Cref{thm:additive}.
In contrast, the dependence on $1/\varepsilon$ is quadratic up to logarithmic factors.

Second, the algorithm decides the deterministic cases $U=0$ and $U=1$ exactly.
When $0<U<1$, it outputs $\widehat U$ using a binary mantissa and a signed integer binary exponent.
If an explicit fixed-point binary expansion is required instead, writing it out adds at most $O(N_{\mathrm{in}}+\log(1/\varepsilon))$ bits on any successful estimate, because simultaneous failure of all edges with $p_e>0$ gives a positive lower bound on $U$ of bit length $O(N_{\mathrm{in}})$.

\subsection{Proof overview: canonical separating cycles and random annulus cuts}

To illustrate the geometric reduction without routine generality, consider first the uniform case $p_e=1/2$ after combining parallel primal edges and removing primal loops, so the reduced planar dual multigraph $G^*$ has size $n=O(|V|)$.
Declare a dual edge \emph{open} whenever its primal edge fails.
Embed $G$ on the sphere and remove a small open disc inside each of the two dual faces corresponding to $s$ and $t$, turning the sphere into an annulus.
Then $s$ and $t$ are disconnected in $G$ if and only if the open dual subgraph contains a simple cycle separating the two punctures, an event we denote by $F$, so that $U=\Pr[F]$.

When $s$ and $t$ lie in distinct faces, one naturally tries to cut the dual annulus open along a simple arc $J$ from one puncture to the other.
Every separating cycle must cross $J$ an odd number of times, but in planar percolation a typical open separating cycle wiggles across a fixed cut $J$ many times back and forth.
Summing connection probabilities over all crossing edges on $J$ would therefore overcount configurations by their number of crossings, while testing each of the $O(n)$ dual edges globally one by one would spend $\Omega(n)$ global connection calls and exceed quadratic time.

We prevent overcounting by fixing edge priorities in advance and selecting a \emph{canonical} separating cycle $C_*$ on $F$ before any cut is chosen, namely the fundamental cycle of the first open chord whose fundamental cycle in the open minimum spanning forest separates the punctures (\Cref{sec:probe}).
Assign each dual edge $e$ a parity sign $z_e\in\{0,1\}$ recording whether $e$ crosses a fixed simple primal $s$-$t$ path, and form the two-sheeted double cover $\widetilde G$ of the dual annulus.
Two facts connect $\{e\in C_*\}$ to ordinary percolation on $\widetilde G$ with independent sheet copies:
\begin{enumerate}
\item By a conditional negative-association induction (\Cref{lem:twin}, building on van den Berg, H\"aggstr\"om, and Kahn~\cite{BHK06}), connecting the two lifts $v^0,v^1$ of any vertex in the independent double cover has probability at most $2U$.
In particular, if $A_e$ denotes the event in $\widetilde G\setminus\{e^0,e^1\}$ that the opposite-sheet endpoints of $e$ connect, then $p_e\Pr[A_e]\le 2U$ (\eqref{eq:probe}).
\item Running Prim's minimum-spanning-tree exploration from the two endpoints of $e$ on opposite sheets couples the independent double cover off $e$ onto the physical dual configuration with $e$ open, and maps every preimage of $\{e\in C_*\}$ into $A_e$ (\Cref{lem:prim}).
\end{enumerate}
Consequently, importance sampling on $A_e$ for a single edge $e$ yields an unbiased weighted configuration for $\{e\in C_*\}$ whose second moment is $O(U^2)$.

To avoid paying for all $O(n)$ candidate edges separately, let
\begin{align*}
 C \defeq \min_{\text{essential }\gamma}\sum_{e\in\gamma}\lceil -\log_2 p_e\rceil \ge H
\end{align*}
denote the minimum integer logarithmic cycle capacity, and branch into three regimes according to $H=-\log_2 U$ and $C$:
\begin{itemize}
\item \emph{Small height ($H\le b_0\approx n^{0.49}$, \Cref{sec:low}).}
Applying the Lipton--Tarjan planar separator theorem recursively (\Cref{lem:separator}), every separating cycle meets the $O(\sqrt m)$-vertex separator of the highest recursion node of size $m$ containing it.
Testing each separator-incident edge down to probability scale $2^{-b_0}$ via our general-graph probability-layered explorer (\Cref{thm:ordinary}) takes $\softO(m b_0)$ work per edge, summing to $\softO(n^{3/2}b_0)=\softO(n^{1.99})$ across the separator recursion.
\item \emph{Large minimum cycle capacity ($H>b_0$ and $C\ge n^{1-\gamma}$, \Cref{sec:high}).}
Shortest-path potentials give an integral periodic height function of period $C$ around the annulus whose jump across each edge is at most $\lceil -\log_2 p_e\rceil$.
A uniformly random level cut crosses each edge $e$ with probability at most $\lceil -\log_2 p_e\rceil/C$, so with constant probability at most $\softO(n/C)=\softO(n^\gamma)$ high-probability (``short'') edges lie on the cut and at most one low-probability (``long'') edge on the cut is open (\Cref{lem:capture}).
The $\softO(n^\gamma)$ short edges are tested directly in the double cover.
When no short cut edge lies on $C_*$ and a single long cut edge $e_i$ is open, $C_*\setminus\{e_i\}$ is a single open path across the cut-open disc $D$ between matching boundary endpoints, whose connection probabilities for all $i$ simultaneously are estimated within a constant factor in $\softO(n^{2-c_0})$ time (\Cref{lem:diagonal}).
\item \emph{Intermediate height and small capacity ($n^{0.49}\le H\le C<n^{1-\gamma}$, \Cref{sec:chart,sec:geometry}).}
Here edge capacities alone are too small to control crossings: when $p_e=1/2$ everywhere and $H=\Theta(\sqrt n)$, a cut crosses $\Omega(\sqrt n)$ edges of probability $1/2$.
Instead, \Cref{thm:chart} builds a periodic height function $f$ of period $P=H-\softO(\sqrt H)$ from double-cover \emph{path} connection probabilities, ensuring that any open simple path advancing by $z$ in height has probability at most $n^{O(1)}2^{-z}+2^{-3H/2}$.
We slice the annulus at three parallel level arcs $\tau-a,\tau,\tau+a$ for a random offset $\tau\bmod P$ and half-width $a=\lceil n^\chi\rceil$, forming a thin strip $T$ around the central cut $J$ (\Cref{sec:geometry}).
Because the height variation of $C_*$ around the annulus is $P+o(a)$ in conditional expectation, with high probability $C_*$ makes \emph{one} long forward traversal across the cut-open disc $D$ from $\tau$ to $\tau+P$, while all its remaining local wiggles across $J$ stay trapped inside $T$ (\Cref{lem:offset}).
Removing a small planar separator $S$ inside $T$ breaks $T\setminus S$ into pieces of size $O(h)=O(n^{3\chi})$ (\Cref{lem:volume}), arranging all candidate port pairs $(L_i,R_j)$ along $J$ into $O(h)$ boundary-matching lists (\Cref{lem:lists}) of total proposal mass $\sum_{i,j}A_{ij}K_{ij}=O(h^2 U)$ (\Cref{lem:mass}).
Because independent samples for the long disc connection in $D$ and the short strip connection in $T\setminus S$ overlap inside $T\cap D$, \Cref{lem:join} splices them into an exact product configuration by retaining from the disc sample \emph{only} the open disc component of $L_i$ (together with its closed disc boundary) and taking all remaining edges from the strip sample (\Cref{fig:join}).
\end{itemize}
Finally, in both random-cut regimes a single cut $\omega$ recognises only a subset $D_\omega\subseteq F$ of separating configurations, weighting each configuration $y\in F$ by an unknown recognition probability $p(y)=\Pr_\omega[y\in D_\omega]$.
Rather than computing $p(y)$, \Cref{lem:repeat} tests fresh independent cuts on the sampled configuration $y$ until one recognises $y$, capped at $m_0=O(\log(1/\varepsilon))$ trials.
Multiplying the weight by this truncated waiting time cancels $p(y)$ to within relative bias $O(\varepsilon)$ at only polylogarithmic overhead in $1/\varepsilon$.

\subsection{Proof overview: subquadratic planar connection probabilities}

The annulus reductions build on two algorithmic engines for ordinary connection probabilities $q_v=\Pr[s\leftrightarrow v]$ under a product edge measure $\mu$:
\begin{itemize}
\item \emph{Probability-layered exploration in general graphs (\Cref{thm:ordinary}, \Cref{sec:ordinary}).}
On any graph of size $h=2+|V|+|E|$, deferring vertices across descending dyadic probability layers via Poisson branching (\Cref{alg:ord-layer}) and bounding conditional tail excursions via an inequality of Blanc-Renaudie~\cite{BR26} (\eqref{eq:glue}) resolves all vertices with $q_v\ge 2^{-H_0}$ in time $\softO(h\min\{h,1+H_0\})$.
It also supplies bounded-weight rejection trials, conditional configuration draws, and, by periodically restarting from a virtual source, coarse height profiles of $-\log_2 q_v$.
\item \emph{Subquadratic single-source sweep in plane graphs (\Cref{thm:stream}, \Cref{sec:stream}).}
On a plane graph of size $n$, \Cref{thm:stream} produces nonnegative weights $W_v$ for \emph{all} targets $v$ simultaneously, however small $q_v$ may be, together with one recovered configuration at a subsequently chosen target, in expected time $\softO(n^{2-c_0})$ with $\E[W_v]\in[(1-\nu)q_v,q_v]$ and $\E[W_v^2]=O(q_v^2)$.
\end{itemize}

To save a power of the graph size $n$ in \Cref{thm:stream}, we first save a power of the inverse accuracy on small planar subgraphs and then convert that precision saving into a size saving across four stages (\Cref{sec:additive,sec:relative,sec:prepared,sec:stream}):
\begin{enumerate}
\item \emph{Sub-$\varepsilon^{-2}$ unbiased additive estimation (\Cref{thm:additive}, \Cref{sec:additive}).}
For a Boolean function $f$ of the connectivity partition of $r$ marked vertices in a plane graph of size $h$, expanding $\E[f]$ to order $k_{\mathrm{A}}=10^8$ by martingale differences over $k_{\mathrm{A}}$ independent sample banks of size $B$ cancels all lower-order fluctuations, reducing the variance to $O(h^{2k_{\mathrm{A}}}B^{-k_{\mathrm{A}}})$ (\Cref{lem:add-variance}).
Evaluating all $B^{k_{\mathrm{A}}}$ tuples directly would cost $\Omega(B^{k_{\mathrm{A}}})$ work and erase the gain.
Instead, we draw one pilot configuration $T\sim\mu$, splice its medial percolation circles into a single closed curve $\gamma$ along a wire spanning tree, and order the edges along $\gamma$.
Among any $k_{\mathrm{A}}$ intervals of this order, planarity of the circle-piece incidence graph ensures that two intervals are enclosed in disjoint connected switch sets $P,Q$ having only $O(1)$ medial passages between them in $T$ (\Cref{lem:add-order}), and size-biased concentration implies $\E[2^{O(N_{T'}(P,Q))}]=h^{O(1)}$ on fresh configurations $T'$ (\Cref{lem:add-mgf}).
Grouping one bank by its polynomially many noncrossing boundary pairings allows two banks to be summed together in $\softO(h^{O(1)}B)$ expected time, yielding total work $\softO(h^{C_{\mathrm{A}}}x^{-(2-\delta_{\mathrm{A}})})$ for variance $x^2$, where $\delta_{\mathrm{A}}=3/(2k_{\mathrm{A}})>0$.
\item \emph{Sub-$\eta^{-2}$ relative scalar estimation (\Cref{prop:rel-scalar}, \Cref{sec:relative}).}
Directly calling an additive estimator at precision $\eta q$ is infeasible when $q=\Pr[s\leftrightarrow t]$ is exponentially small.
After factoring out compulsory low-probability ``jump'' edges (\Cref{lem:rel-jumps}), we slice the graph by coarse log-probability levels into layers of crossing probability $\approx \eta^g$, sample $D=\Theta(h^{O(1)}\eta^{-2/3})$ crossing configurations per layer, and form a three-colour, seven-term inclusion--exclusion estimator (\Cref{lem:rel-seven}) that cancels first- and second-order layer errors.
Discarding configurations with more than $K=O(1)$ crossing components compresses interfaces to bounded-size partition states, whose one- and two-layer gap transitions are evaluated by \Cref{thm:additive} in total time $\softO(h^{C_0}\eta^{-s_0})$ with $s_0=2-\delta_{\mathrm{A}}/40<2$ (\Cref{lem:rel-transfer}).
\item \emph{Prepared pair sampling in subquadratic time (\Cref{thm:prepared}, \Cref{sec:prepared}).}
Multi-level telescoping turns \Cref{prop:rel-scalar} into an unbiased nonnegative scalar estimator of relative variance $u^2$ costing $\softO(h^C u^{-s_0})$.
For configuration sampling on a subgraph of size $h$, after $\softO(h^C)$ preparation we cut the subgraph at narrow height interfaces $X_i$ of size $O(h^\beta)$ spaced by $w=\lceil h^a\rceil$.
Across $k=O(h/w)$ small layers of size $h_i\le h^\theta$, we draw only \emph{one} conditional configuration per layer via \Cref{thm:ordinary} (costing $\sum_i h_i^2\le h^{1+\theta}\ll h^2$) while estimating its scalar normaliser to relative variance $O(1/k)$ in time $\softO(k h^{\theta C_0}k^{s_0/2})\ll h^2$ because $1+s_0/2<2$.
Adding a small intermediate reward at every interface port ensures that prefixes with tiny continuation probability terminate cleanly with bounded probe cost and satisfy the second-moment bound $\E[Z^2 f(Y)]\le O(q)\E[Z f(Y)]$ against \emph{every} nonnegative test $f$ (\Cref{lem:prep-moments}).
\item \emph{Global single-source sweep and boundary pairs (\Cref{thm:stream} in \Cref{sec:stream}, and \Cref{lem:diagonal} in \Cref{sec:diagonal}).}
In a plane graph of size $n$, a coarse height profile from \Cref{thm:ordinary} locates narrow cuts spaced by $W=\lceil N^a\rceil$.
Short arms between jumps are estimated by the scalar part of \Cref{thm:prepared}, small pieces are crossed using prepared pair samplers, and the $O(N/D)$ large pieces are crossed by probability-layered explorations with a unique entry-vertex rule based on Menger's theorem (\Cref{lem:st-good,lem:st-var}).
Finally, \Cref{lem:diagonal} upgrades single-source rows to all matching boundary pairs $(a_i,b_i)$ on a disc in $O(\log^2 n)$ virtual-source calls by exploiting the $2\times 2$ total nonnegativity $K_{il}K_{jk}\le K_{ik}K_{jl}$ ($i<j$, $k<l$) of planar disc connection probabilities.
\end{enumerate}

\subsection{Organisation of the paper}

\Cref{sec:probe} sets up planar duality, the double-cover reduction (\Cref{lem:twin,lem:prim}), and the shared conventions for weighted configurations and ideal-to-executable trace coupling (\Cref{lem:ideal-complete}).
\Cref{sec:ordinary,sec:additive,sec:relative,sec:prepared,sec:stream} develop the connection-sampling hierarchy in logical dependency order, culminating in \Cref{thm:stream}, and \Cref{sec:diagonal} proves the disc boundary-diagonal lemma (\Cref{lem:diagonal}).
\Cref{sec:regimes,sec:cuts,sec:chart,sec:geometry,sec:assembly} apply these tools to the three unreliability regimes and complete the bit-complexity proof of \Cref{thm:main}.
Readers interested primarily in the outer topological reduction may read \Cref{sec:probe} followed directly by \Cref{sec:diagonal,sec:regimes,sec:cuts,sec:chart,sec:geometry,sec:assembly}.
\Cref{tab:roadmap} summarises the principal milestones.

\begin{table}[tbp]
\centering
\caption{Logical spine of the algorithm and its principal estimates.}\label{tab:roadmap}
\begin{tabular}{@{}lll@{}}
\toprule
Milestone & Main statement & Section \\
\midrule
Double-cover reduction for a canonical-cycle edge & \Cref{lem:twin,lem:prim} & \Cref{sec:probe} \\
Measure completion and trace-coupling contract & \Cref{lem:ideal-complete} & \Cref{sec:probe} \\
\midrule
Probability-layered exploration and coarse heights & \Cref{thm:ordinary} & \Cref{sec:ordinary} \\
Sub-$\varepsilon^{-2}$ unbiased additive planar estimator & \Cref{thm:additive} & \Cref{sec:additive} \\
Sub-$\eta^{-2}$ relative scalar planar pair estimator & \Cref{prop:rel-scalar} & \Cref{sec:relative} \\
Subquadratic prepared pair sampler against tests & \Cref{thm:prepared} & \Cref{sec:prepared} \\
Subquadratic single-source planar sweep & \Cref{thm:stream} & \Cref{sec:stream} \\
\midrule
Simultaneous ordered boundary pairs on a disc & \Cref{lem:diagonal} & \Cref{sec:diagonal} \\
Small-height planar separator estimator & \Cref{lem:separator} & \Cref{sec:regimes} \\
Geometric cut correction and large capacity & \Cref{lem:repeat,lem:capture} & \Cref{sec:cuts} \\
Periodic height function from path probabilities & \Cref{thm:chart} & \Cref{sec:chart} \\
Strip-and-disc open-component splicing & \Cref{lem:offset,lem:mass,lem:join} & \Cref{sec:geometry} \\
Complete FPRAS and bit-complexity accounting & \Cref{alg:main} and \Cref{thm:main} & \Cref{sec:assembly} \\
\bottomrule
\end{tabular}
\end{table}

\section{From two-terminal disconnection to double-cover connection}\label{sec:probe}

In this section we pass to the planar dual annulus, choose a canonical separating cycle $C_*$ by a rule independent of any subsequent geometric cut, and reduce importance sampling on $\{e\in C_*\}$ for a prescribed edge $e$ to an ordinary two-terminal connection event in an independent two-sheeted cover (\Cref{lem:twin,lem:prim}).
We also record the measure-completion and trace-coupling conventions (\Cref{lem:ideal-complete}) used throughout our sampling algorithms.

Throughout the paper we use two classical correlation inequalities for independent bond percolation: Harris's inequality~\cite{Har60} (positive association of increasing events under a product distribution) and the van den Berg--Kesten inequality~\cite{BK85}, which bounds the probability of the disjoint occurrence $A\circ B$ of two increasing events (existence of disjoint sets of open edges witnessing $A$ and $B$, respectively) by $\Pr[A\circ B]\le \Pr[A]\Pr[B]$.

\subsection{Planar duality and the two-sheeted cover}

Starting from the input planar multigraph $G=(V,E)$ with terminals $s,t\in V$ and failure probabilities $p_e\in[0,1]$, we first bundle parallel edges between the same pair of endpoints into a single edge whose failure probability is the product of the constituent failure probabilities, and we discard primal loops.
We next delete every primal edge with $p_e=1$ (which fails deterministically) and contract every primal edge with $p_e=0$ (which survives deterministically), discarding any loops created by contraction.
If $s$ and $t$ lie in different connected components of the remaining graph even when all remaining edges survive, then $U=1$ and we return $1$.
If $s$ and $t$ have been identified by contracting zero-failure edges, then $U=0$ and we return $0$.
Otherwise, restrict to the common connected component of $s$ and $t$.
At this stage the primal graph is simple, connected, and planar on at most $|V|$ vertices, so it has at most $3|V|-6$ edges, and every remaining edge has $p_e\in(0,1)$.

Embed this reduced primal graph on the sphere and construct its planar dual multigraph.
Remove a small open disc inside the dual vertex (primal face) corresponding to $s$ and another inside the dual vertex corresponding to $t$, choosing both punctures disjoint from the dual drawing so that the remaining surface is a closed annulus.
Declare a dual edge $e$ \emph{open} when its underlying primal edge fails, so dual edges are open independently with open probabilities $p_e\in(0,1)$.
Define the event
\begin{align*}
 F \defeq \{\text{the open dual subgraph contains a simple cycle separating the two punctures}\}.
\end{align*}
Here dual loops and pairs of parallel dual edges count as simple cycles of lengths $1$ and $2$, respectively.

We check that $\Pr[F]=U$.
On the one hand, by the Jordan curve theorem on the sphere, any simple dual cycle separating the punctures $s$ and $t$ consists entirely of failed primal edges and blocks every primal $s$-$t$ path, so $F$ implies $s\nleftrightarrow t$.
On the other hand, whenever $s\nleftrightarrow t$ in the primal, let $S_0\subset V$ be the set of primal vertices reachable from $s$ by surviving primal edges, so $s\in S_0$ and $t\notin S_0$.
Every primal edge in the cut $\partial S_0$ between $S_0$ and $V\setminus S_0$ has failed, so its dual edge set $(\partial S_0)^*$ is completely open.
Walking around any primal face (dual vertex) enters and leaves $S_0$ an equal number of times, so $(\partial S_0)^*$ has even degree at every dual vertex and therefore decomposes into edge-disjoint simple dual cycles.
Moreover, $(\partial S_0)^*$ has odd intersection with a fixed simple primal $s$-$t$ path $P_{st}$ (which exists because the reduced primal graph is connected), so at least one simple cycle in the decomposition also has odd intersection with $P_{st}$ and hence separates the two punctures.
Consequently, $\Pr[F]=U$.

Assign each dual edge $e$ the parity sign $z_e\in\{0,1\}$ equal to $1$ if $e$ crosses the fixed simple primal $s$-$t$ path $P_{st}$ and $0$ otherwise.
Because $P_{st}$ runs from one puncture to the other across the annulus, a simple dual cycle separates the punctures if and only if the sum of $z_e$ modulo $2$ along its edges is odd.
We call such cycles \emph{odd} (or \emph{essential}).
Finally, replace each dual vertex of degree greater than $3$ inside a small vertex disc disjoint from $P_{st}$ by a plane binary tree of degree at most $3$ whose internal tree edges are deterministically open ($p_e=1$) and carry sign $z_e=0$.
Contracting these internal tree edges recovers the original dual multigraph, so this degree reduction preserves planarity, open cycle parities, and the event $F$.
Let $G^*=(V^*,E^*)$ denote the resulting bounded-degree dual multigraph in the annulus, and let
\begin{align*}
 n \defeq 2 + |V^*| + |E^*| = O(|V|).
\end{align*}

From $G^*$ we form the \emph{double cover} $\widetilde G$, which has vertex set $\{v^0,v^1 : v\in V^*\}$ and, for each edge $e=uv\in E^*$, two lifted copies $e^0=u^0 v^{z_e}$ and $e^1=u^1 v^{1\oplus z_e}$ (where $\oplus$ denotes addition modulo $2$).
Geometrically, $\widetilde G$ embeds without crossings in the double-sheeted annulus obtained by wrapping twice around the original annulus across the slit $P_{st}$.
We compare two probability distributions on $\widetilde G$:
\begin{itemize}
\item Under the \emph{paired distribution}, $e^0$ and $e^1$ share a single Bernoulli state of open probability $p_e$, independently across $e\in E^*$.
\item Under the \emph{independent distribution}, all lifted edges $\{e^0,e^1 : e\in E^*\}$ are mutually independent, with $e^0$ and $e^1$ each open with probability $p_e$.
\end{itemize}

\begin{lemma}\label{lem:twin}
In the independent double cover $\widetilde G$, for every vertex $v\in V^*$, the probability that $v^0$ and $v^1$ are connected by an open path is at most $2U$.
The same bound holds in the double cover of any subgraph of $G^*$ with inherited signs.
\end{lemma}
\begin{proof}
We bound the twin-disconnection probability under the independent distribution from below by the square of the twin-disconnection probability under the paired distribution, proceeding by induction on $|E^*|$ across all signed multigraphs.

Fix $v\in V^*$, and let $d$ and $d'$ denote the probabilities that $v^0\nleftrightarrow v^1$ under the paired and independent distributions, respectively.
We prove $d'\ge d^2$ by induction on $|E^*|$.
If no edge is incident to $v$, then $v^0$ and $v^1$ are isolated, so $d'=1=d^2$.
If $e$ is a positive loop ($z_e=0$) at $v$, its lifts $v^0 v^0$ and $v^1 v^1$ cannot affect connectivity between $v^0$ and $v^1$, so deleting $e$ leaves $d$ and $d'$ unchanged.
If $e$ is a negative loop ($z_e=1$) at $v$, its two lifts are parallel edges between $v^0$ and $v^1$.
Disconnection requires the single state of $e$ to be closed in the paired model and both independent copies to be closed in the independent model, multiplying $d$ by $1-p_e$ and $d'$ by $(1-p_e)^2$, so $d'\ge d^2$ follows from the inductive hypothesis on $G^*\setminus\{e\}$.

Suppose now that $e=vu$ is a non-loop edge incident to $v$ ($u\ne v$).
For $i,j\in\{0,1\}$, let $z_{ij}$ be the probability of $\{v^0\nleftrightarrow v^1\}$ in the independent cover when the states of $(e^0,e^1)$ are fixed to $(i,j)$.
Interchanging the two sheets globally swaps $e^0$ and $e^1$ while preserving $\{v^0\nleftrightarrow v^1\}$, so $z_{10}=z_{01}$.
We claim that
\begin{align}
 z_{00}z_{11} \le z_{10}z_{01}. \label{eq:twin-logconcave}
\end{align}
To see \eqref{eq:twin-logconcave}, assume $z_{00}>0$ (otherwise the left-hand side is zero) and condition the independent cover of $G^*\setminus\{e\}$ on the event $E_0\defeq \{v^0\nleftrightarrow v^1\}$, which has probability $z_{00}$.
Let $C(v^0)$ and $C(v^1)$ denote the open clusters of $v^0$ and $v^1$ in $\widetilde G\setminus\{e^0,e^1\}$.
Opening $e^0=v^0 u^{z_e}$ alone preserves disconnection precisely when $u^{z_e}\notin C(v^1)$, so $z_{10}/z_{00}=\Pr[u^{z_e}\notin C(v^1)\mid E_0]$.
Opening $e^1=v^1 u^{1\oplus z_e}$ alone preserves disconnection precisely when $u^{1\oplus z_e}\notin C(v^0)$, so $z_{01}/z_{00}=\Pr[u^{1\oplus z_e}\notin C(v^0)\mid E_0]$.
Opening both $e^0$ and $e^1$ preserves disconnection only if both conditions hold simultaneously.
The events $\{u^{z_e}\notin C(v^1)\}$ and $\{u^{1\oplus z_e}\notin C(v^0)\}$ are decreasing tests of the two disjoint conditioned clusters $C(v^1)$ and $C(v^0)$, respectively.
By the conditional negative-association inequality of van den Berg, H\"aggstr\"om, and Kahn~\cite[Theorem~1.4]{BHK06}, their conditional covariance given $E_0$ is nonpositive:
\begin{align*}
 \frac{z_{11}}{z_{00}}
 &\le \Pr\bigl[u^{z_e}\notin C(v^1),\ u^{1\oplus z_e}\notin C(v^0)\,\big|\,E_0\bigr] \\
 &\le \Pr\bigl[u^{z_e}\notin C(v^1)\,\big|\,E_0\bigr]\Pr\bigl[u^{1\oplus z_e}\notin C(v^0)\,\big|\,E_0\bigr]
 = \frac{z_{10}z_{01}}{z_{00}^2},
\end{align*}
which yields \eqref{eq:twin-logconcave}.

Let $d_0$ and $d_1$ denote the paired disconnection probabilities on $G^*$ with $e$ deleted and present, respectively.
Deleting $e$ gives $z_{00}\ge d_0^2$ by induction.
When both copies of $e=vu$ are open, if $z_e=1$ we first swap the labels $u^0$ and $u^1$ at $u$ (flipping the signs of all edges incident to $u$, which makes $z_e=0$ without altering either cover distribution) and then contract $e$, identifying $u^0$ with $v^0$ and $u^1$ with $v^1$.
Applying the inductive hypothesis to the contracted signed multigraph $G^*/e$ gives $z_{11}\ge d_1^2$.
Combining \eqref{eq:twin-logconcave} (which gives $z_{01}\ge \sqrt{z_{00}z_{11}}$) with $z_{00}\ge d_0^2$ and $z_{11}\ge d_1^2$, we obtain
\begin{align*}
 d'
 &= (1-p_e)^2 z_{00} + 2p_e(1-p_e)z_{01} + p_e^2 z_{11} \\
 &\ge \bigl((1-p_e)\sqrt{z_{00}} + p_e\sqrt{z_{11}}\bigr)^2 \\
 &\ge \bigl((1-p_e)d_0 + p_e d_1\bigr)^2
 = d^2.
\end{align*}
This completes the induction.

Finally, any open path from $v^0$ to $v^1$ under the paired distribution projects to an open closed walk of odd sign sum in $G^*$, which contains an odd simple cycle, so $1-d\le \Pr[F]=U$.
Using $d'\ge d^2$, we conclude that
\begin{align*}
 \Pr_{\mathrm{ind}}[v^0\leftrightarrow v^1]
 = 1-d' \le 1-d^2 = (1-d)(1+d) \le 2(1-d) \le 2U.
\end{align*}
Deleting edges from $G^*$ monotonically decreases $\Pr_{\mathrm{ind}}[v^0\leftrightarrow v^1]$, giving the same upper bound $2U$ on any subgraph with inherited signs.
\end{proof}

\subsection{Canonical separating cycle and Prim's coupling}

Fix a total priority order on $E^*$.
Given an open configuration on $G^*$, let $T_*$ be the minimum-priority spanning forest of its open subgraph.
An open edge $f\notin T_*$ is a \emph{chord}, and adding $f$ to $T_*$ creates a unique simple cycle in $T_*\cup\{f\}$, its \emph{fundamental cycle}.
Because the fundamental cycles of the open chords generate the $\mathbb F_2$-cycle space of the open subgraph, the event $F$ holds if and only if at least one open chord has an odd fundamental cycle.
On $F$, let $C_*$ be the fundamental cycle of the highest-priority (first in the fixed order) open chord whose fundamental cycle is odd.
Computing $T_*$, testing chord parities by tree-root potentials, and extracting $C_*$ takes $\softO(n)$ time.
We orient $C_*$ so that it winds once around the annulus in the positive direction across $P_{st}$.

For each candidate edge $e=uv\in E^*$ that is not a positive loop, define an event $A_e$ on the independent double cover $\widetilde G\setminus\{e^0,e^1\}$ as follows:
for a non-loop $e=uv$, let
\begin{align*}
 A_e \defeq \{u^0 \leftrightarrow v^{1\oplus z_e} \text{ in } \widetilde G\setminus\{e^0,e^1\}\},
\end{align*}
and for a negative loop ($u=v$ and $z_e=1$) let $A_e$ be the sure event (since $u^0=v^{1\oplus 1}$ trivially).
Positive loops ($u=v$ and $z_e=0$) can never lie on a simple odd cycle and are skipped.
Let $Q_e\defeq \Pr[A_e]$.
In the modified model on $G^*$ where $e$ is forced deterministically open ($p_e'=1$), the event $A_e$ together with the forced open lifts $e^0=u^0 v^{z_e}$ and $e^1=u^1 v^{1\oplus z_e}$ connects $u^0$ to $v^{1\oplus z_e}$ and thence via $e^1$ to $u^1$.
Applying \Cref{lem:twin} to this $e$-forced model (whose separating-cycle probability is $\Pr[F\mid e\text{ open}]$) and multiplying by $p_e$ yields
\begin{align}
 p_e Q_e \le 2p_e\Pr[F\mid e\text{ open}] = 2\Pr[F,\ e\text{ open}] \le 2U. \label{eq:probe}
\end{align}

To test whether $e\in C_*$ after sampling $A_e$, we must also recover a full physical configuration on $G^*$ with the exact product distribution off $e$.
The next lemma supplies this projection via Prim's minimum-spanning-tree exploration.

\begin{lemma}\label{lem:prim}
For every edge $e=uv\in E^*$ that is not a positive loop, there is a deterministic $\softO(n)$-time map $\Pi_e$ from configurations on $\widetilde G\setminus\{e^0,e^1\}$ to configurations on $G^*$ with $e$ open such that:
\begin{enumerate}
\item[(a)] if $\widetilde Y$ has the independent cover distribution on $\widetilde G\setminus\{e^0,e^1\}$, then $\Pi_e(\widetilde Y)$ has the product distribution on $G^*$ conditioned on $\{e\text{ open}\}$, and
\item[(b)] for every configuration $\widetilde Y$ such that $e\in C_*(\Pi_e(\widetilde Y))$, the event $A_e$ holds on $\widetilde Y$.
\end{enumerate}
\end{lemma}
\begin{proof}
We construct $\Pi_e(\widetilde Y)$ by exploring from $u$ and $v$ on opposite sheets using Prim's priority rule, reading at most one lifted copy of each physical edge $f\ne e$, and then check that the defining odd cycle $C_*$ forces an open cross-tree edge certifying $A_e$.

If $e$ is a negative loop, $A_e$ is the sure event, and reading $f^0$ for every $f\in E^*\setminus\{e\}$ establishes both (a) and (b) immediately.
Assume henceforth that $u\ne v$.

To prove (a), initialise Prim's exploration on $G^*\setminus\{e\}$ with the two vertices $u$ and $v$ marked as reached and assigned the lifted representatives $u^{\sigma(u)}=u^0$ and $v^{\sigma(v)}=v^{1\oplus z_e}$ (so $\sigma(u)=0$ and $\sigma(v)=1\oplus z_e$).
At each step, consider all uninspected edges of $E^*\setminus\{e\}$ having \emph{exactly one} currently reached endpoint (the frontier edges).
If the frontier is nonempty, select its highest-priority edge $f=xy$ with $x$ reached and $y$ unreached, and inspect the unique lifted copy of $f$ in $\widetilde Y$ incident to $x^{\sigma(x)}$, namely $x^{\sigma(x)} y^{\sigma(x)\oplus z_f}$.
Assign that bit as the physical state of $f$ in $\Pi_e(\widetilde Y)$.
If it is open, mark $y$ as reached and assign $y$ the arriving representative $\sigma(y)\defeq \sigma(x)\oplus z_f$.
Any uninspected edge whose second endpoint becomes reached ceases to lie on the frontier and is deferred without being read during the tree exploration.
Once the frontier becomes empty, for every still-uninspected edge $f\in E^*\setminus\{e\}$, read one lifted copy of $f$ in $\widetilde Y$ (choosing the copy incident to $x^{\sigma(x)}$ at a reached endpoint $x$ according to a fixed tie-breaking rule whenever at least one endpoint of $f$ was reached, and $f^0$ otherwise) and copy that bit to $f$, finally setting $e$ open.
Because the choice of which lifted copy $f^0$ or $f^1$ to inspect is determined strictly before either copy of $f$ is revealed, the revealed bits are independent Bernoulli($p_f$) random variables for $f\in E^*\setminus\{e\}$, proving (a).

To prove (b), let $Y\defeq \Pi_e(\widetilde Y)$ and suppose $e\in C_*(Y)$.
During the frontier phase, the exploration executes Prim's minimum-spanning-tree algorithm from the contracted root $\{u,v\}$ on $(G^*/e, Y)$.
Consequently, the open edges accepted during the frontier phase form $T'\setminus\{e\}$, where $T'$ is the minimum-priority spanning tree of the open $Y$-component of $\{u,v\}$ when $e$ is promoted to top priority ahead of all other edges.
Deleting $e$ splits $T'$ into two vertex-disjoint open trees $T_u$ (rooted at $u$) and $T_v$ (rooted at $v$).
By construction of $\sigma$, every $x\in V(T_u)$ is connected to $u^0$ in $\widetilde Y$ by the lifted tree path of $T_u$ with $\sigma(x)=z(P_u(x))$, where $P_u(x)$ is the $u$-$x$ path in $T_u$ and $z(\cdot)$ denotes sign sum modulo $2$.
Similarly, every $y\in V(T_v)$ is connected to $v^{1\oplus z_e}$ in $\widetilde Y$ with $\sigma(y)=1\oplus z_e\oplus z(P_v(y))$.

Compare $T'$ with the original minimum spanning forest $T_*$ of $Y$ on the component of $\{u,v\}$:
\begin{itemize}
\item If $e\in T_*$, promoting an existing tree edge $e$ leaves the minimum spanning tree unchanged, so $T'=T_*$.
Let $f_*=xy\notin T_*$ be the defining open chord of $C_*(Y)$.
Since $e$ lies on the fundamental cycle $C_*(Y)$ of $f_*$ in $T_*$, the endpoints $x$ and $y$ lie in opposite components of $T'\setminus\{e\}$, say $x\in V(T_u)$ and $y\in V(T_v)$.
\item If $e\notin T_*$, then $e$ itself is an open chord of $T_*$.
Since $e\in C_*(Y)$ and each fundamental cycle contains only one chord outside $T_*$, $e$ must be the defining chord of $C_*(Y)$, so $C_*(Y)\setminus\{e\}$ is a path in $T_*$.
Promoting $e$ to top priority displaces the lowest-priority edge $f_*=xy$ on the cycle $C_*(Y)\setminus\{e\}$, giving $T'=(T_*\cup\{e\})\setminus\{f_*\}$, and again $x$ and $y$ lie in opposite components of $T'\setminus\{e\}$, say $x\in V(T_u)$ and $y\in V(T_v)$.
\end{itemize}
In both cases we have an open edge $f_*=xy\notin T'$ of $Y$ with $x\in V(T_u)$, $y\in V(T_v)$, and $C_*(Y)=\{e\}\cup P_u(x)\cup\{f_*\}\cup P_v(y)$.
Because $C_*(Y)$ is an odd cycle,
\begin{align*}
 z_e \oplus z(P_u(x)) \oplus z_{f_*} \oplus z(P_v(y)) = 1,
\end{align*}
which rearranges to
\begin{align*}
 \sigma(x) \oplus z_{f_*} = z(P_u(x)) \oplus z_{f_*} = 1 \oplus z_e \oplus z(P_v(y)) = \sigma(y).
\end{align*}
Since $f_*\notin T'$, $f_*$ was deferred when its second endpoint became reached and was inspected during the post-frontier phase at one of its two reached endpoints $x$ or $y$.
Because $\sigma(x)\oplus z_{f_*}=\sigma(y)$, the lifted copy of $f_*$ incident to $x^{\sigma(x)}$ and the lifted copy of $f_*$ incident to $y^{\sigma(y)}$ are \emph{the same lifted edge} $x^{\sigma(x)} y^{\sigma(y)}$ in $\widetilde G\setminus\{e^0,e^1\}$.
Because $f_*$ is open in $Y=\Pi_e(\widetilde Y)$, that lifted edge $x^{\sigma(x)} y^{\sigma(y)}$ is open in $\widetilde Y$.
Concatenating the open lifted path $u^0\leftrightarrow x^{\sigma(x)}$ in $T_u$, the open edge $x^{\sigma(x)} y^{\sigma(y)}$, and the open lifted path $y^{\sigma(y)}\leftrightarrow v^{1\oplus z_e}$ in $T_v$ certifies $A_e$ on $\widetilde Y$.
\end{proof}

Let $D_e\subseteq \{e\in C_*\}$ be any measurable event on configurations of $G^*$.
When such events $(D_e)_{e\in S}$ are pairwise disjoint across a candidate set $S\subseteq E^*$, we call them \emph{disjoint ownership events}.
By \Cref{lem:prim}, if $\mu_{\widetilde G\setminus e}$ denotes the independent cover distribution off $e$ and $\mu_{G^*}$ the physical product distribution on $G^*$, then for every nonnegative function $f$ on configurations of $G^*$,
\begin{align}
 p_e \int_{A_e} f(\Pi_e(\widetilde Y))\,\mathbf{1}\{\Pi_e(\widetilde Y)\in D_e\}\,d\mu_{\widetilde G\setminus e}(\widetilde Y)
 = \int_{D_e} f(Y)\,d\mu_{G^*}(Y). \label{eq:prim-pushforward}
\end{align}

\subsection{Weighted configurations, measure completion, and trace coupling}\label{sec:coupling-contract}

Before building our connection samplers, we fix a unified probabilistic contract separating moment bounds on idealised estimators from rare truncation, calibration, or roundoff discrepancies in finite executions.

Let $\Omega=\{0,1\}^E$ be the configuration space of a percolation graph with product measure $\mu$.
A \emph{weighted configuration} is a random pair $(W,Y)$ with scalar weight $W\ge 0$ and configuration $Y\in\Omega$ (when $W=0$, the choice of $Y$ is immaterial).
It represents the positive linear functional (its \emph{first-moment measure}) $f\mapsto \E[W f(Y)]$ on nonnegative functions $f\colon\Omega\to\mathbb R_{\ge 0}$, and its \emph{second-moment measure} is $f\mapsto \E[W^2 f(Y)]$.
More generally, when an algorithm maintains a finite list of weighted configurations $(w_1,Y_1),\dots,(w_r,Y_r)$ of total weight $W=\sum_{i=1}^r w_i$, electing a single configuration $Y=Y_I$ with $\Pr[I=i\mid (w_j,Y_j)_{j=1}^r]=w_i/W$ whenever $W>0$ produces a single pair $(W,Y)$ with the exact same first-moment measure $\E[W f(Y)]=\E[\sum_{i=1}^r w_i f(Y_i)]$.

Throughout \Cref{sec:ordinary,sec:prepared,sec:stream,sec:regimes,sec:cuts,sec:geometry}, an executable sampling algorithm may incur two distinct kinds of small imperfections:
\begin{enumerate}
\item A \emph{first-moment deficit}, where the expected measure $M(f)\defeq \E[W f(Y)]$ satisfies $M\le \mu_E$ (pointwise on $f\ge 0$, where $\mu_E\defeq \mu|_E$ is $\mu$ restricted to a target event $E$ of probability $q=\mu(E)$) with missing mass $\mu_E(1)-M(1)\le \nu q$.
Such a deficit contributes only a bounded relative bias $\le \nu$ to final expectations and never inflates second moments.
\item A \emph{trace-coupling error} of probability at most $\delta_{\mathrm{cpl}}$, arising when a preliminary calibration fails, an execution exceeds a deterministic polynomial time cap $T$, or finite-precision arithmetic flips a discrete sampling comparison along the execution trace of length $\le T$.
\end{enumerate}
Crucially, because $q$ (or $U$) may be exponentially small, we \emph{never} absorb a trace-coupling event of probability $\delta_{\mathrm{cpl}}$ into $\E[W^2]$ (where dividing $\delta_{\mathrm{cpl}}$ by $q^2$ would require exponentially small $\delta_{\mathrm{cpl}}$).
Instead, all moment bounds $\E[W]=q$ (or $\ge (1-\nu)q$) and $\E[W^2]=O(q^2)$ are established on an \emph{idealised process} in which failed preliminary calibrations are replaced by exact oracles prior to fresh production draws, time caps are omitted, and arithmetic is exact.
The executable procedure is coupled to this idealised process on a common probability space so that their outputs agree outside an event of probability at most $\delta_{\mathrm{cpl}}$ (up to relative roundoff in the final returned weight).
By Chebyshev's inequality on the idealised average followed by a union bound with the coupling discrepancy event, $\delta_{\mathrm{cpl}}$ adds directly to the overall failure probability $\delta$ without ever being divided by $q$ or $U$.

When an internal subroutine (such as \Cref{thm:ordinary,thm:prepared}) requires an \emph{exact} first-moment identity $\E[W f(Y)]=\mu_E(f)$ in its idealised process starting from an approximately unbiased or dominated measure, the following elementary completion lemma supplies it at negligible coupling cost.

\begin{lemma}\label{lem:ideal-complete}
Let $\mu_E=\mu|_E$ have total mass $q=\mu(E)>0$, and let $0<\xi<1/8$.
Suppose an executable procedure produces a nonnegative weighted configuration $(W_0,Y_0)$ whose first-moment measure $M_0(f)\defeq \E[W_0 f(Y_0)]$ satisfies either:
\begin{enumerate}
\item[(a)] $(1-\xi)\mu_E \le M_0 \le (1+\xi)\mu_E$ pointwise, in which case we set $W_1\defeq W_0/(1+\xi)$, or
\item[(b)] $M_0 \le \mu_E$ pointwise with missing mass $\mu_E(1)-M_0(1)\le 2\xi q$, in which case we set $W_1\defeq W_0$.
\end{enumerate}
Then $(W_1,Y_0)$ can be coupled to an idealised weighted configuration $(W,Y)$ satisfying $\Pr[(W,Y)\ne (W_1,Y_0)]\le \xi$, $\E[W f(Y)]=\mu_E(f)$ for all $f\ge 0$, and, for every $f\ge 0$,
\begin{align*}
 \E[W^2 f(Y)] &\le \E[W_1^2 f(Y_0)] + 8\xi q\,\mu_E(f) &&\text{in case \textup{(a)},}\\
 \E[W^2 f(Y)] &\le \E[W_1^2 f(Y_0)] + 6 q\,\mu_E(f) &&\text{in case \textup{(b)}.}
\end{align*}
Specialising to $f\equiv 1$ gives the same correction for nonnegative scalar estimators.
\end{lemma}
\begin{proof}
Let $M_1(f)\defeq \E[W_1 f(Y_0)]$ and define the missing measure $\Delta_M \defeq \mu_E - M_1$.
In case (a), $0\le \Delta_M \le \frac{2\xi}{1+\xi}\mu_E \le 2\xi\mu_E$, so $\Delta_M(1)\le 2\xi q$ and $\Delta_M(f)\le 2\xi\mu_E(f)$.
In case (b), $0\le \Delta_M \le \mu_E$ and $\Delta_M(1)\le 2\xi q$.
If $\Delta_M(1)=0$, take $(W,Y)=(W_1,Y_0)$.
Otherwise, independently of $(W_1,Y_0)$, flip a Bernoulli($\xi$) coin $J\in\{0,1\}$.
When $J=0$, set $(W,Y)\defeq (W_1,Y_0)$, so $(W,Y)$ differs from $(W_1,Y_0)$ with probability $\xi$.
When $J=1$, draw an independent configuration $Y'\sim \Delta_M/\Delta_M(1)$, form the two-item weighted list $\{(W_1,Y_0),\,(\Delta_M(1)/\xi, Y')\}$, set $W\defeq W_1+\Delta_M(1)/\xi$, and elect $Y\in\{Y_0,Y'\}$ proportionally to these two weights.

For any $f\ge 0$, conditioning on the two-item list gives
\begin{align*}
 \E[W f(Y)] = \E\bigl[W_1 f(Y_0) + J\cdot \tfrac{\Delta_M(1)}{\xi}f(Y')\bigr] = M_1(f) + \Delta_M(f) = \mu_E(f).
\end{align*}
Similarly, since electing proportionally from $\{(w_1,y_1),(w_2,y_2)\}$ gives conditional second-moment measure $(w_1+w_2)(w_1 f(y_1)+w_2 f(y_2))=w_1^2 f(y_1)+w_2^2 f(y_2)+w_1 w_2(f(y_1)+f(y_2))$, taking expectations using independence of $(W_1,Y_0)$, $J$, and $Y'$ yields
\begin{align*}
 \E[W^2 f(Y)]
 &= \E[W_1^2 f(Y_0)] + \xi\cdot \frac{\Delta_M(1)^2}{\xi^2}\cdot \frac{\Delta_M(f)}{\Delta_M(1)}
    + \xi\cdot \frac{\Delta_M(1)}{\xi}\Bigl(M_1(1)\frac{\Delta_M(f)}{\Delta_M(1)} + \Delta_M(1)\frac{M_1(f)}{\Delta_M(1)}\Bigr) \\
 &= \E[W_1^2 f(Y_0)] + \frac{\Delta_M(1)\Delta_M(f)}{\xi} + M_1(1)\Delta_M(f) + \Delta_M(1)M_1(f).
\end{align*}
Using $M_1\le \mu_E$, $M_1(1)\le q$, and $\Delta_M(1)\le 2\xi q$, the three added terms are bounded by $4\xi q\mu_E(f)+2\xi q\mu_E(f)+2\xi q\mu_E(f)=8\xi q\mu_E(f)$ in case (a), and by $2q\mu_E(f)+q\mu_E(f)+2\xi q\mu_E(f)\le 6q\mu_E(f)$ in case (b).
\end{proof}

\section{Probability-layered exploration in general graphs}\label{sec:ordinary}

In this section we study connection probabilities from a single source $s$ in an arbitrary (not necessarily planar) undirected graph $G=(V,E)$ with independent edge open probabilities $p_e\in[0,1]$ and product measure $\mu$.
By deferring newly reached vertices across descending dyadic probability thresholds in a Poisson branching exploration, the cost of resolving an entire probability layer is nearly linear in the graph size regardless of how many vertices belong to that layer.
Restarting this exploration periodically from a single virtual source yields coarse log-probability profiles in subquadratic time.

For each $x\in V$, let $F_x\defeq \{s\leftrightarrow x\}$ and $q_x\defeq \Pr[F_x]$.
We preprocess $G$ in linear time by deleting edges with $p_e=0$ and discarding vertices outside the positive-probability connected component of $s$ (returning weight $0$ at discarded vertices and restoring any unused edge states independently from $\mu$ whenever a full configuration is requested).
Let $h\defeq 2+|V|+|E|$.
Our variance analysis relies on an inequality of Blanc-Renaudie~\cite[Theorem~1]{BR26}: applied with origin $x$, target $s$, and any nonempty vertex subset $L\subseteq V$, it gives
\begin{align}
 \Pr[x\leftrightarrow L]\,\min_{v\in L} q_v \le q_x. \label{eq:glue}
\end{align}
Edges with $p_e=1$ are permitted in \eqref{eq:glue} by continuity as $p_e\uparrow 1$.

\begin{theorem}\label{thm:ordinary}
Let $G=(V,E)$ be an undirected graph of size $h=2+|V|+|E|$ with source $s\in V$, edge open probabilities $(p_e)_{e\in E}$, and parameters $0<\xi,\nu<1/4$.
\begin{enumerate}
\item[(a)] \emph{(Exact-depth layered resolution and sampling.)}
Let $H_0\ge 0$, possibly infinite, and set $K\defeq \min\{h,\lceil H_0\rceil+5\}$.
In deterministic worst-case time $\softO(hK)$ we can compute, with failure probability at most $\xi$, an ordered sequence of layers together with constant-factor scale estimates $g_x$ covering every vertex $x$ with $q_x\ge 2^{-H_0}$.
Given a valid layer sequence:
\begin{itemize}
\item one fresh production run takes expected time $\softO(hK)$ and produces nonnegative weights $W_x$ for all resolved vertices $x$, together with one recovered full configuration $Y_x$ at any subsequently chosen resolved vertex $x$, such that in the idealised process, for every nonnegative test $f\colon\{0,1\}^E\to\mathbb R_{\ge 0}$,
\begin{align*}
 \E[W_x f(Y_x)] = \int_{F_x} f\,d\mu
 \quad\text{and}\quad
 \E[W_x^2] \le 2q_x^2,
\end{align*}
\item for a specified resolved vertex $x$, a bounded trial produces $(Z,Y)$ in deterministic time $\softO(hK)$ coupling within error $\nu$ to an idealised pair satisfying $Z\in\{0,b_x\}$ with $2q_x\le b_x\le 64q_x$,
\begin{align}
 \E[Z f(Y)] = \int_{F_x} f\,d\mu
 \quad\text{and}\quad
 \E[Z^2 f(Y)] = b_x \int_{F_x} f\,d\mu \label{eq:ordinary-marked}
\end{align}
for all $f\ge 0$, and
\item an independent sample within total variation distance $\nu$ of the conditional distribution $\mu(\,\cdot\mid F_x)$ can be drawn in deterministic time $\softO(hK)$.
\end{itemize}
\item[(b)] \emph{(Epoch restarts for coarse log-probability profiles.)}
There is an absolute constant $c_{\mathrm{ep}}\ge 1$ such that for every integer block size $c_{\mathrm{ep}}\log_2(h+2)\le B_0\le h$ and every height cap $b\in[1,\infty]$, we can estimate $\min\{-\log_2 q_x, b\}$ simultaneously for all $x\in V$ to additive error $O((1+\min\{h,b\}/B_0)\log h)$ in deterministic time $\softO(h(B_0+1+\min\{h,b\}/B_0))$, with failure probability at most $\xi$.
In particular:
\begin{itemize}
\item taking $b=\infty$ estimates all $-\log_2 q_x$ to additive error $O((1+h/B_0)\log h)$ in time $\softO(hB_0+h^2/B_0)$, and
\item for any finite $b\ge 1$, taking $B_0=\min\{h,\lceil \sqrt b + c_{\mathrm{ep}}\log_2(h+2)\rceil\}$ (using part \textup{(a)} when $B_0=h$) estimates $\min\{-\log_2 q_x,b\}$ for all $x\in V$ to additive error $\softO(\sqrt b)$ in time $\softO(h\sqrt b)$.
\end{itemize}
\end{enumerate}
All $\softO(\cdot)$ bounds suppress polylogarithmic factors in $h$, $1/\xi$, and $1/\nu$.
\end{theorem}

\subsection{Bi-directed arc coupling and layer deferral}\label{sec:ord-defer}

Following the classical bi-directed reduction of Ball~\cite[Corollary~1]{Bal80}, replace each undirected edge $e=uv\in E$ by two opposite directed arcs $(u,v)$ and $(v,u)$, independently open with probability $p_e$.
Explore outward from $s$, inspecting an arc $(u,v)$ only from an already-reached tail $u$ to a currently unreached head $v$.
Assign the inspected arc state to the undirected edge $uv$, and after the exploration terminates, fill all uninspected undirected edges independently with their open probabilities $p_e$.
Because the decision to inspect $(u,v)$ precedes revealing its state and every edge leaving the final reached vertex set was tested closed, the resulting undirected configuration has distribution $\mu$ and its open cluster at $s$ coincides identically with the directed reached set.
Conversely, starting from an undirected configuration $Y\sim\mu$, exploring outward from $s$ in the same deterministic priority order, assigning each undirected edge bit to the first outward arc tested across it, and filling all remaining arcs independently produces the product directed-arc distribution while preserving $F_x$ for every $x$.
Furthermore, under the product directed-arc distribution, reversing the orientation of every arc preserves the measure and identifies directed reachability from a set $L$ to $x$ with directed (and hence undirected) reachability from $x$ to $L$.

We maintain a resolved vertex set $S\subseteq V$, initially $S=\{s\}$.
At each $v\in S$ we store a finite collection of weighted \emph{records}.
A record $r$ at $v$ consists of a privately barred vertex set $D(r)\subseteq V\setminus\{v\}$ (recording vertices already processed along the ancestor excursion that saved $r$) together with the arc bits exposed in the outgoing rows of $D(r)$, while all other directed arcs remain unexposed.
Initially $s$ holds a single record with $D=\varnothing$ and weight $1$.
Processing, or \emph{popping}, a reached vertex $u$ reveals its outgoing arcs to currently unbarred, unreached heads and appends newly reached heads to the exploration queue.
Given a completion of all unexposed arcs, an excursion launched from record $r$ at $v\in S$ pops $v$ and explores through $V\setminus(S\cup D(r))$.
For $x\notin S$, let $I^S_{v,x}(r)\in\{0,1\}$ indicate whether this excursion reaches $x$.

\begin{algorithm}[tb]
\caption{Installing a deferred layer of connection probabilities}\label{alg:ord-layer}
\begin{algorithmic}[1]
\Require Resolved set $S$, weighted records on $S$, new layer $L\subseteq V\setminus S$, and record weight $\lambda>0$
\Ensure Augmented record collection on $S\cup L$ and updated resolved set $S\cup L$
\For{each existing record $r$ at $v\in S$ of weight $w_r$}
    \State Draw $N_r\sim\operatorname{Poi}(w_r/\lambda)$ independently
    \For{$\ell=1,\ldots,N_r$}
        \State Start a fresh excursion at $v$ with barred set $D\gets D(r)$ and $r$'s exposed arc bits
        \While{the excursion queue of reached unprocessed vertices is nonempty}
            \State Pop a queued vertex $j$, preferring vertices outside $L$ (breaking ties in fixed order)
            \If{$j\in L$}
                \State Save a new record $r_j$ at $j$ of weight $\lambda$ storing the current barred set $D$ and exposed bits
            \EndIf
            \State Reveal $j$'s outgoing arcs to unreached heads outside $S\cup D$, enqueue newly reached heads, and set $D\gets D\cup\{j\}$
        \EndWhile
    \EndFor
\EndFor
\State \Return the union of all old and newly saved records together with $S\cup L$
\end{algorithmic}
\end{algorithm}

Because Line~6 of \Cref{alg:ord-layer} always exhausts queued vertices outside $L$ before popping any vertex in $L$, a single excursion splits into disjoint exploration segments: an initial segment before the first pop in $L$ (which exhausts everything reachable from $v$ inside $V\setminus(S\cup L\cup D(r))$), followed for each saved vertex $j\in L$ by the segment starting at the pop of $j$ and exhausting newly reachable vertices outside $S\cup L$ until the next pop in $L$.
Because every processed vertex is added permanently to $D$ for the remainder of the excursion, any target $x\notin S\cup L$ reached by the excursion is discovered in \emph{exactly one} segment.
On every full arc completion we therefore have the exact pointwise partition
\begin{align}
 I^S_{v,x}(r) = I^{S\cup L}_{v,x}(r) + \sum_{j\in L\text{ saved}} I^{S\cup L}_{j,x}(r_j), \label{eq:ord-refine}
\end{align}
where $r_j$ is the record saved immediately before popping $j$.
For $x\in L$, $I^S_{v,x}(r)$ simply equals the indicator that $x$ itself is saved during the excursion (at most once, since $x$ is barred once popped).
Crucially, the event that $r_j$ is saved depends only on the arc rows exposed in $D(r_j)$, leaving all remaining rows conditionally independent.
Consequently, \eqref{eq:ord-refine} may be multiplied by any nonnegative test $f$ of the full undirected configuration (coupled from $s$ along the chosen record's ancestry and completed independently elsewhere) and integrated in expectation.

For each $v\in S$, let $M_v$ denote the empirical weighted measure of records stored at $v$, of total weight $W_v\defeq \sum_{r\text{ at }v} w_r$.
For analysis, define the \emph{forecast} $A_x$ at any vertex $x\in V$ to equal $W_x$ once $x\in S$, and while $x\notin S$ to equal
\begin{align*}
 A_x \defeq \sum_{v\in S}\sum_{r\text{ at }v} w_r\,\E[I^S_{v,x}(r)\mid r].
\end{align*}
Initially $S=\{s\}$ with unit weight, so $A_x=q_x$.
In \Cref{alg:ord-layer}, each old record $r$ of weight $w_r$ is retained (accounting for the first term $I^{S\cup L}_{v,x}(r)$ of \eqref{eq:ord-refine}) and launches $\E[N_r]=w_r/\lambda$ independent excursions whose saved records carry weight $\lambda$ (accounting in expectation for the sum in \eqref{eq:ord-refine}).
Thus $(A_x)$ is a martingale across any sequence of layer installations, and the same martingale property holds when any fixed nonnegative configuration test $f$ is inserted inside the conditional expectation.
Once $x$ is resolved, electing one record at $x$ proportionally to weight and completing its unexposed arcs independently yields $\E[W_x f(Y_x)]=\int_{F_x} f\,d\mu$.

\subsection{Moment bounds for a layer launch}\label{sec:ord-moments}

Call a layer $L\subseteq V\setminus S$ \emph{valid at dyadic scale $\theta\in(0,1]$} if $q_j\ge \theta/4$ for every $j\in L$ and $q_x\le 8\theta$ for every still-pending vertex $x\in V\setminus S$.
Set the record weight to $\lambda\defeq \theta/\rho$ for an effort parameter $\rho\ge 1$.

Fix a vertex $x\in V\setminus S$ and consider a single excursion launched from an old record $r$.
For $i=1,2,\dots$, let $\mathcal H_i$ be the excursion history immediately before the $i$-th pop in $L$ (saving record $r_{j_i}$ at $j_i\in L$).
If $x\notin L$, let $f_i\defeq \E[I^{S\cup L}_{j_i,x}(r_{j_i})\mid \mathcal H_i]$ be the conditional probability that this $i$-th segment discovers $x$.
If $x\in L$, let $f_i\defeq \mathbf{1}\{j_i=x\}$.
Pad $(f_i)_{i\ge 1}$ with zeros after the excursion ends, and let $Z_r\defeq \sum_{i\ge 1} f_i$, so that $\lambda Z_r$ is the exact forecast contribution added by this single excursion.

We bound all moments of $Z_r$ using \eqref{eq:glue}.
Conditional on $\mathcal H_i$ at the $i$-th pop in $L$, the sum $\sum_{m\ge i} f_m$ has conditional expectation equal to the conditional probability of the disjoint union of discoveries of $x$ across segments $m\ge i$.
At the instant $\mathcal H_i$, the queue contains no vertices outside $L$, so discovering $x\notin L$ in any segment $m\ge i$ requires a directed open path from $L$ to $x$ using only outgoing rows that are still unexposed at $\mathcal H_i$.
Restoring the already-exposed rows independently can only increase the probability of $\{L\to x\}$, and reversing all arc orientations identifies $\{L\to x\}$ under the full product law with $\{x\leftrightarrow L\}$, whose probability is at most $q_x/\min_{u\in L}q_u \le 4q_x/\theta$ by \eqref{eq:glue} and validity $q_u\ge \theta/4$ on $L$.
Hence, setting $\kappa\defeq \min\{1,4q_x/\theta\}$, we have $\E[\sum_{m\ge i} f_m \mid \mathcal H_i]\le \kappa$ (which holds trivially for $x\in L$ as well, since $x$ can be popped at most once and $4q_x/\theta\ge 1$).
Because $f_i$ is $\mathcal H_i$-measurable, expanding $Z_r^m$ over ordered index tuples and conditioning successively on $\mathcal H_{i_{m-1}},\dots,\mathcal H_{i_1}$ yields, for every integer $m\ge 1$,
\begin{align}
 \E[Z_r^m \mid r]
 \le m!\,\E\biggl[\sum_{1\le i_1\le\cdots\le i_m} f_{i_1}\cdots f_{i_m}\,\bigg|\, r\biggr]
 \le m!\,\kappa^{m-1}\E[Z_r\mid r]. \label{eq:ord-moment}
\end{align}

Now condition on the global history $\mathcal H$ prior to installing $L$, and let $\Delta_x \defeq A_x^{\mathrm{new}}-A_x$ be the forecast increment across \Cref{alg:ord-layer}.
Because $\Delta_x$ is a sum over old records $r$ of centred compound Poisson variables $\sum_{\ell=1}^{N_r}\lambda Z_{r,\ell} - w_r\E[Z_r\mid r]$ with $N_r\sim\operatorname{Poi}(w_r/\lambda)$, its conditional cumulant generating function equals $\sum_r (w_r/\lambda)\E[\exp(\vartheta\lambda Z_r)-1-\vartheta\lambda Z_r\mid r]$.
Summing \eqref{eq:ord-moment} over $m\ge 2$ for $|\vartheta|\lambda\kappa<1$ and using $\sum_r w_r\E[Z_r\mid r]\le A_x$ from \eqref{eq:ord-refine}, we obtain
\begin{align}
 \ln\E\bigl[\mathrm{e}^{\vartheta\Delta_x}\mid \mathcal H\bigr]
 \le \sum_r \frac{w_r}{\lambda}\sum_{m=2}^\infty (\vartheta\lambda)^m \kappa^{m-1}\E[Z_r\mid r]
 \le \frac{\vartheta^2\lambda\kappa A_x}{1-|\vartheta|\lambda\kappa}
 \quad\text{and}\quad
 \E[\Delta_x^2\mid \mathcal H] \le 2\lambda\kappa A_x. \label{eq:ord-bracket}
\end{align}
Since $\lambda\kappa = (\theta/\rho)\min\{1,4q_x/\theta\}\le 4q_x/\rho$ and $\E[A_x]=q_x$, martingale orthogonality across at most $K$ valid layer installations gives $\E[W_x^2]\le q_x^2 + K\cdot (8q_x^2/\rho)\le 2q_x^2$ whenever $\rho\ge 8K$.

To control adaptive layer selection, fix a relative tolerance $0<a\le 1/2$ and stop the process immediately before the first invalid layer installation or immediately after the first step at which $|A_x/q_x-1|>a$.
While active, $A_x\le \frac32 q_x$ and $\lambda\kappa\le 4q_x/\rho$, so choosing $\vartheta=\pm u/q_x$ with $0<u\le \rho/8$ makes $|\vartheta|\lambda\kappa\le 1/2$ and bounds the log-MGF increment in \eqref{eq:ord-bracket} by $\frac{(u^2/q_x^2)(4q_x/\rho)(\frac32 q_x)}{1/2}=12u^2/\rho$.
Iterating over at most $K$ installations and optimising at $u=a\rho/(24K)\le \rho/8$ bounds $\Pr[\text{stopped by }|A_x/q_x-1|>a]$ by $2\exp(-a^2\rho/(48K))$ via Markov's inequality.
Taking $\rho=\Theta(Ka^{-2}\log(h/\xi))$ and applying a union bound over all $x\in V$ maintains $|A_x/q_x-1|\le a$ simultaneously on all resolved vertices with failure probability at most $\xi/2$.

\subsection{Adaptive layer calibration}

We run a separate calibration pass with accuracy parameter $a=1/2$ to determine a valid deterministic layer sequence, which is then frozen for independent production runs.
At each descending dyadic scale $\theta=2^{-j}$ starting at $\theta=1$, before modifying the stored records we launch fresh \emph{pilot} excursions with weight $\theta/P$, where $P\defeq \lceil C_{\mathrm{pil}}\log(h/\xi)\rceil$ for a large constant $C_{\mathrm{pil}}$, count how many pilot excursions visit each pending vertex $x\in V\setminus S$, and discard the pilot excursions.
By Poisson thinning, conditional on the stored records, the pilot visit count at $x$ has distribution $\operatorname{Poi}(PA_x/\theta)$.
We select $L_\theta\defeq \{x\in V\setminus S : \text{pilot count at }x\ge P\}$.
Whenever $L_\theta\ne\varnothing$, we install $L_\theta$ via \Cref{alg:ord-layer} using fresh randomness at effort $\rho$, recording the scale estimate $g_x\defeq \theta$ for each $x\in L_\theta$.
While $|A_x/q_x-1|\le 1/2$, standard Poisson Chernoff bounds ensure (for $C_{\mathrm{pil}}$ large enough) that with high probability no vertex with $q_x\le \theta/4$ has count $\ge P$ (since $PA_x/\theta\le \frac38 P$) and every pending vertex with $q_x\ge 4\theta$ has count $\ge P$ (since $PA_x/\theta\ge 2P$).
Thus $g_x=\theta\in [q_x/8,4q_x]$ is a constant-factor scale estimate for every installed vertex.

To skip empty probability gaps when edge probabilities are tiny, let $M_{\mathrm{fr}}\defeq \max\{W_v p_{vu} : v\in S,\ u\notin S\}$ be the frontier maximum.
While $|W_v/q_v-1|\le 1/2$ on $S$, we claim that
\begin{align*}
 \frac23 M_{\mathrm{fr}} \le \max_{x\notin S} q_x \le 2h M_{\mathrm{fr}}.
\end{align*}
For the lower bound, Harris's inequality at a maximising frontier edge $vu$ gives $q_u\ge q_v p_{vu}\ge \frac23 W_v p_{vu}=\frac23 M_{\mathrm{fr}}$.
For the upper bound, every simple open path from $s$ to $x\notin S$ has a unique first edge $vu$ leaving $S$.
The prefix $s\leftrightarrow v$ inside $S$ and the edge $vu$ are independent, so a union bound over all frontier edges gives $q_x\le \sum_{v\in S,\,u\notin S} q_v p_{vu}\le h\cdot 2M_{\mathrm{fr}}$.
After testing $\theta$, we jump directly to the smaller of $\theta/2$ and the least dyadic power $\ge 4h M_{\mathrm{fr}}$ (clamping any skipped threshold to the floor $\theta_{\min}\defeq 2^{-\lceil H_0\rceil-3}$ when $H_0<\infty$), and stop once $S=V$ or $\theta_{\min}$ has been tested.
The preceding pilot test together with the upper bound $2h M_{\mathrm{fr}}$ preserves $q_x\le 8\theta$ across skipped scales.
Between nonempty installations $M_{\mathrm{fr}}$ does not change, and within $O(\log h)$ halvings from $4h M_{\mathrm{fr}}$ down to $M_{\mathrm{fr}}/8$ at least one pending vertex has $q_x\ge \frac23 M_{\mathrm{fr}}\ge 4\theta$ and must be installed unless $\theta_{\min}$ intervenes.
Hence at most $K=\min\{h,\lceil H_0\rceil+5\}$ installations and $O(K\log h)$ pilot tests occur.
Capping these counts and rejecting if $M_{\mathrm{fr}}=0$ while $S\ne V$ yields a valid layer list covering $\{x : q_x\ge 2^{-H_0}\}$ with failure probability at most $\xi$.

\subsection{Sparse data structures, bounded trials, and conditional draws}\label{sec:ord-sparse}

To avoid launching excursions that immediately die with zero open outgoing arcs, for each resolved vertex $v\in S$ let $\alpha_v\defeq 1-\prod_{u\notin S}(1-p_{vu})$ be the probability that $v$ has at least one open outgoing arc to the current pending set $V\setminus S$ (counting heads that may be privately barred in individual records at $v$).
Because $v$'s outgoing row into $V\setminus S$ is unexposed in every record stored at $v$, by Poisson thinning we draw a single count $N_v\sim\operatorname{Poi}(W_v\alpha_v/\lambda)$ at $v$.
For each of these $N_v$ launches we pick a record at $v$ proportionally to weight and sample its open outgoing arc subset into $V\setminus S$ conditioned on being nonempty.
Storing emptiness probabilities at the nodes of a balanced binary tree over $v$'s adjacency list samples each conditioned nonempty open arc set in $O(\log h)$ time per returned open arc.
Persistent balanced trees represent barred sets $D(r)$ and exposed rows across child records, and tracing a single elected record's ancestry back to $s$ visits each vertex's outgoing row at most once, recovering $Y_x$ in $\softO(h)$ time.

At a scale $\theta$ with record weight $\lambda=\theta/\rho$, the visit count to a pending vertex $u\notin S$ and the traversal count of an arc $(v,u)$ ($v\in S$, $u\notin S$) are conditionally Poisson with expectations $A_u/\lambda$ and $W_v p_{vu}/\lambda$, respectively.
For a frozen valid layer list, $\E[A_u]=q_u$, $\E[W_v]=q_v$, and $q_v p_{vu}\le q_u$ by Harris's inequality.
Because installed scales decrease at least geometrically and $q_u\le 8\theta$ while $u$ remains pending, $\sum_{\theta\text{ prior to resolving }u} q_u/\theta = O(1)$ for every vertex $u\in V$.
Summing over all incident arcs charges $O(\rho\,\deg(u))$ expected work to $u$ across all installations, giving $\softO(hK)$ total expected time at effort $\rho=\Theta(K)$ (including $O(h)$ frontier maintenance per installation).
During calibration or bounded-time runs at effort $\rho\ge P$, a Poisson tail bound caps every vertex and arc count at $O(\rho q_u/\theta + \log(h/\xi))$ simultaneously before stopping, enforcing a deterministic worst-case time cap of $\softO(h\rho)$ within the failure allowance.

To implement the bounded trial \eqref{eq:ordinary-marked} and the conditional sampler for a resolved vertex $x$, set $g_s\defeq 1$ and $b_x\defeq 16g_x$, so $2q_x\le b_x\le 64q_x$ on a valid layer list.
Run one production pass at increased effort $\rho=\Theta(K\log(h/\nu_0))$ with internal parameter $\nu_0=\Theta(\nu^2)$.
The log-MGF tail bound from \Cref{sec:ord-moments} gives $\Pr[W_x>b_x]\le \Pr[W_x>2q_x]=O(\nu_0^2)$.
If $W_x>b_x$, reject and output weight $0$.
Otherwise, with probability $W_x/b_x$ accept the elected configuration $Y_x$ and output $(b_x,Y_x)$, and with probability $1-W_x/b_x$ reject and output $0$.
By the Cauchy--Schwarz inequality and $\E[W_x^2]\le 2q_x^2$,
\begin{align*}
 \frac{1}{b_x}\E\bigl[W_x\mathbf{1}\{W_x>b_x\}\bigr]
 \le \frac{\sqrt{\E[W_x^2]\Pr[W_x>b_x]}}{b_x}
 = O(\nu_0)\frac{q_x}{b_x}.
\end{align*}
Hence the sub-probability measure of accepted configurations is dominated by $\mu|_{F_x}/b_x$ with missing mass $O(\nu_0)q_x/b_x$.
Since $q_x/b_x\le 1/2$, in the idealised experiment we assign this missing measure to a subset of the rejection event (which has probability $\ge 1-q_x/b_x\ge 1/2$), yielding an idealised binary trial $(Z,Y)$ with $Z\in\{0,b_x\}$ that satisfies \eqref{eq:ordinary-marked} identically and couples to the executable trial within discrepancy $O(\nu_0)$.
Conditional on acceptance ($Z=b_x$), $Y$ has exact distribution $\mu(\,\cdot\mid F_x)$ in the idealised trial.
Because each trial accepts with probability $q_x/b_x\ge 1/64$, repeating up to $O(\log(1/\nu))$ independent trials (with a fixed fallback configuration on exhaustion) returns the first accepted configuration within total variation distance $\nu$ of $\mu(\,\cdot\mid F_x)$ in deterministic time $\softO(hK)$.

\subsection{Epoch restarts for approximate heights}

To prove \Cref{thm:ordinary}(b), fix an integer block size $c_{\mathrm{ep}}\log_2(h+2)\le B_0\le h$ and height cap $b\in[1,\infty]$, and run successive epochs $j=1,2,\dots$, each executing at most $B_0$ nonempty layer installations with no probability floor at effort $\rho=\Theta(B_0\log h)$, allocating a small constant total failure probability across all epochs.
Let $q_j(v)$ denote the source-to-$v$ connection probability in the graph of epoch $j$.
Epoch $1$ runs on $G$ from $s$ with scale multiplier $a_1\defeq 1$.
Whenever a vertex $u$ is resolved during epoch $j$ at scale $g_u$, we report the approximate probability $a_j g_u$ (truncating $-\log_2(a_j g_u)$ above at $b$).

If a nonempty set $D_j\subseteq V$ of vertices remains unresolved after $B_0$ installations in epoch $j$, we discard all exploration histories and construct epoch $j+1$ on the induced subgraph $G[D_j]$ augmented by a single virtual source $s_{j+1}$ joined independently to each $v\in D_j$ by an edge of open probability $r_{j+1}(v)$, defined as follows.
For each $v\in D_j$, let
\begin{align*}
 k_v \defeq \max\Bigl(\{0,\,r_j(v)\} \cup \{g_u p_e : e=uv\in E,\ u\text{ resolved in epoch }j\}\Bigr),
\end{align*}
omitting $r_1(v)$ at $j=1$, and round each positive $k_v$ down to the nearest dyadic power.
Set $z_j\defeq \max_{v\in D_j} k_v > 0$ (positivity holds because $G$ was restricted to the support component of $s$), and for every $v\in D_j$ define
\begin{align*}
 r_{j+1}(v) \defeq \frac{k_v}{z_j}
 \quad\text{and}\quad
 a_{j+1} \defeq a_j z_j.
\end{align*}

Let $t_{vx}\defeq \Pr_{G[D_j]}[v\leftrightarrow x]$ denote internal reachability within $D_j$.
Every simple open path in epoch $j$ from its source to $x\in D_j$ has a last entry into $D_j$, either directly along a virtual edge $(s_j,v)$ or across an edge $uv$ from a vertex $u$ resolved in epoch $j$.
In the latter case, the prefix path to $u$, the edge $uv$, and the suffix path from $v$ to $x$ inside $D_j$ occur on disjoint edge sets.
Applying the van den Berg--Kesten inequality to these three parts and summing over all entering edges (and applying Harris's inequality to a single maximising choice for the lower bound) yields absolute constants $c_1,c_2>0$ such that
\begin{align*}
 c_1 \max_{v\in D_j} k_v t_{vx} \le q_j(x) \le c_2 h \max_{v\in D_j} k_v t_{vx}.
\end{align*}
By the same argument on a single virtual spoke and a union bound over all virtual spokes in epoch $j+1$, $z_j q_{j+1}(x)$ satisfies the same sandwich up to absolute constants.
Hence each epoch transition distorts $-\log_2(a_j q_j(x))$ by at most $O(\log h)$.
Moreover, setting $Q_j\defeq \max_{v\in D_j} q_j(v)$, Harris's inequality gives $z_j\le C' Q_j$ for an absolute constant $C'\ge 1$, so $q_j(x)\le C' h z_j q_{j+1}(x)$ and $q_j(x)/Q_j \le C' h q_{j+1}(x)$.
Because each complete epoch installs $B_0$ distinct strictly decreasing dyadic thresholds starting below $O(1)$, any vertex $x$ surviving a complete epoch $j+1$ satisfies $q_{j+1}(x)\le 8\cdot 2^{-B_0}$, and therefore
\begin{align}
 \frac{q_j(x)}{Q_j} \le 8 C' h\, 2^{-B_0}
 \quad\text{and}\quad
 q_j(x) \le 8 C' h\, 2^{-B_0} z_j q_{j+1}(x) \le 2^{-B_0/2} q_{j+1}(x), \label{eq:epoch-decay}
\end{align}
provided $c_{\mathrm{ep}}$ is chosen sufficiently large that $8 C'^2 h\,2^{-B_0}\le 2^{-B_0/2}$.

Stop the process either on exhaustion ($D_j=\varnothing$, which occurs after at most $\lceil h/B_0\rceil$ complete epochs because each nonempty installation resolves at least one vertex) or after $M_{\mathrm{ep}}\defeq \lceil 2b/B_0\rceil+1$ complete epochs when $b<\infty$: in the latter case, iterating the second bound of \eqref{eq:epoch-decay} across $M_{\mathrm{ep}}-1$ complete post-initial epochs shows that every still-unresolved vertex has original connection probability $q_1(x)\le 2^{-(B_0/2)(M_{\mathrm{ep}}-1)} Q_1 < 2^{-b}$, so reporting truncated height $b$ on the survivors is exact.
In all cases at most $E_{\mathrm{tot}}=O(1+\min\{h,b\}/B_0)$ epochs are executed, giving total additive height error $O(E_{\mathrm{tot}}\log h)$.

To bound the total work across all $E_{\mathrm{tot}}$ epochs by $\softO(h(B_0+E_{\mathrm{tot}}))$ rather than $\softO(h B_0 E_{\mathrm{tot}})$, maintain the frontier maximum in a heap and sender weights $W_v\alpha_v$ in a dynamic sum tree, updating only changed incidences and touched pilot counters.
Setting up the virtual star and frontier costs $\softO(h)$ per epoch, or $\softO(h E_{\mathrm{tot}})$ in total.
Within epoch $j$, for a vertex $x\in D_j$ that survives epoch $j$, the final installed scale $\theta_{\mathrm{last}}$ satisfies $Q_j\le 8\theta_{\mathrm{last}}$, so geometric descent gives $\sum_{\theta\text{ in epoch }j} q_j(x)/\theta = O(q_j(x)/Q_j)$.
If $x$ also survives the next complete epoch $j+1$, the first bound of \eqref{eq:epoch-decay} shows that this sum in epoch $j$ is $O(h 2^{-B_0})$.
Thus each vertex $x$ pays the undiscounted geometric sum $O(1)$ in at most \emph{two} epochs (the epoch in which it is resolved or the run terminates, and the immediately preceding epoch), and pays $O(h 2^{-B_0})$ in each of the at most $h$ earlier epochs.
Summing conditional expected launch and pilot counts up to the first calibration failure bounds the total expected work per vertex and arc across the entire multi-epoch run by $O(\rho(1+h^2 2^{-B_0}))=O(B_0\log h)$ (for $c_{\mathrm{ep}}$ large enough), giving $\softO(h(B_0+E_{\mathrm{tot}}))$ expected work.
Capping the work at a large constant multiple of its expectation succeeds with constant probability $>3/4$ by Markov's inequality, and taking coordinatewise medians of $O(\log(1/\xi))$ independent runs reduces the failure probability to $\xi$.
This completes the proof of \Cref{thm:ordinary}.
\section{An unbiased additive estimator for marked planar connectivity}\label{sec:additive}

In this section we beat the standard Monte Carlo precision scaling $x^{-2}$ for estimating the expectation of a Boolean function $f$ of the open connectivity partition of a bounded number of marked vertices in a plane multigraph.
Expanding $\E[f]$ to high order by martingale differences across $k_{\mathrm{A}}$ independent sample banks of size $B$ reduces the variance to $O(h^{2k_{\mathrm{A}}}B^{-k_{\mathrm{A}}})$ (\Cref{lem:add-variance}), where $h$ bounds the graph size.
Evaluating all $B^{k_{\mathrm{A}}}$ sample tuples directly would erase this variance saving.
Instead, we order the edges by splicing the medial percolation contours of a single pilot sample into one closed curve.
Planarity of the contour-interval incidence graph guarantees that, in every $k_{\mathrm{A}}$-cell partition of this order, two cells interact across only $O(\log h)$ medial passages in expectation (\Cref{lem:add-mgf,lem:add-order}) and can therefore be summed together in $\softO(h^{O(1)}B)$ expected time via noncrossing boundary pairings.
Retaining every term yields an \emph{exact unbiased} signed estimator, which can be multiplied across independent subproblems in \Cref{sec:relative} without bias accumulation.

Throughout this section, let $h\defeq 2+|V|+|E|$ for a plane multigraph $G=(V,E)$, and let $f$ be a Boolean function, specified by its truth table, of the open connectivity partition of at most $r$ marked vertices under independent bond percolation with open probabilities $(p_e)_{e\in E}$.
Marked vertices may repeat and need not lie on a common face.
Fix the bank count
\begin{align*}
 k_{\mathrm{A}} \defeq 10^8
 \quad\text{and}\quad
 \delta_{\mathrm{A}} \defeq \frac{3}{2k_{\mathrm{A}}}.
\end{align*}

\begin{theorem}\label{thm:additive}
For every fixed mark count $r\ge 1$ and accuracy parameter $0<x\le 1/4$, suppose the open probabilities $p_e$ are exact dyadic rationals of bit length at most $b$, where $b$ is polylogarithmic in $h/x$.
Then \Cref{alg:add-alg} returns a signed dyadic rational $Z$ satisfying
\begin{align*}
 \E[Z] = \E[f]
 \quad\text{and}\quad
 \Var[Z] \le x^2.
\end{align*}
Its expected bit complexity is $\softO(h^{C_{\mathrm{A}}} x^{-(2-\delta_{\mathrm{A}})})$ for a constant $C_{\mathrm{A}}$ depending only on $r$, and the output $Z$ has bit length $O(b+\log(h/x))$.
\end{theorem}

Crucially, the precision exponent $2-\delta_{\mathrm{A}}$ does not depend on the number of marked vertices $r$.
In \Cref{sec:relative} we will choose $r$ as a function of $\delta_{\mathrm{A}}$.
Both $\E[Z]=\E[f]$ and $\Var[Z]\le x^2$ hold conditionally on every deterministic or pilot-driven choice of the edge ordering made prior to drawing the $k_{\mathrm{A}}$ evaluation banks.

\subsection{Martingale-difference cancellation}

Fix any total order on the random edges ($0<p_e<1$) of $G$, keeping deterministic edges ($p_e\in\{0,1\}$) fixed throughout.
For each bank index $1\le i\le k_{\mathrm{A}}$, let $X^{i,1},\dots,X^{i,B}$ be $B$ independent configurations drawn from the product measure $\mu$, with all $k_{\mathrm{A}}$ banks mutually independent.
For an edge $e$, define the discrete difference operator $D_e f \defeq f|_{e=1} - f|_{e=0}$.

For a strictly increasing tuple $I=(e_1,\dots,e_a)$ of $a\ge 0$ random edges in the chosen order, let $D_I\defeq D_{e_1}\cdots D_{e_a}$ (with $D_\varnothing f = f$).
The edges of $I$ partition the remaining random edges into $a$ prefix cells $R_1,\dots,R_a$, where $R_i$ consists of all random edges strictly between $e_{i-1}$ and $e_i$ (taking $R_1$ to be all random edges before $e_1$), together with the \emph{suffix} consisting of all random edges strictly after $e_a$ (or all random edges when $a=0$).
With edge configurations already fixed on $R_1,\dots,R_a$, let $Q_I$ denote the expectation of $D_I f$ over the suffix under $\mu$.
We claim that for \emph{every} suffix configuration $X$, the deterministic pointwise identity
\begin{align}
 Q_I = (D_I f)(R_1,\dots,R_a, X) - \sum_{e\text{ in suffix}} (X_e - p_e)\, Q_{I,e} \label{eq:add-telescope}
\end{align}
holds, where inside $Q_{I,e}$ the new cell $R_{a+1}$ between $e_a$ and $e$ is fixed to the restriction of $X$.
To verify \eqref{eq:add-telescope}, list the suffix edges in order as $f_1<\dots<f_s$, let $g(X_{f_1},\dots,X_{f_s})\defeq (D_I f)(R_1,\dots,R_a,X)$, and for $0\le u\le s$ let $M_u\defeq \E_{Y\sim\mu}[g(X_{f_1},\dots,X_{f_u},Y_{f_{u+1}},\dots,Y_{f_s})]$.
Then $M_0=Q_I$, $M_s=(D_I f)(R_1,\dots,R_a,X)$, and because $X_{f_u}\in\{0,1\}$ while $\E[Y_{f_u}]=p_{f_u}$, each single-edge reveal satisfies
\begin{align*}
 M_u - M_{u-1} = (X_{f_u}-p_{f_u})\bigl(M_u|_{X_{f_u}=1}-M_u|_{X_{f_u}=0}\bigr) = (X_{f_u}-p_{f_u})\,Q_{I,f_u}.
\end{align*}
Summing over $1\le u\le s$ gives \eqref{eq:add-telescope}.

Starting at $Q_\varnothing=\E[f]$, at each recursion depth $0\le a\le k_{\mathrm{A}}-2$ we average \eqref{eq:add-telescope} over the $(a+1)$-st bank $X=X^{a+1,j}$ ($1\le j\le B$), retain the direct evaluations $\frac1B\sum_{j=1}^B (D_I f)(\dots,X^{a+1,j})$, and expand each remaining $Q_{I,e}$ recursively using the subsequent banks (reusing the same $k_{\mathrm{A}}$ banks across all branches).
At depth $a=k_{\mathrm{A}}-1$, we approximate $Q_I$ by its empirical average on the final bank $X^{k_{\mathrm{A}},1},\dots,X^{k_{\mathrm{A}},B}$, taking $R_{k_{\mathrm{A}}}$ to be the suffix after $e_{k_{\mathrm{A}}-1}$.
Thus each terminal branch $I=(e_1,\dots,e_{k_{\mathrm{A}}-1})$ contributes
\begin{align}
 \frac{(-1)^{k_{\mathrm{A}}-1}}{B^{k_{\mathrm{A}}}}
 \sum_{j_1,\dots,j_{k_{\mathrm{A}}}=1}^B
 \Biggl(\prod_{i=1}^{k_{\mathrm{A}}-1} (X^{i,j_i}_{e_i}-p_{e_i})\Biggr)
 (D_I f)\bigl(X^{1,j_1}_{R_1},\dots,X^{k_{\mathrm{A}},j_{k_{\mathrm{A}}}}_{R_{k_{\mathrm{A}}}}\bigr).
 \label{eq:add-branch}
\end{align}

\begin{lemma}\label{lem:add-variance}
For any fixed edge ordering, the resulting estimator $Z$ satisfies $\E[Z]=\E[f]$ and $\Var[Z]\le 4^{k_{\mathrm{A}}-1} h^{2k_{\mathrm{A}}} B^{-k_{\mathrm{A}}}$.
\end{lemma}
\begin{proof}
Because \eqref{eq:add-telescope} holds pointwise without error at every depth $a<k_{\mathrm{A}}-1$, the difference $Z-\E[f]$ equals the sum over all increasing $(k_{\mathrm{A}}-1)$-tuples $I=(e_1,\dots,e_{k_{\mathrm{A}}-1})$ of
\begin{align*}
 \mathcal E_I \defeq
 \frac{(-1)^{k_{\mathrm{A}}-1}}{B^{k_{\mathrm{A}}-1}}
 \sum_{j_1,\dots,j_{k_{\mathrm{A}}-1}=1}^B
 \Biggl(\prod_{i=1}^{k_{\mathrm{A}}-1} (X^{i,j_i}_{e_i}-p_{e_i})\Biggr)
 \Delta_I(j_1,\dots,j_{k_{\mathrm{A}}-1}),
\end{align*}
where
\begin{align*}
 \Delta_I(j_1,\dots,j_{k_{\mathrm{A}}-1})
 \defeq \frac{1}{B}\sum_{j_{k_{\mathrm{A}}}=1}^B
 (D_I f)\bigl(X^{1,j_1}_{R_1},\dots,X^{k_{\mathrm{A}},j_{k_{\mathrm{A}}}}_{R_{k_{\mathrm{A}}}}\bigr)
 - Q_I\bigl(X^{1,j_1}_{R_1},\dots,X^{k_{\mathrm{A}}-1,j_{k_{\mathrm{A}}-1}}_{R_{k_{\mathrm{A}}-1}}\bigr).
\end{align*}
Conditional on the first $k_{\mathrm{A}}-1$ banks, $\Delta_I(j_1,\dots,j_{k_{\mathrm{A}}-1})$ is the empirical error of $B$ independent draws of $D_I f$ on bank $k_{\mathrm{A}}$.
Since $f\in\{0,1\}$, $|D_I f|\le 2^{k_{\mathrm{A}}-1}$, so $\Delta_I$ has conditional expectation $0$ and conditional second moment at most $4^{k_{\mathrm{A}}-1}/B$.
In particular $\E[\mathcal E_I]=0$, giving $\E[Z]=\E[f]$.

Next, fix $I=(e_1,\dots,e_{k_{\mathrm{A}}-1})$ and condition on all bank entries \emph{except} the $k_{\mathrm{A}}-1$ pivot columns $(X^{i,j}_{e_i})_{j=1}^B$ for $1\le i\le k_{\mathrm{A}}-1$.
Because none of the cells $R_1,\dots,R_{k_{\mathrm{A}}}$ contains any pivot edge $e_1,\dots,e_{k_{\mathrm{A}}-1}$, all quantities $\Delta_I(j_1,\dots,j_{k_{\mathrm{A}}-1})$ are fixed under this conditioning.
For two distinct index tuples $(j_1,\dots,j_{k_{\mathrm{A}}-1})\ne (j_1',\dots,j_{k_{\mathrm{A}}-1}')$, choose an index $i$ with $j_i\ne j_i'$.
Then $X^{i,j_i}_{e_i}-p_{e_i}$ and $X^{i,j_i'}_{e_i}-p_{e_i}$ are independent centred variables, so the two centred products in $\mathcal E_I$ are conditionally orthogonal.
Since $|X^{i,j_i}_{e_i}-p_{e_i}|\le 1$, orthogonality across the $B^{k_{\mathrm{A}}-1}$ tuples yields
\begin{align*}
 \E[\mathcal E_I^2]
 &= \frac{1}{B^{2(k_{\mathrm{A}}-1)}} \sum_{j_1,\dots,j_{k_{\mathrm{A}}-1}=1}^B
   \E\Biggl[\Biggl(\prod_{i=1}^{k_{\mathrm{A}}-1}(X^{i,j_i}_{e_i}-p_{e_i})^2\Biggr)\Delta_I(j_1,\dots,j_{k_{\mathrm{A}}-1})^2\Biggr] \\
 &\le \frac{B^{k_{\mathrm{A}}-1}\cdot (4^{k_{\mathrm{A}}-1}/B)}{B^{2(k_{\mathrm{A}}-1)}}
 = \frac{4^{k_{\mathrm{A}}-1}}{B^{k_{\mathrm{A}}}}.
\end{align*}
There are at most $\binom{h}{k_{\mathrm{A}}-1}\le h^{k_{\mathrm{A}}}$ tuples $I$, so the triangle inequality in $L^2$ gives $\sqrt{\Var[Z]}\le \sum_I \sqrt{\E[\mathcal E_I^2]}\le h^{k_{\mathrm{A}}}\cdot 2^{k_{\mathrm{A}}-1} B^{-k_{\mathrm{A}}/2}$, as claimed.
\end{proof}

\subsection{Medial percolation contours and passage concentration}

We now construct the medial representation of $G$ on the sphere.
First connect separate connected components of $G$ (retaining all deterministic edges $p_e\in\{0,1\}$) inside disjoint face discs by adding a spanning tree of deterministically closed edges ($p_e=0$), which alters no connectivity partition.
If no edges exist after connecting components, $f$ is constant and trivial.
Let $m=O(h)$ be the total number of edges in this connected plane drawing.

Form the \emph{medial graph} $M$ as follows: place a four-valent \emph{switch} on each edge $e$ of the plane drawing, and join consecutive edge incidences around each primal vertex disc by medial \emph{wires}.
Orient the wires consistently (say anticlockwise) around every primal vertex disc.
At each switch $e$, two wires arrive and two wires depart, and we call the two incoming wire incidences the two \emph{slots} of switch $e$.
In any configuration $T\in\{0,1\}^m$:
\begin{itemize}
\item if $T_e=0$ ($e$ is closed), switch $e$ pairs its incoming and outgoing ends around each primal endpoint of $e$, keeping the two primal endpoint discs separated across $e$, and
\item if $T_e=1$ ($e$ is open), switch $e$ pairs its ends along the two sides of the thickened band of $e$, merging the boundaries of the two endpoint discs.
\end{itemize}
Flipping $T_e$ simply swaps the outgoing successors of the two slots of $e$.
For every $T$, the routed medial wires decompose into pairwise disjoint directed simple closed curves (\emph{circles}) on the sphere.
The complementary regions on the sphere bounded by these circles are precisely the thickened open primal components and the thickened closed dual components.
Because each disjoint circle separates the sphere into two sides, the region-adjacency graph $\mathcal D$ (with one edge per medial circle) is a tree.

For a configuration $T$ and two disjoint sets of switches $P,Q$, let $N_T(P,Q)$ count the directed wire passages from a switch in $P$ to a switch in $Q$ along the medial circles of $T$ that visit no switch of $P\cup Q$ strictly in between.
Equivalently, restricting the cyclic switch-visit word of each medial circle to $P\cup Q$, $N_T(P,Q)$ counts transitions from $P$ to $Q$.
By cyclic alternation, $N_T(P,Q)=N_T(Q,P)$.
Moreover, because a transition exits $P$ along an outgoing wire and enters $Q$ along an incoming wire without touching $P\cup Q$ internally, $N_T(P,Q)$ depends \emph{only} on the switch states outside $P\cup Q$.
Notice also that $N_T(P,Q)$ is increasing and subadditive in each argument ($P'\subseteq P$ implies $N_T(P',Q)\le N_T(P,Q)$, and $N_T(P_1\cup P_2,Q)\le N_T(P_1,Q)+N_T(P_2,Q)$).
Let $c(P,Q)\defeq \E_{T\sim\mu}[N_T(P,Q)]$.

\begin{lemma}\label{lem:add-mgf}
For every pair of disjoint, nonempty, connected switch sets $P,Q$ in $M$ and every $\theta\in\mathbb R$,
\begin{align*}
 \ln \E_{T\sim\mu}\bigl[\exp\bigl(\theta N_T(P,Q)\bigr)\bigr]
 \le c(P,Q)\,\frac{\mathrm{e}^{3\theta}-1}{3}.
\end{align*}
\end{lemma}
\begin{proof}
We establish the self-bounding size-biased coupling $N^*\le N+3$ using planarity of passages across the annulus between $P$ and $Q$, and integrate the resulting differential inequality for the log-MGF.

Choose spanning trees of the connected subgraphs $P$ and $Q$ in $M$ and thicken them to two disjoint closed discs $D_P$ and $D_Q$ on the sphere that contain all switches of $P$ and $Q$, respectively, and meet external medial wires only at their boundary slots.
The complement $\mathcal A \defeq S^2\setminus(D_P\cup D_Q)$ is an open annulus.
In any configuration $T$, the $N\defeq N_T(P,Q)$ counted passages from $P$ to $Q$ form pairwise disjoint simple proper arcs $\gamma_1,\dots,\gamma_N$ across $\mathcal A$ from $\partial D_P$ to $\partial D_Q$.

Observe first that in a single configuration, any counted passage $\gamma_0$ can share exterior switches (switches outside $P\cup Q$) with \emph{at most two} other counted passages.
Indeed, if another counted passage $\gamma_r$ traverses the opposite turn of a switch $e\notin P\cup Q$ visited by $\gamma_0$, the small switch neighbourhood of $e$ inside $\mathcal A$ joins $\gamma_0$ to $\gamma_r$ by an arc missing all other passages.
Cutting the annulus $\mathcal A$ open along $\gamma_0$ produces a topological rectangle whose top and bottom sides are the two copies of $\gamma_0$ and whose remaining counted passages are disjoint vertical crosscuts ordered linearly from left to right.
Only the leftmost crosscut and the rightmost crosscut can reach the boundary copies of $\gamma_0$ without intersecting an intervening crosscut, so at most two passages share a switch with $\gamma_0$.

Assume $c\defeq c(P,Q)=\E[N]>0$ (otherwise $N=0$ almost surely and the bound is trivial).
Each potential minimal directed passage $\gamma$ from $P$ to $Q$ is specified by the exact settings of the distinct exterior switches it visits.
Let $\mathcal E_\gamma$ be the event that those switches take their prescribed states, so $N=\sum_\gamma \mathbf{1}\{\mathcal E_\gamma\}$ and $\sum_\gamma \mu(\mathcal E_\gamma)=c$.
Construct a coupled pair $(T,T^*)$ by drawing $T\sim\mu$, independently selecting a random route $\Gamma$ with $\Pr[\Gamma=\gamma]=\mu(\mathcal E_\gamma)/c$, and forming $T^*$ by overwriting the switches visited by $\Gamma$ to satisfy $\mathcal E_\Gamma$.
Because the exterior switches not on $\gamma$ are independent of $\mathcal E_\gamma$ under $\mu$, for every nonnegative function $\phi$,
\begin{align*}
 c\,\E[\phi(N_{T^*}(P,Q))]
 = \sum_\gamma \mu(\mathcal E_\gamma)\,\E[\phi(N_T(P,Q))\mid \mathcal E_\gamma]
 = \E\biggl[\sum_\gamma \mathbf{1}\{\mathcal E_\gamma\}\phi(N_T(P,Q))\biggr]
 = \E[N\,\phi(N)],
\end{align*}
so $N^*\defeq N_{T^*}(P,Q)$ has the size-biased distribution of $N$.
Furthermore, every counted passage present in $T^*$ either uses no switch of $\Gamma$, in which case all its switches have the same states in $T$ and it was already counted in $N=N_T(P,Q)$, or shares at least one exterior switch with $\Gamma$.
In $T^*$, $\Gamma$ itself is a counted passage, and by the planar annulus bound above at most two other counted passages of $T^*$ can share an exterior switch with $\Gamma$.
Hence at least $N^*-3$ counted passages of $T^*$ already existed in $T$, proving $N^*\le N+3$ pointwise.

Let $L(\theta)\defeq \E[\mathrm{e}^{\theta N}]$.
Differentiating gives $L'(\theta)=\E[N\mathrm{e}^{\theta N}]=c\,\E[\mathrm{e}^{\theta N^*}]$.
For $\theta\ge 0$, $\mathrm{e}^{\theta N^*}\le \mathrm{e}^{3\theta}\mathrm{e}^{\theta N}$, so $(\ln L)'(\theta)=L'(\theta)/L(\theta)\le c\mathrm{e}^{3\theta}$.
For $\theta\le 0$, $\mathrm{e}^{\theta N^*}\ge \mathrm{e}^{3\theta}\mathrm{e}^{\theta N}$ (since $\theta\le 0$ reverses monotonicity), so $(\ln L)'(\theta)\ge c\mathrm{e}^{3\theta}$.
Integrating from $0$ to $\theta$ in either direction gives $\ln L(\theta)\le c(\mathrm{e}^{3\theta}-1)/3$.
\end{proof}

We apply \Cref{lem:add-mgf} to a random \emph{pilot} configuration $T\sim\mu$ used to design the edge order.
Call a deterministic procedure \emph{local-inspecting} if, on input $T$, it either aborts or returns a nonempty connected switch set $U\subseteq M$ after having inspected \emph{only} the bits of $T$ on switches belonging to $U$.
Fix any family $\mathcal P$ of $J$ deterministic local-inspecting procedures.
We claim that with probability at least $0.99$ over $T\sim\mu$, every pair of procedures in $\mathcal P$ that both succeed on $T$ with disjoint outputs $U,V$ satisfies
\begin{align}
 \frac{c(U,V)}{4} \le N_T(U,V) + \ln(100 J^2). \label{eq:add-pilot}
\end{align}
Indeed, fix two procedures in $\mathcal P$.
For each disjoint pair of connected sets $(U_0,V_0)$, the event that the two procedures succeed with outputs $(U_0,V_0)$ and exhibit specific bit patterns on $U_0\cup V_0$ depends only on $T|_{U_0\cup V_0}$.
Conditional on that event, $T$ outside $U_0\cup V_0$ still has the product distribution $\mu$, so \Cref{lem:add-mgf} at $\theta=-1$ (using $(1-\mathrm{e}^{-3})/3 > 1/4$) gives
\begin{align*}
 \Pr\bigl[N_T(U_0,V_0) < \tfrac14 c(U_0,V_0) - \ln(100 J^2) \,\big|\, T|_{U_0\cup V_0}\bigr]
 &= \Pr\bigl[\mathrm{e}^{-N_T(U_0,V_0)} > 100 J^2 \mathrm{e}^{-c(U_0,V_0)/4} \,\big|\, T|_{U_0\cup V_0}\bigr] \\
 &\le \frac{\exp\bigl(-c(U_0,V_0)(1-\mathrm{e}^{-3})/3\bigr)}{100 J^2 \mathrm{e}^{-c(U_0,V_0)/4}}
 \le \frac{1}{100 J^2}.
\end{align*}
Integrating over the disjoint output events for each procedure pair and taking a union bound over at most $J^2$ pairs proves \eqref{eq:add-pilot}.

\subsection{Splicing pilot contours and noncrossing list propagation}

On a single medial circle, the two visits to any switch define a chord that does not cross other same-side switch chords.
To obtain a single global edge order from a pilot configuration $T$, we splice the medial circles of $T$ into one closed curve $\gamma(T)$ along a spanning tree.

Fix once and for all a rooted spanning tree $\mathcal T_{\mathrm{wire}}$ of the wire-incidence graph of $M$ (where two wires are adjacent if they meet at a switch, choosing one witnessing switch per tree edge) and rank all wires in preorder of $\mathcal T_{\mathrm{wire}}$.
Given the pilot $T$, for every medial circle $C$ of $T$ other than the circle containing the root wire, identify the minimum-ranked wire $w_C$ on $C$ and select the witnessing switch joining $w_C$ to its parent wire in $\mathcal T_{\mathrm{wire}}$.
Because the parent wire has strictly smaller preorder rank than $w_C$, it lies on a distinct pilot circle whose minimum wire rank is strictly smaller than that of $C$.
Consequently, the selected switches form a spanning tree across the pilot circles of $T$, and no switch is selected twice.

Flipping the routing at a selected switch exchanges the successors of its two slots and splices the two distinct circles meeting there into one.
Doing so at all selected switches splices all pilot circles into a single directed circle $\gamma=\gamma(T)$ visiting every slot of $M$.
Two planar noncrossing properties hold along $\gamma$:
\begin{enumerate}
\item[(1)] \emph{Disjoint switch chords.}
For every switch $e$, its two slots on $\gamma$ are joined by a short chord across the switch neighbourhood lying strictly on one side (interior or exterior) of $\gamma$, and all chords on the same side of $\gamma$ are pairwise disjoint.
\item[(2)] \emph{Noncrossing pilot-circle classes.}
For every original pilot circle $C$ of $T$, its slots appear along $\gamma$ in their original cyclic order around $C$, and the slot sets of the original pilot circles form a noncrossing partition of $\gamma$.
Indeed, starting from the root circle and inductively splicing each child circle into its parent, each splice inserts the entire cyclic slot word of the child subtree into a single gap between two consecutive slots of the parent circle.
\end{enumerate}
Fix one designated slot per random switch, and order all random edges by reading their designated slots around $\gamma$ from a fixed starting cut.

To analyse how intervals of this order overlap when we trace the pilot circles needed to verify splice selections locally, we isolate an elementary outerplanar subdivision bound for label lists on a circle.

\begin{lemma}\label{lem:add-propagate}
Let $\gamma$ be partitioned into $q$ consecutive arcs (\emph{pieces}), each carrying a list of at most $b$ names.
\begin{enumerate}
\item[(a)] Suppose a collection of chords on one side of $\gamma$ transfers the list of each endpoint's piece to the opposite endpoint slot, where either the chords are pairwise disjoint or they form pairwise disjoint fans such that every slot in any piece $\Pi$ receives chords from at most one other piece $\Pi'$.
Then $\gamma$ can be refined into at most $9q$ pieces, each carrying a list of at most $2b$ names covering all original piece names and all incoming chord transfers.
\item[(b)] For two collections of chords (one on each side of $\gamma$) satisfying the hypothesis of \textup{(a)} simultaneously, $\gamma$ can be refined into at most $17q$ pieces, each carrying at most $3b$ names.
\end{enumerate}
\end{lemma}
\begin{proof}
Consider (a).
Ignore chords joining two slots in the same piece, which transfer no new names.
Contracting each of the $q$ pieces to a vertex and identifying parallel chords gives a simple outerplanar graph on $q$ vertices, which has at most $2q-3$ undirected edges and hence at most $4q-6<4q$ ordered pairs $(\Pi',\Pi)$ of distinct pieces joined by at least one chord.
Fix a piece $\Pi$ and consider the filtered sequence of slots in $\Pi$ receiving a chord from some other piece.
By the hypothesis, each such slot has a unique source piece $\Pi'$.
Walking clockwise along $\Pi$, noncrossing chords (and noncrossing fans with distinct outer centres) into the complementary arc $\gamma\setminus\Pi$ have outer endpoints moving monotonically anticlockwise along $\gamma\setminus\Pi$.
Because each piece $\Pi'\subseteq \gamma\setminus\Pi$ is a single contiguous interval of $\gamma\setminus\Pi$, all chord-receiving slots in $\Pi$ with source $\Pi'$ form a single contiguous block in the filtered sequence.

Consequently, across all $q$ pieces there are at most $4q$ contiguous incoming spans in total, and within each piece $\Pi$ the spans of distinct source pieces are pairwise disjoint.
Extend each incoming list throughout the span between its first and last receiving slots in $\Pi$ (inclusive), and cut $\gamma$ immediately before and immediately after each span.
Adding at most $2\cdot 4q=8q$ cuts to the existing $q$ cuts yields at most $9q$ refined pieces, and each refined piece inherits one original list plus at most one incoming list, giving at most $2b$ names.
For (b), the interior and exterior sides each contribute at most $8q$ new cuts ($q+8q+8q=17q$ pieces) and at most one incoming list of size $b$ per side ($b+b+b=3b$ names).
\end{proof}

\begin{lemma}\label{lem:add-order}
Let $s_0\defeq k_{\mathrm{A}}=10^8$.
There exists a fixed family $\mathcal P$ of $J\le (m+2)^{60010}$ deterministic local-inspecting procedures such that, on every pilot configuration $T$ and for every sequence of $s_0$ pairwise disjoint nonempty intervals of the $\gamma(T)$-edge order, a deterministic $O(m)$-time construction produces at most $s_0$ connected switch sets among which some disjoint pair $(P,Q)$ consists of successful outputs of two procedures in $\mathcal P$ on $T$ and satisfies $N_T(P,Q)\le 10^{13}$.
\end{lemma}
\begin{proof}
We propagate interval names across switch chords to identify the few ``large'' pilot circles meeting at least three pieces, define local-inspecting procedures that take the large-circle intersections as advice while scanning small circles directly, and propagate once more across two-piece circles and switches to find a disjoint low-passage pair.

\emph{Step~1: Switch requests and large circles.}
Extend each of the $s_0$ edge intervals to the contiguous slot segment on $\gamma$ between its first and last designated slots.
Together with the at most $s_0$ intervening nameless slot gaps, $\gamma$ is partitioned into at most $2s_0$ initial pieces with list size $b\le 1$.
Apply \Cref{lem:add-propagate}(b) across all switch chords on both sides of $\gamma$.
This yields a partition of $\gamma$ into $q_1\le 17\cdot 2s_0 = 34s_0$ pieces, each carrying at most $3$ segment names, such that for every switch visited by segment $i$, \emph{both} of its slots on $\gamma$ list name $i$.

For each original pilot circle $C$ of $T$, let $d_C$ count the number of these $q_1$ pieces that $C$ meets.
By Property~(2) above, drawing a star inside the disc of $\gamma$ for each pilot circle $C$ and contracting each of the $q_1$ pieces produces a simple bipartite planar incidence graph between circles and pieces.
Call a pilot circle $C$ \emph{large} if $d_C\ge 3$ and \emph{small} if $d_C\le 2$.
If there are $n_{\mathrm{lg}}$ large circles, Euler's formula for bipartite planar graphs gives $\sum_{C\text{ large}} d_C \le 2(q_1+n_{\mathrm{lg}})-4$ while $3n_{\mathrm{lg}}\le \sum_{C\text{ large}} d_C$, which eliminates $n_{\mathrm{lg}}$ to give $\sum_{C\text{ large}} d_C \le 6q_1$.
Since each piece lists at most $3$ segment names, the total number of triples $(i,C,\Pi)$ where segment $i$ appears in piece $\Pi$ and $C$ is a large circle meeting $\Pi$ is at most $3\sum_{C\text{ large}} d_C \le 18 q_1 \le 612 s_0$.
Discard every segment $i$ participating in more than $10^4$ such triples (retaining the $q_1$-piece subdivision).
By Markov's inequality, at least $(1-612/10^4)s_0 > 0.93 s_0$ segments are retained.

\emph{Step~2: Local-inspecting procedures and linear-time construction.}
Specify a family $\mathcal P$ of deterministic local-inspecting procedures indexed by: two endpoint slots of a main segment on $\gamma$, together with at most $10^4$ advice tuples, each consisting of two endpoint slots of an arc on a pilot circle, a whole-circle flag, and a proposed selected splicing switch (or a null symbol).
Since there are $2m$ slots and $m$ switches, the number of procedures in $\mathcal P$ satisfies
\begin{align*}
 J \le (2m)^2 \bigl(1 + 2(2m)^2(m+1)\bigr)^{10000} \le (m+2)^{60010}.
\end{align*}
Given an input configuration $T$, a procedure in $\mathcal P$ executes as follows.
First, it traces each prescribed advice arc using the actual pilot turns of $T$ (inspecting every switch visited) and records the proposed splicing switch at every slot on that arc.
Next, it traces the main segment from its start slot to its end slot: at each visited switch $e$, it inspects $T_e$ and queries the splicing switch of both pilot circles meeting $e$'s two slots, using the stored advice answer if that slot was already covered and otherwise scanning the entire pilot circle of $T$ from that slot to find its minimum-ranked wire and witnessing switch, and flips the turn at $e$ precisely when one of the two answers selects $e$.
If any stored advice disagrees across overlapping arcs, any trace exceeds $2m+1$ steps, or the set of all switches inspected during the run is empty or disconnected in $M$, the procedure aborts.
Otherwise, it outputs the set of all switches it inspected.
By construction, even for arbitrary advice parameters, whenever a procedure in $\mathcal P$ succeeds it has inspected \emph{only} switches in its connected output.

On our actual pilot $T$, for each of the $\ge 0.93 s_0$ retained segments $i$, Property~(2) guarantees that the intersection $C\cap\Pi$ of each large circle $C$ with each piece $\Pi$ listing $i$ is a single contiguous arc of $C$.
Reading these $\le 10^4$ arcs and their true splicing switches directly from $T$ in $O(m)$ total time determines the canonical advice parameters for segment $i$, on which the procedure traces segment $i$ along $\gamma(T)$ faithfully, touches every auxiliary trace at a switch of segment $i$, and therefore succeeds with a connected output $P_i\subseteq M$ containing segment $i$'s switches.

\emph{Step~3: Recording all auxiliary visits and selecting a disjoint pair.}
Every switch in $P_i$ comes from the main trace of segment $i$, one of its guessed large-circle arcs $C\cap\Pi$ (with $i$ listed on $\Pi$), or a full scan of a small circle $C$ ($d_C\le 2$) meeting a piece $\Pi$ listing $i$.
Scans of circles with $d_C=1$ stay within $\Pi$.
For circles $C$ with $d_C=2$ meeting two pieces $\Pi_1,\Pi_2$, Property~(2) implies that $C$'s slots split into two contiguous runs $a_1,\dots,a_u\in\Pi_1$ and $b_1,\dots,b_v\in\Pi_2$ around $\gamma$.
Drawing the fan of chords $a_1 b_j$ ($1\le j\le v$) and $b_1 a_r$ ($2\le r\le u$) inside $C$'s noncrossing region transfers $\Pi_1$'s list to $C\cap\Pi_2$ and $\Pi_2$'s list to $C\cap\Pi_1$ via nested noncrossing fans that are pairwise disjoint across distinct circles.
One application of \Cref{lem:add-propagate}(a) refines the $q_1$ pieces into at most $9q_1$ pieces with list size at most $6$, now covering every slot of every scanned circle.
Because inspecting a switch on a scanned circle visits \emph{both} of its slots, one further application of \Cref{lem:add-propagate}(b) across all switch chords yields $q_{\mathrm{fin}}\le 17\cdot 9q_1 \le 5202 s_0$ final pieces with list size at most $18$, such that \emph{both} slots of every switch in $P_i$ carry name $i$.

Exclude every pair $\{i,j\}$ of retained segments that appear together in the list of a common final piece (at most $\binom{18}{2}q_{\mathrm{fin}}$ pairs), and also exclude every pair $\{i,j\}$ appearing in the two endpoint lists of a pilot circle meeting \emph{exactly two} final pieces (collapsing parallel chords of two-piece circles gives a simple outerplanar graph on $q_{\mathrm{fin}}$ vertices with $<2q_{\mathrm{fin}}$ edges, excluding at most $2q_{\mathrm{fin}}\cdot 18^2$ pairs).
The total number of excluded pairs is at most
\begin{align*}
 \biggl(\binom{18}{2} + 2\cdot 18^2\biggr) q_{\mathrm{fin}} = 801\cdot 5202 s_0 < 4.17\times 10^6 s_0 < \binom{\lceil 0.93 s_0\rceil}{2}.
\end{align*}
Hence at least one pair $\{i,j\}$ of retained segments survives.
For any surviving pair, $P_i\cap P_j=\varnothing$ (as any shared switch would put both $i$ and $j$ into the final piece list of its slots).
Moreover, no pilot circle meeting $\le 2$ final pieces can visit both $P_i$ and $P_j$, so every medial passage counted by $N_T(P_i,P_j)$ occurs along a pilot circle $C$ meeting $d'_C\ge 3$ final pieces.
By Property~(2), $C$'s intersection with each final piece is a single contiguous arc of $C$ carrying at most one of the names $i,j$, so $C$ contributes at most $d'_C$ passages between $P_i$ and $P_j$.
Summing over all circles with $d'_C\ge 3$ gives $N_T(P_i,P_j)\le \sum_{d'_C\ge 3} d'_C \le 6q_{\mathrm{fin}} \le 6\cdot 5202\cdot 10^8 < 10^{13}$.
\end{proof}

\subsection{Direct pair construction and pilot verification}

Given a pilot configuration $T$ and any tuple $I=(e_1,\dots,e_{k_{\mathrm{A}}-1})$ in \eqref{eq:add-branch} whose $k_{\mathrm{A}}$ cells $R_1,\dots,R_{k_{\mathrm{A}}}$ are all nonempty, we run the linear-time construction of \Cref{lem:add-order} directly on $T$ (without enumerating the procedure family $\mathcal P$) and test the at most $\binom{k_{\mathrm{A}}}{2}$ pairs among the resulting switch sets $(P_i)$ in $O(m)$ time to nominate the first disjoint pair $(P,Q)$ covering two cells $R_i\subseteq P$, $R_j\subseteq Q$ with $N_T(P,Q)\le 10^{13}$.
Because $(P,Q)$ are disjoint successful outputs of two members of $\mathcal P$ on $T$, \eqref{eq:add-pilot} together with $J\le (m+2)^{60010}$ guarantees that with probability at least $0.99$ over $T\sim\mu$, every nominated pair across all tuples $I$ simultaneously satisfies $c(P,Q)\le C_{\mathrm{pil}}\lceil \log_2(m+2)\rceil$ for $C_{\mathrm{pil}}\defeq 2^{60}$.

Because a $0.01$ probability of a poor pilot could still allow up to $2^m$ boundary states on that rare event, we amplify pilot quality to $1-2^{-m}$ before drawing the $k_{\mathrm{A}}$ evaluation banks.
Draw $L_{\mathrm{pil}}\defeq m+2$ independent pilot candidates.
For each candidate pilot, estimate $c(P,Q)$ for every nominated pair $(P,Q)$ by averaging $N_{T'}(P,Q)$ over
\begin{align*}
 M_{\mathrm{ver}} \defeq 2m^2 \bigl\lceil \log_2\bigl(2^{m+2} L_{\mathrm{pil}} h^{k_{\mathrm{A}}}\bigr) \bigr\rceil
\end{align*}
fresh independent configurations $T'\sim\mu$, and accept the first pilot candidate for which every empirical average is at most $C_{\mathrm{pil}}\lceil\log_2(m+2)\rceil + 1$ (defaulting to the first pilot candidate if none passes).
Since $0\le N_{T'}(P,Q)\le 2m$, Hoeffding's inequality and a union bound over all $L_{\mathrm{pil}} h^{k_{\mathrm{A}}}$ estimated pairs bound the probability that any empirical average deviates from $c(P,Q)$ by more than $1$ by $2^{-m-1}$.
Since $0.01^{L_{\mathrm{pil}}}\le 2^{-m-1}$, with probability at least $1-2^{-m}$ the selected pilot order satisfies
\begin{align}
 c(P,Q) \le C_{\mathrm{pil}}\lceil\log_2(m+2)\rceil + 2 \label{eq:add-good}
\end{align}
for every nominated pair $(P,Q)$.
Notice that pilot selection and verification are completely independent of the $k_{\mathrm{A}}$ evaluation banks, so they affect only the expected running time and never the unbiasedness or variance of \Cref{lem:add-variance}.

\subsection{Summing two banks via noncrossing boundary signatures}

To evaluate the Boolean mark-partition function $f$ from medial circles, place each of the $\le r$ marked vertices inside its primal vertex disc, let $p_{\mathrm{mark}}\defeq \binom{r}{2}$, and for each unordered pair of distinct marks fix a reference path in the connected plane drawing along the medial edge bands (allowing deterministically closed linking edges).
Assign every closed switch ($T_e=0$) on both of its passages the $p_{\mathrm{mark}}$-bit word indicating which reference paths traverse edge $e$, and assign open switches ($T_e=1$) the zero word (since the band axis crosses both medial passages of a closed switch and neither passage of an open switch).
Taking the bitwise exclusive-OR (XOR) around any medial circle records the parity of crossings with each reference path, which by Jordan separation on the sphere equals $1$ precisely for mark pairs separated by that circle.
Because the complementary regions form the tree $\mathcal D$, two marks lie in different open primal components if and only if at least one medial circle separates them, which is decided by the bitwise OR of the circle XOR-words over all medial circles.

Now fix a tuple $I=(e_1,\dots,e_{k_{\mathrm{A}}-1})$ with all $k_{\mathrm{A}}$ cells nonempty, its nominated cells $R_i\subseteq P$ and $R_j\subseteq Q$ ($P\cap Q=\varnothing$), one choice of the remaining $k_{\mathrm{A}}-2$ bank indices, and one of the $2^{k_{\mathrm{A}}-1}$ pivot forcings in $D_I f$ (while the centred scalar factors $\prod_{u=1}^{k_{\mathrm{A}}-1}(X^{u,j_u}_{e_u}-p_{e_u})$ retain their unforced sampled bits).
Cut all switches in $P\cup R_j$ and route all exterior wires using the fixed assignments on the other $k_{\mathrm{A}}-2$ cells and pivots.
Let $a$ denote the number of boundary wire ends on $P$ whose exterior routed paths terminate at $R_j$ (in either direction).
If $T'$ is formed by completing $P$, $R_j$, and the $k_{\mathrm{A}}-1$ forced pivot switches with fresh independent $\mu$-bits, so that averaging over the exterior $k_{\mathrm{A}}-2$ bank draws and this fresh completion gives $T'$ the exact product distribution $\mu$, then changing the $k_{\mathrm{A}}-1$ pivot bits can create at most $2(k_{\mathrm{A}}-1)$ new directed passages (at most two turns per switch), and each passage between $P$ and $R_j$ contributes two endpoints on $P$ (an exit and a return), giving
\begin{align}
 a \le 2 N_{T'}(P,R_j) + 4k_{\mathrm{A}} \le 2 N_{T'}(P,Q) + 4k_{\mathrm{A}}. \label{eq:add-width}
\end{align}

Restoring $R_j$ using a sample $X^{j,j_j}_{R_j}$ from bank $j$ pairs up the $a$ boundary ends on $P$ into $a/2$ directed chords across the complement of the thickened tree disc $D_P$ (leaving exterior paths from $P$ back to $P$ untouched), accumulates a $p_{\mathrm{mark}}$-bit XOR word along each of those $a/2$ chords, and closes some internal circles yielding a single $p_{\mathrm{mark}}$-bit combined OR word.
Because the $a/2$ chords are pairwise disjoint inside the topological disc $S^2\setminus D_P$, their endpoints along the fixed cyclic order of the $a$ active ends around $\partial D_P$ form a \emph{noncrossing matching}, uniquely determined by an $a$-bit balanced parenthesis string (at most $2^a$ matchings, as incoming and outgoing boundary ends alternate or have fixed directions) together with at most $(a/2+1)p_{\mathrm{mark}}$ word bits, yielding at most $2^{(p_{\mathrm{mark}}+1)a + p_{\mathrm{mark}}}$ distinct \emph{signatures} in total.
Grouping the $B$ samples of bank $j$ by signature and summing their scalar factors takes $\softO(h^{O(1)}B)$ operations.
Scanning the $B$ samples of bank $i$ (restoring $P$ with $X^{i,j_i}_{R_i}$) and pairing each against every occupied signature of bank $j$ evaluates the entire $B^2$ double sum for this exterior tuple and forcing.

\begin{algorithm}[tb]
\caption{Unbiased additive estimator for a marked planar connectivity test}\label{alg:add-alg}
\begin{algorithmic}[1]
\Require Plane multigraph $G$ of size $h$ with dyadic open probabilities, $r$-mark Boolean test $f$, target $x\in(0,1/4]$
\State Connect components with zero-probability edges, test $L_{\mathrm{pil}}=m+2$ pilots, and fix the verified $\gamma$-order and nominated pairs $(P,Q)$ of \Cref{lem:add-order}
\State Set $B$ to the least power of $2$ at least $256 h^2 x^{-2/k_{\mathrm{A}}}$, rounding $x$ down to a power of $2$
\State Draw $k_{\mathrm{A}}$ independent banks of $B$ configurations each from $\mu$
\State Expand $Q_\varnothing$ via \eqref{eq:add-telescope} to depth $k_{\mathrm{A}}-1$, accumulating all direct depth-$a$ terms ($a<k_{\mathrm{A}}-1$)
\For{each depth-$(k_{\mathrm{A}}-1)$ tuple $I=(e_1,\dots,e_{k_{\mathrm{A}}-1})$}
   \If{some cell $R_u$ ($1\le u\le k_{\mathrm{A}}$) is empty}
      \State Factor out bank $u$'s scalar average and evaluate \eqref{eq:add-branch} over the remaining $k_{\mathrm{A}}-1$ banks
   \Else
      \State Evaluate \eqref{eq:add-branch} for each of the $2^{k_{\mathrm{A}}-1}$ forcings by grouping bank $j$ on $R_j\subseteq Q$ by noncrossing signature and joining with bank $i$ on $R_i\subseteq P$
   \EndIf
\EndFor
\State \Return the accumulated exact dyadic rational sum $Z$
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:additive}]
With $B\ge 256 h^2 x^{-2/k_{\mathrm{A}}}$, \Cref{lem:add-variance} gives $\E[Z]=\E[f]$ and $\Var[Z]\le 4^{k_{\mathrm{A}}-1} h^{2k_{\mathrm{A}}} (256 h^2)^{-k_{\mathrm{A}}} x^2 \le x^2$.
Conditional on a verified pilot satisfying \eqref{eq:add-good}, combining \eqref{eq:add-width} with \Cref{lem:add-mgf} at $\theta = 2(p_{\mathrm{mark}}+1)\ln 2$ bounds the expected number of signatures per exterior tuple by
\begin{align*}
 \E\bigl[2^{(p_{\mathrm{mark}}+1)a + p_{\mathrm{mark}}}\bigr]
 \le 2^{4k_{\mathrm{A}}(p_{\mathrm{mark}}+1)+p_{\mathrm{mark}}}
     \exp\Bigl(c(P,Q)\,\frac{\mathrm{e}^{3\theta}-1}{3}\Bigr)
 \le h^{O_r(1)}.
\end{align*}
On the exceptional event of probability at most $2^{-m}$ that \eqref{eq:add-good} fails, the number of occupied signatures is trivially at most $\min\{B,2^m\}\le 2^m$, contributing at most $2^{-m}\cdot 2^m = 1$ in expectation.
Thus each of the $B^{k_{\mathrm{A}}-2}$ exterior tuples for a nonempty-cell tuple $I$ takes $\softO(h^{O_r(1)}B)$ expected work, while direct terms and empty-cell tuples evaluate at most $B^{k_{\mathrm{A}}-1}$ terms directly.
Summing over $O(h^{k_{\mathrm{A}}})$ tuples gives expected work $\softO(h^{C_{\mathrm{A}}} B^{k_{\mathrm{A}}-1}) = \softO(h^{C_{\mathrm{A}}} x^{-2(k_{\mathrm{A}}-1)/k_{\mathrm{A}}}) \le \softO(h^{C_{\mathrm{A}}} x^{-(2-\delta_{\mathrm{A}})})$ since $2/k_{\mathrm{A}} > 3/(2k_{\mathrm{A}})=\delta_{\mathrm{A}}$.
Finally, because every $p_e$ has denominator dividing $2^b$ and $B$ is a power of $2$, every term in \Cref{alg:add-alg} has denominator dividing $2^{(k_{\mathrm{A}}-1)b} B^{k_{\mathrm{A}}}$ and polynomial integer numerator bounds, so exact dyadic accumulation uses bit length $O(b+\log(h/x))$ and adds only polylogarithmic bit-operation overhead.
\end{proof}

\section{Relative approximation for a single planar pair}\label{sec:relative}

In this section we convert the sub-$\varepsilon^{-2}$ additive estimator of \Cref{thm:additive} into a sub-$\eta^{-2}$ \emph{relative} scalar estimator for a single two-terminal connection probability $q=\Pr[s\leftrightarrow t]$ in a plane graph of size $h$, even when $q$ is exponentially small (\Cref{prop:rel-scalar}).
We first isolate compulsory low-probability ``jump'' edges (\Cref{lem:rel-jumps}) to reduce to graphs whose edge probabilities are at least $1/2$.
We then slice the graph into probability layers of crossing probability $\approx \eta^g$, generate $D=\Theta(h^{O(1)}\eta^{-2/3})$ crossing configurations per layer, and combine them via a three-colour, seven-term inclusion--exclusion sum (\Cref{lem:rel-seven}) that cancels first- and second-order layer fluctuations while bounding interface states to $O(1)$ crossing components (\Cref{lem:rel-transfer}).

Throughout this section and \Cref{sec:prepared}, let $G=(V,E)$ be a plane multigraph of size $h\defeq 2+|V|+|E|$ with terminals $s,t\in V$, open probabilities $(p_e)_{e\in E}$, product distribution $\mu$, connection event $F_{s,t}\defeq \{s\leftrightarrow t\}$, restricted measure $\mu_{F_{s,t}}\defeq \mu|_{F_{s,t}}$, vertex reachabilities $q_v\defeq \Pr[s\leftrightarrow v]$, and target probability $q\defeq q_t$.
We delete edges with $p_e=0$, restrict to the positive-probability component of $s$ (deciding $q\in\{0,1\}$ by graph search and restoring unused independent bits when configurations are returned), and measure internal costs using mantissa-exponent probability arithmetic after reading the input once.

\begin{proposition}\label{prop:rel-scalar}
There is an absolute constant $C_0\ge 2$ such that for every $0<\eta\le 1/4$, one can estimate $q=\Pr[s\leftrightarrow t]$ within relative error $\eta$ with probability at least $3/4$ in time $\softO(h^{C_0}\eta^{-s_0})$, where $s_0\defeq 2-\delta_{\mathrm{A}}/40$ and $\delta_{\mathrm{A}}$ is the exponent saving of \Cref{thm:additive}.
\end{proposition}

\subsection{Factoring out low-probability jump edges}

An edge $e=uv$ with very small open probability $p_e$ either spans a small change in $-\log_2 q_v$ (in which case open paths rarely need $e$ and deleting $e$ loses negligible probability) or spans a large drop in $-\log_2 q_v$ (in which case, whenever $e$ is open on $F_{s,t}$, almost every open $s$-$t$ path must traverse $e$ forward).
The following decomposition exploits this dichotomy both here and in \Cref{sec:prepared}.

\begin{lemma}\label{lem:rel-jumps}
Let $0<\gamma_0<1/8$.
Given simultaneous constant-factor estimates of $q_v$ for all $v\in V$, we can construct in polynomial time a family of pairwise disjoint subevents of $F_{s,t}$ whose total probability is at least $(1-\gamma_0)q$ and equals
\begin{align}
 d_* \sum_W \Biggl(\prod_{e\in W}\frac{p_e}{1-p_e}\Biggr)\Biggl(\prod_{j\in\mathcal I(W)} \tau_j\Biggr), \label{eq:rel-words}
\end{align}
where $W$ ranges over directed source-to-sink paths in an acyclic digraph on $O(h)$ vertices, $d_*$ is the probability that all ``jump'' edges defined below are closed, and each $\tau_j$ is a two-terminal connection probability in a plane graph whose edge open probabilities all lie in $[1/2,1]$.
There are $O(h^2)$ distinct queries $\tau_j$ across the entire digraph, and along any single path $W$ the subgraphs for $j\in\mathcal I(W)$ use pairwise disjoint original edge sets and have total expanded size $O(h\log(h/\gamma_0))$.
\end{lemma}
\begin{proof}
Let $b_v\in\mathbb Z$ estimate $a_v\defeq -\log_2 q_v$ within an absolute additive constant $c_1$, and choose $L_{\mathrm{jmp}}$ to be a sufficiently large integer multiple of $\lceil\log_2(h/\gamma_0)\rceil$.
First delete every edge $uv$ with $-\log_2 p_{uv} > |b_u-b_v| + L_{\mathrm{jmp}}$.
For any vertex $y$, if a simple open path from $s$ to $y$ traverses $uv$ from $u$ to $v$, its prefix $s\leftrightarrow u$, the edge $uv$, and its suffix $v\leftrightarrow y$ occur on disjoint edge sets.
By the van den Berg--Kesten inequality followed by Harris's inequality ($q_y\ge q_v\Pr[v\leftrightarrow y]$), the probability of such a traversal is at most
\begin{align*}
 q_u p_{uv}\Pr[v\leftrightarrow y]
 \le q_u p_{uv}\frac{q_y}{q_v}
 \le q_y\,2^{2c_1-L_{\mathrm{jmp}}}.
\end{align*}
Summing over both orientations of all deleted edges loses at most $\frac14\gamma_0 q_y$ at every vertex $y\in V$.
In the rest of the proof, update $q_v$ and $a_v$ to refer to the retained graph (increasing $c_1$ by $1$).

Call a remaining edge $e=uv$ with $|b_u-b_v|\ge 20 L_{\mathrm{jmp}}$ a \emph{jump}, orient $e$ from its smaller-$b$ endpoint to its larger-$b$ endpoint, and let $m_e\defeq \frac12(b_u+b_v)$ be its midpoint.
By Harris's inequality ($q_v\ge q_u p_e$), every jump satisfies $p_e\le q_v/q_u \le 2^{2c_1-20L_{\mathrm{jmp}}}$.
We discard two rare subevents from $F_{s,t}$:
\begin{enumerate}
\item some jump $e$ is open while an open $s$-$t$ path avoids $e$: by independence of $e$ and $\{s\leftrightarrow t\text{ off }e\}$, this event has probability at most $\sum_{e\text{ jump}} p_e q \le h\,2^{2c_1-20L_{\mathrm{jmp}}} q$, and
\item some simple open $s$-$t$ path visits a vertex $u$ before a vertex $v$ with $a_u-a_v > L_{\mathrm{jmp}}$ (so $q_u/q_v < 2^{-L_{\mathrm{jmp}}}$): splitting the path into its three edge-disjoint segments $s\leftrightarrow u$, $u\leftrightarrow v$, and $v\leftrightarrow t$, note that $\{s\leftrightarrow v\}\cap\{v\leftrightarrow u\}\subseteq \{s\leftrightarrow u\}$ and $\{s\leftrightarrow v\}\cap\{v\leftrightarrow t\}\subseteq F_{s,t}$ imply $\Pr[u\leftrightarrow v]\le q_u/q_v$ and $\Pr[v\leftrightarrow t]\le q/q_v$ by Harris's inequality, so the van den Berg--Kesten inequality bounds their joint probability by
\begin{align*}
 q_u \Pr[u\leftrightarrow v] \Pr[v\leftrightarrow t]
 \le q_u \cdot \frac{q_u}{q_v} \cdot \frac{q}{q_v}
 = q\,\Bigl(\frac{q_u}{q_v}\Bigr)^2
 \le q\,2^{-2L_{\mathrm{jmp}}}.
\end{align*}
\end{enumerate}
Summing over at most $h^2$ pairs $(u,v)$ and choosing $L_{\mathrm{jmp}}$ with a sufficiently large constant prefactor bounds both exclusions together by $\frac12\gamma_0 q$.

On every surviving configuration of $F_{s,t}$, every simple open $s$-$t$ path traverses the exact set of open jumps in forward order of increasing $m_e$, and between any two consecutive open jumps $e=(u_1,v_1)$ and $e'=(u_2,v_2)$ all intermediate vertices $w$ on the path satisfy $m_e < b_w < m_{e'}$ (since $b_{v_1}\ge m_e+10L_{\mathrm{jmp}}$, $b_{u_2}\le m_{e'}-10L_{\mathrm{jmp}}$, and $b$ never decreases along the path by more than $L_{\mathrm{jmp}}+2c_1$).
Introduce dummy source and sink jumps $e_{-\infty}$ (at $-\infty$ with head $s$) and $e_{+\infty}$ (at $+\infty$ with tail $t$), and form an acyclic digraph with an arc $j=(e,e')$ whenever $m_e<m_{e'}$ and the head of $e$ and tail of $e'$ both have $b$-values strictly inside $(m_e,m_{e'})$, letting $\tau_j$ be their connection probability via non-jump edges inside the induced vertex set $\{w : m_e<b_w<m_{e'}\}$.
Requiring a directed path $W$ from $e_{-\infty}$ to $e_{+\infty}$ to have precisely the real jumps on $W$ open, all other jumps closed, and every non-jump connection $j\in\mathcal I(W)$ present partitions the surviving subevent of $F_{s,t}$ into disjoint events whose probabilities sum to \eqref{eq:rel-words} with $d_*\defeq \prod_{e\text{ jump}}(1-p_e)$ (leaving initially deleted edges unrestricted).
Finally, every retained non-jump edge has $p_e\ge 2^{-21L_{\mathrm{jmp}}}$ by the deletion rule.
Replacing $e$ by a series chain of $\lfloor -\log_2 p_e\rfloor$ edges of probability $1/2$ and one edge of probability $2^{\lfloor -\log_2 p_e\rfloor}p_e\in(1/2,1]$ preserves planar connectivity, and disjointness of the open intervals $(m_e,m_{e'})$ along $W$ bounds the total expanded size along $W$ by $O(h L_{\mathrm{jmp}})=O(h\log(h/\gamma_0))$.
\end{proof}

\subsection{Probability layers for moderate open probabilities}\label{sec:rel-layers}

Assume now that $p_e\in[1/2,1]$ for every $e\in E$.
Set
\begin{align*}
 &g \defeq \frac{\delta_{\mathrm{A}}}{200}, &
 &a \defeq \frac{g}{100}, &
 &K \defeq \Bigl\lceil \frac{20}{g}\Bigr\rceil.
\end{align*}
If $h>\eta^{-a}$ or $\eta\ge 2^{-\lceil 100/g\rceil}$, averaging $O(\eta^{-2})$ runs of \Cref{thm:ordinary}(a) takes $\softO(h^2\eta^{-2})$ time, and the factor $\eta^{-(2-s_0)}\le \eta^{-\delta_{\mathrm{A}}/40}$ is absorbed into $O(h^{C_0})$ since $\eta^{-1}<h^{1/a}=h^{100/g}$.
Assume henceforth that $h\le \eta^{-a}$ and $\eta < 2^{-\lceil 100/g\rceil}$.
Round each $p_e$ upwards to an exact dyadic rational $p_e'\in[p_e, p_e+\eta/(1000h)]\cap[1/2,1]$.
Conditioning one edge at a time shows that increasing $p_e$ to $p_e'$ multiplies the probability of any increasing event by at most $p_e'/p_e\le 1+\eta/(500h)$, distorting $q$ by at most $\exp(\eta/500)$.
Run \Cref{thm:ordinary}(a) and constant-factor averages to obtain integers $b_v\ge 0$ ($b_s=0$) within additive error $2$ of $-\log_2 q_v$ for all $v\in V$, with failure probability at most $1/100$.

Set $\ell\defeq \lceil g\log_2(1/\eta)\rceil$, $\tau\defeq 2^{-\ell}$, and $m\defeq \lfloor b_t/\ell\rfloor$.
If $m\le 2$, then $q\ge \tau^3/4$, and a single two-mark call to \Cref{thm:additive} at precision $x=\eta\tau^4/100$ estimates $q$ within relative error $\eta$ with high probability in time $\softO(h^{C_{\mathrm{A}}}(\eta^{1+4g})^{-(2-\delta_{\mathrm{A}})})\le \softO(h^{C_0}\eta^{-s_0})$.
Assume $m\ge 3$.
Assign each vertex $v$ to bucket $\min\{m-1,\lfloor b_v/\ell\rfloor\}$ and each edge to layer $1+\max\{\text{bucket}(u),\text{bucket}(v)\}$.
Since $p_{uv}\ge 1/2$, Harris's inequality gives $|\log_2 q_u-\log_2 q_v|\le 1$ and hence $|b_u-b_v|\le 5 < \ell$, so no edge skips a bucket.
For $1\le i<m$, let the port set $D_i$ consist of all vertices in bucket $i-1$ adjacent to bucket $i$, and set $D_0\defeq \{s\}$, $D_m\defeq \{t\}$.
Include $D_{i-1}\cup D_i$ in layer $i$ (as isolated vertices if needed), so $D_0,\dots,D_m$ are pairwise disjoint and consecutive layers share only their common port set.

For a layer interval $I=[u_0,v_0]\subseteq\{1,\dots,m\}$, let $z_I$ be the probability that $D_{u_0-1}\leftrightarrow D_{v_0}$ inside layers $u_0,\dots,v_0$, and let $z_i\defeq z_{\{i\}}$.
Define scales $\theta_i\defeq \tau^i$ for $0\le i<m$, $\theta_m\defeq q$, ratios $d_i\defeq \theta_i/\theta_{i-1}$, and $d_I\defeq \prod_{i\in I} d_i$ (so $\prod_{i=1}^m d_i = q$).
Every $x\in D_i$ has $q_x$ within a factor $256$ of $\theta_i$.
Setting $B_1\defeq (256 h)^2$, Harris's inequality summed over port pairs ($\Pr[x\leftrightarrow y]\le q_y/q_x$ for $x\in D_{u_0-1}$, $y\in D_{v_0}$) and disjoint occurrence of reaching $D_{i-1}$ before crossing layer $i$ to reach any $y\in D_i$ ($q_y\le z_i\sum_{x\in D_{i-1}} q_x$) give
\begin{align}
 &\frac{\tau^2}{4} \le d_i \le 4\tau, &
 &z_I \le B_1 d_I, &
 &\frac{d_i}{B_1} \le z_i \le 4 B_1 \tau \le \eta^{g/2}, \label{eq:rel-cross}
\end{align}
where the last inequality uses $h\le \eta^{-a}$ and $\eta^g\le 2^{-100}$.

\subsection{Three-colour inclusion--exclusion}

Let $L_i$ denote the product measure of layer $i$ restricted to the crossing event $\{D_{i-1}\leftrightarrow D_i\text{ in layer }i\}$ (of mass $z_i$).
One empirical \emph{record} for layer $i$ draws $M_{\mathrm{rec}}\defeq \lceil 4 B_1/\tau^2\rceil$ independent layer-$i$ configurations from $\mu$, sets $W_i$ to the fraction that cross from $D_{i-1}$ to $D_i$, and when $W_i>0$ selects $Y_i$ uniformly among those crossing configurations.
Then $\E[W_i\delta_{Y_i}]=L_i$ and $\E[W_i^2]=z_i^2 + z_i(1-z_i)/M_{\mathrm{rec}}\le z_i^2 + z_i\tau^2/(4B_1)\le 2z_i^2$ by \eqref{eq:rel-cross}.
Let $\widehat L_i$ be the empirical measure averaging $D\defeq \lceil P\eta^{-2/3}\rceil$ independent records in layer $i$, independently across layers, where $P$ is a polynomial in $h$ chosen below.

Colour the layers $i\in\{1,\dots,m\}$ cyclically with three colours $(i\bmod 3)+1\in\{1,2,3\}$.
For each nonempty colour subset $S\subseteq\{1,2,3\}$, let $T_S$ integrate $\mathbf{1}\{F_{s,t}\}$ against the product across layers using $\widehat L_i$ on layers whose colour lies in $S$ and the exact restricted measure $L_i$ on unselected layers, reusing the same records across all seven subsets $S$.
Define the seven-term inclusion--exclusion estimator
\begin{align}
 Z_{\mathrm{rel}} \defeq \sum_{\varnothing\ne S\subseteq\{1,2,3\}} (-1)^{|S|+1} T_S. \label{eq:rel-seven}
\end{align}
Using three colours serves two purposes simultaneously.
First, cancelling all single-colour and two-colour fluctuations reduces the required record count per layer from $\Theta(\eta^{-1})$ to $D=\Theta(h^{O(1)}\eta^{-2/3})$, so pairs of bounding records ($D^2=\Theta(h^{O(1)}\eta^{-4/3})\ll \eta^{-2}$) remain strictly subquadratic in $1/\eta$.
Second, every unselected gap between consecutive selected layers has width at most two layers, keeping its crossing probability bounded below by $\Omega(\tau^4/h^{O(1)})$.

\begin{lemma}\label{lem:rel-seven}
For $P\ge 2^{40} h B_1^6$, we have $\E[Z_{\mathrm{rel}}]=q$ and $\Var[Z_{\mathrm{rel}}]\le 2^{-40}\eta^2 q^2$.
\end{lemma}
\begin{proof}
Because every configuration in $F_{s,t}$ crosses every layer $i$, replacing $\mu$ on layer $i$ by $L_i$ leaves the integral of $\mathbf{1}\{F_{s,t}\}$ equal to $q$, so $\E[T_S]=q$ for every $S$ and $\E[Z_{\mathrm{rel}}]=q\sum_{\varnothing\ne S}(-1)^{|S|+1}=q$.
Expand $\widehat L_i = L_i + \Delta_i$ into expectation plus centred fluctuation.
In the multilinear expansion of \eqref{eq:rel-seven}, a nonempty subset $U\subseteq\{1,\dots,m\}$ of $\Delta_i$-factors receives total coefficient $\sum_{S\supseteq \mathrm{colours}(U)} (-1)^{|S|+1}$, which vanishes by binomial cancellation unless $\mathrm{colours}(U)=\{1,2,3\}$ (requiring in particular $|U|\ge 3$).
Distinct subsets $U\ne U'$ yield orthogonal multilinear terms by conditioning on all layers except one in $U\triangle U'$.

For a fixed subset $U$ meeting all three colours, let $\mathcal I(U)$ be the set of maximal contiguous layer intervals in $\{1,\dots,m\}\setminus U$, so $|\mathcal I(U)|\le |U|+1$.
Viewing measures on layer $i$ as column vectors, the covariance operator $\E[\Delta_i\Delta_i^{\mathsf T}] = D^{-1}(\E[W_i^2\delta_{Y_i}\delta_{Y_i}^{\mathsf T}]-L_i L_i^{\mathsf T})$ is dominated in the positive semidefinite order by the nonnegative diagonal operator $D^{-1}\E[W_i^2\delta_{Y_i}\delta_{Y_i}^{\mathsf T}]$.
Tensoring across $i\in U$ preserves positive semidefinite domination and fixes identical configurations on $U$ in both copies of the test $\mathbf{1}\{F_{s,t}\}$, while in each copy $F_{s,t}$ still requires an independent crossing of every maximal interval $I\in\mathcal I(U)$.
By \eqref{eq:rel-cross} and $\prod_{i=1}^m d_i = q$, the second moment of the $U$-term is therefore at most
\begin{align*}
 D^{-|U|} \Biggl(\prod_{i\in U} 2z_i^2\Biggr)\Biggl(\prod_{I\in\mathcal I(U)} z_I^2\Biggr)
 \le D^{-|U|} \Biggl(\prod_{i\in U} 2 B_1^2 d_i^2\Biggr)\Biggl(\prod_{I\in\mathcal I(U)} B_1^2 d_I^2\Biggr)
 \le q^2 B_1^2 \Bigl(\frac{2 B_1^4}{D}\Bigr)^{|U|}.
\end{align*}
Summing over all subsets $U\subseteq\{1,\dots,m\}$ of size $j\ge 3$ (using $m\le h$ and $D\ge P\eta^{-2/3}\ge 2^{40} h B_1^6 \eta^{-2/3}$) gives
\begin{align*}
 \frac{\Var[Z_{\mathrm{rel}}]}{q^2}
 &\le B_1^2 \sum_{j=3}^m \binom{m}{j}\Bigl(\frac{2B_1^4}{D}\Bigr)^j \\
 &\le B_1^2 \sum_{j=3}^\infty \frac{(2h B_1^4/D)^j}{j!}
 \le 2^{-40}\eta^2. \qedhere
\end{align*}
\end{proof}

\subsection{Evaluating the seven terms via bounded-crossing transfer matrices}

In each selected layer $i$, discard any empirical record whose configuration contains more than $K$ open components touching both $D_{i-1}$ and $D_i$, and let $T'_S$ denote the integral with this truncation.
Having $K+1$ distinct components touch both port sets requires $K+1$ edge-disjoint crossings of layer $i$.
Combining these with the disjoint prefix crossing $D_0\leftrightarrow D_{i-1}$ and suffix crossing $D_i\leftrightarrow D_m$ via the van den Berg--Kesten inequality and \eqref{eq:rel-cross} yields
\begin{align*}
 0 \le \E[T_S - T'_S]
 \le \sum_{i=1}^m z_{\{1,\dots,i-1\}} z_i^{K+1} z_{\{i+1,\dots,m\}}
 \le \sum_{i=1}^m B_1^2 \frac{q}{d_i} z_i^{K+1}
 \le m B_1^3 q \max_{1\le i\le m} z_i^K
 \le 2^{-40}\eta^3 q,
\end{align*}
since $z_i^K\le \eta^{gK/2}\le \eta^{10}$ and $m B_1^3 \le 2^{48} h^7 \le 2^{48}\eta^{-7a}$.

For each retained record in a selected layer, choose one representative vertex in each of its $\le K$ two-sided open components (treating $s$ and $t$ as single-representative outer boundaries).
Contracting open components inside that selected layer shows that only these $\le K$ representatives communicate across the layer between its left and right unselected gaps (while single-sided components preserve their port identifications on that side).
Thus dynamic programming across the sequence of gaps, each consisting of $0$, $1$, or $2$ unselected layers between consecutive selected layers (or $s,t$), needs only track the connectivity partition induced by the prefix on the $\le K$ left representatives together with $s$, a state space of size at most $J_{\mathrm{st}}\defeq \operatorname{Bell}(K+2)=O(1)$.
Empty ($0$-layer) gaps have deterministic transitions.
For a nonempty gap $l$ covering layer interval $I_l$ with $d(l)\in\{1,2\}$ selected bounding layers $E_l$, fixing the bounding record pair fixes a plane graph of size $O(h)$ in which each state-pair transition $(\sigma_1,\sigma_2)$ is a Boolean test on at most $2K+2$ marked vertices (applying the prefix partition $\sigma_1$ only after observing the planar marked partition so planarity is preserved).

Set
\begin{align*}
 &A_{\mathrm{tr}} \defeq 2 B_1^4(1+J_{\mathrm{st}}^2), &
 &P \defeq 2^{40}(1+J_{\mathrm{st}}^2)h B_1^6, &
 &P_2 \defeq 2^{60} h B_1^2(1+J_{\mathrm{st}}^2) A_{\mathrm{tr}}^2,
\end{align*}
and for each nonempty gap $l$ set $\rho_l\defeq \min\{1,\eta^2 D^{d(l)}/P_2\}$.
Estimate each transition entry independently via \Cref{thm:additive} at dyadic precision $x_l\le \tau^4\sqrt{\rho_l}/16$ (so $x_l^2\le \rho_l d_{I_l}^2$ by \eqref{eq:rel-cross}, as $|I_l|\le 2$), reusing that estimate wherever the tuple $(l,\text{bounding record indices},\sigma_1,\sigma_2)$ appears in the transfer-matrix product for $T''_S$.

\begin{lemma}\label{lem:rel-transfer}
Conditional on all layer records, $\E[T''_S\mid \text{records}]=T'_S$ and $\E\bigl[\Var[T''_S\mid\text{records}]\bigr]\le 2^{-40}\eta^2 q^2$.
\end{lemma}
\begin{proof}
Expanding the transfer-matrix product into sums over record-index tuples and state paths uses at most one transition entry per gap in each summand, so independence across distinct gaps gives $\E[T''_S\mid\text{records}]=T'_S$.
To bound the conditional variance, expand $(T''_S)^2$ over two independent uniform index tuples of selected layer records, and let $U$ be the random subset of selected layers where the two index tuples choose the \emph{same} record index (each selected layer belongs to $U$ independently with probability $1/D$).
On any shared transition entry, replace its second moment by squared expectation plus variance ($\le x_l^2\le \rho_l d_{I_l}^2$).
Subtracting $(T'_S)^2$ cancels the pure-expectation term and leaves sums over nonempty subsets $H'$ of gaps contributing variance factors.

For a fixed $(U,H')$, every gap $l\in H'$ must have its bounding selected layers inside $U$ ($E_l\subseteq U$) and matching state pairs in both copies.
Bounding each $l\in H'$ by $\rho_l d_{I_l}^2$ and allowing arbitrary right states in both copies introduces at most $J_{\mathrm{st}}^{2|H'|}$ state choices (as exact transitions across uninterrupted product intervals between variance gaps are deterministic on each configuration).
Every unremoved maximal interval $I$ between consecutive shared layers in $U$ (or endpoints) must still be crossed independently in both copies.
Integrating unshared records by their exact first-moment measures $L_i$ (dropping the $K$-component truncation for an upper bound) bounds each such interval pair by $z_I^2\le B_1^2 d_I^2$, while shared layers $i\in U$ integrate to $\E[W_i^2]\le 2z_i^2\le 2 B_1^2 d_i^2$.
Hence a fixed pair $(U,H')$ contributes at most $q^2 B_1^2 (2 B_1^4)^{|U|} J_{\mathrm{st}}^{2|H'|}\prod_{l\in H'}\rho_l$.

Distinguishing one gap $l\in H'$ (overcounting) and summing over the remaining subsets of the at most $|U|$ other gaps with $E_{l'}\subseteq U$ multiplies $(2B_1^4)^{|U|}$ by $(1+J_{\mathrm{st}}^2)^{|U|}$, producing $A_{\mathrm{tr}}^{|U|}$.
Since each selected layer enters $U$ independently with probability $1/D$ and $D\ge h A_{\mathrm{tr}}\ge m A_{\mathrm{tr}}$,
\begin{align*}
 \E_U\bigl[A_{\mathrm{tr}}^{|U|}\mathbf{1}\{E_l\subseteq U\}\bigr]
 \le \Bigl(\frac{A_{\mathrm{tr}}}{D}\Bigr)^{d(l)}\Bigl(1+\frac{A_{\mathrm{tr}}-1}{D}\Bigr)^m
 \le \mathrm{e}\Bigl(\frac{A_{\mathrm{tr}}}{D}\Bigr)^{d(l)}.
\end{align*}
Summing over at most $h$ gaps $l$ with $\rho_l\le \eta^2 D^{d(l)}/P_2$ yields
\begin{align*}
 \frac{\E\bigl[\Var[T''_S\mid\text{records}]\bigr]}{q^2}
 &\le \mathrm{e} B_1^2 J_{\mathrm{st}}^2 \sum_l \rho_l \Bigl(\frac{A_{\mathrm{tr}}}{D}\Bigr)^{d(l)} \\
 &\le \frac{\mathrm{e} h B_1^2 J_{\mathrm{st}}^2 \eta^2 A_{\mathrm{tr}}^2}{P_2}
 \le 2^{-40}\eta^2. \qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of \Cref{prop:rel-scalar}]
For graphs with $p_e\ge 1/2$, evaluate \eqref{eq:rel-seven} using $T''_S$ and clip negative outputs to $0$.
By \Cref{lem:rel-seven,lem:rel-transfer} and the truncation bias bound $\le 7\cdot 2^{-40}\eta^3 q$, Chebyshev's inequality gives relative error at most $\eta$ with probability $>4/5$ on valid height estimates, and capping work at a large constant multiple of its expectation preserves success probability $\ge 3/4$.
Let $s_{\mathrm{A}}\defeq 2-\delta_{\mathrm{A}}$ and $\alpha\defeq \frac23 d(l)\in\{2/3,4/3\}$.
Computing the $J_{\mathrm{st}}^2 D^{d(l)} = O_K(h^{O(1)}\eta^{-\alpha})$ additive calls for gap $l$ at precision $x_l=\Theta(\tau^4\sqrt{\rho_l})$ (where $\tau\ge \eta^g/2$ and $\rho_l=\min\{1,\Theta(h^{O(1)}\eta^{2-\alpha})\}$) costs, up to $h^{O(1)}$ and logarithmic factors,
\begin{align*}
 \eta^{-\alpha - 4g s_{\mathrm{A}}} + \eta^{-\alpha - (1-\alpha/2+4g)s_{\mathrm{A}}},
\end{align*}
whose larger exponent (attained at $\alpha=4/3$) is $\frac43 + (\frac13+4g)(2-\delta_{\mathrm{A}})\le 2-\frac{\delta_{\mathrm{A}}}{3}+8g \le 2-\frac{\delta_{\mathrm{A}}}{10}$.
Record generation ($\eta^{-2/3-2g}$), matrix products ($\eta^{-4/3}$), and exact dyadic accumulation of $O(h\log(h/\eta))$-bit rationals are all smaller.

Finally, for general open probabilities $p_e\in(0,1]$, apply \Cref{lem:rel-jumps} with $\gamma_0=\eta/100$ using constant-factor estimates from \Cref{thm:ordinary}(a).
Estimate each positive $\tau_j$ among the $O(h^2)$ moderate-probability subproblems to relative error $\eta/(100h)$ (amplified by medians to simultaneous failure probability $\le 1/100$) and evaluate the positive DAG sum \eqref{eq:rel-words} by dynamic programming in reverse topological order.
Because every path $W$ multiplies at most $h+1$ positive estimates, relative errors add to at most $\eta$, and the expanded subproblem sizes $\softO(h)$ add only fixed powers of $h$ and $\log(1/\eta)$, proving the exponent $s_0=2-\delta_{\mathrm{A}}/40$.
\end{proof}

\section{Prepared sampling with second-moment control against tests}\label{sec:prepared}

When a sequential exploration crosses a small planar subgraph into a downstream region, the downstream continuation acts as an arbitrarily rare nonnegative test $f$ on the subgraph's sampled configuration.
A second-moment bound on the scalar weight $\E[Z^2]=O(q^2)$ alone gives no control over $\E[Z^2 f(Y)]$ when $\mu_{F_{s,t}}(f)\ll q$.
In this section we prove \Cref{thm:prepared}: after polynomial-time preparation on a plane graph of size $h$, we can draw weighted configurations $(Z,Y)$ in \emph{subquadratic} expected time $\softO(h^{2-c_\ell})$ satisfying the uniform second-moment bound $\E[Z^2 f(Y)]\le O(q)\mu_{F_{s,t}}(f)$ against \emph{every} nonnegative test $f$.
The key device is to cut the graph at narrow height interfaces and assign a small positive dummy reward to reaching every intermediate interface port.
This lower-bounds the continuation value at every surviving prefix and charges all rejected coin probes to disjoint dummy terminations, while disappearing from the final returned weight.

\begin{theorem}\label{thm:prepared}
Let $s_0=2-\delta_{\mathrm{A}}/40$ be the exponent of \Cref{prop:rel-scalar}.
There exist absolute constants $C\ge 2$ and $0<c_\ell<1$ providing the following guarantees for two-terminal connection $F_{s,t}=\{s\leftrightarrow t\}$ of probability $q=\Pr[F_{s,t}]$ in a plane multigraph of size $h$ with arbitrary open probabilities:
\begin{enumerate}
\item[(a)] \emph{(Unbiased low-variance scalar.)}
For every $0<u\le 1$, an estimator produces a nonnegative scalar $Z$ in expected time $\softO(h^C u^{-s_0})$ coupling to an idealised variable satisfying $\E[Z]=q$ and $\E[Z^2]\le (1+u^2)q^2$.
\item[(b)] \emph{(Subquadratic prepared configuration sampler.)}
After $\softO(h^C)$ preparation work (which builds reusable tables valid with high probability), each fresh production call runs in expected time $\softO(h^{2-c_\ell})$ using independent randomness and outputs a nonnegative weighted configuration $(Z,Y)$ whose idealised counterpart satisfies, for every nonnegative function $f\ge 0$,
\begin{align}
 \E[Z f(Y)] = \mu_{F_{s,t}}(f)
 \quad\text{and}\quad
 \E[Z^2 f(Y)] \le O(1)\,q\,\mu_{F_{s,t}}(f). \label{eq:prep-contract}
\end{align}
\end{enumerate}
In both parts, the finite execution couples to the idealised process within any prescribed discrepancy probability $\delta_{\mathrm{cpl}}>0$ and relative numerical precision at polylogarithmic cost in their reciprocals.
\end{theorem}

\begin{proof}[Proof of \Cref{thm:prepared}\textup{(a)}]
Assume $q>0$ (after support search) and obtain a scale estimate $b\in[q/2,2q]$ via \Cref{thm:ordinary}(a).
Set $\eta_0\defeq c_1 u \le 1/128$ for a small constant $c_1>0$, choose $\xi>0$ below both $c_1 \eta_0^2$ and the coupling allowance, let $\eta_j\defeq \eta_0 2^{-j}$, and let $L$ be the least integer with $\eta_L\le \xi$.
For any $j\ge 0$, let $A_j$ denote a call to \Cref{prop:rel-scalar} at relative error $\eta_j$, amplified by medians to failure probability at most $\min\{\eta_j^2, \xi 2^{-j-5}\}$ and clipped to $[b/8,8b]$, so that $\E[(A_j-q)^2]=O(\eta_j^2 q^2)$.

For $0\le j<L$, set $b_j\defeq 4b\eta_j$ and let $D_j$ be the difference $A'_{j+1}-A''_j$ of two independent calls clipped to $[-b_j,b_j]$ (which is unclipped whenever both calls succeed, shifting expectations by $O(\xi q)$ in total).
Fix a rational exponent $r\in(s_0,2)$, draw a single level $J\in\{0,\dots,L-1\}$ with probability $\pi_j\propto 2^{-\lfloor r j\rfloor}$, and evaluate only the three calls appearing in
\begin{align*}
 Z_0 \defeq A_0 - \sum_{j=0}^{L-1} b_j + \frac{b_J + D_J}{\pi_J}.
\end{align*}
Since $b_J+D_J\ge 0$, $A_0\ge b/8$, and $\sum_{j<L} b_j \le 8b\eta_0\le b/16$, we have $Z_0\ge b/16 > 0$ deterministically.
Telescoping gives $\E[Z_0]=(1\pm O(\xi))q$.
Moreover,
\begin{align*}
 \Var[Z_0]
 \le O(\eta_0^2 q^2) + 4\sum_{j=0}^{L-1} \frac{b_j^2}{\pi_j}
 = O(\eta_0^2 q^2)\sum_{j\ge 0} 2^{-(2-r)j}
 = O(\eta_0^2 q^2),
\end{align*}
and the expected work is $\softO(h^{C_0}\eta_0^{-s_0})\sum_{j\ge 0} 2^{-(r-s_0)j} = \softO(h^{C_0} u^{-s_0})$.
Applying \Cref{lem:ideal-complete}(a) removes the $O(\xi)$ bias while adding $O(\xi q^2)$ to the second moment, and choosing $c_1$ small enough gives $\E[Z^2]\le (1+u^2)q^2$.
\end{proof}

\subsection{Narrow height interfaces and port rewards}

To prove \Cref{thm:prepared}(b), assume first that $p_e\in[1/2,1]$ for all $e\in E$.
Enlarge $C_0$ from \Cref{prop:rel-scalar} and part~(a) if needed, and define
\begin{align*}
 \lambda_0 &\defeq 1 - \frac{s_0}{2}, &
 \theta &\defeq \frac{\lambda_0}{4(C_0+1)}, &
 a &\defeq \frac{\theta}{3}, &
 \beta &\defeq \frac{a}{10}, \\
 w &\defeq \lceil h^a\rceil, &
 B_{\mathrm{cut}} &\defeq \lceil h^\beta\rceil, &
 D_{\mathrm{sz}} &\defeq \lceil h^\theta\rceil, &
 b_{\max} &\defeq B_{\mathrm{cut}}+1.
\end{align*}
For bounded $h$ ($w\le 100$), an independent scalar call and conditional draw from \Cref{thm:ordinary}(a) suffice, so assume $w>100$.
Using the integer estimates $b_v$ ($b_s=0$, $|b_v+\log_2 q_v|\le 2$) from \Cref{sec:rel-layers}, inspect the middle half of every complete width-$w$ bin in $[0,b_t]$ and select an integer threshold crossed by the fewest edges, omitting that bin's threshold if more than $B_{\mathrm{cut}}$ edges cross every candidate in its middle half.
List the retained interior thresholds as $0=\ell_0<\ell_1<\dots<\ell_{k-1}<\ell_k=b_t$, assign vertices to buckets by these interior thresholds (putting $\ell_i$ on the higher side) and edges to the layer of their higher endpoint, and let the port set $X_i$ ($1\le i<k$) consist of the vertices below $\ell_i$ incident to an edge crossing $\ell_i$, with $X_0\defeq\{s\}$ and $X_k\defeq\{t\}$.
Let $h_i$ be the size of layer $i$ (including $X_{i-1}\cup X_i$) and $w_i\defeq \ell_i-\ell_{i-1}$.
Because adjacent vertices satisfy $|b_u-b_v|\le 5$, the port sets $X_0,\dots,X_k$ are pairwise disjoint, and counting edge crossings across omitted bins gives
\begin{align}
 &k = O(1+h/w), &
 &\sum_{i=1}^k h_i = O(h), &
 &|X_i| \le B_{\mathrm{cut}}, &
 &w_i = O(w + h_i/B_{\mathrm{cut}}). \label{eq:prep-width}
\end{align}
Let $P_i$ be the probability that the prefix through layer $i$ reaches $X_i$ ($P_0=1$), let $\alpha_i$ be the crossing probability $\{X_{i-1}\leftrightarrow X_i\}$ inside layer $i$, and set $p_i\defeq 2^{-\ell_i}$ for $i<k$ and $p_k\defeq q$.
As in \eqref{eq:rel-cross}, Harris's inequality and disjoint prefix/layer crossings give
\begin{align}
 \Omega(p_i) \le P_i \le O(b_{\max} p_i)
 \quad\text{and}\quad
 \frac{P_i}{P_{i-1}} \le \alpha_i \le O\Bigl(b_{\max}^2 \frac{p_i}{p_{i-1}}\Bigr), \label{eq:prep-ratios}
\end{align}
so in particular $-\log_2\alpha_i \le w_i + O(\log h)$.

Call a prefix configuration $x$ through layer $i$ \emph{passing} if $s$ reaches at least one port of $X_i$ in $x$, and let $a_i(x)$ count the ports of $X_i$ reached from $s$ in $x$ (so $a_0=1$ and $a_k=\mathbf{1}\{F_{s,t}\}$).
Let $Q_i$ denote the Markov kernel appending an independent $\mu$-draw of layer $i$ to a prefix, and $Q_{i+1:j}\defeq Q_{i+1}\cdots Q_j$ ($Q_{i+1:i}=\mathrm{id}$).
Let $m_{\mathrm{port}}\defeq \sum_{i=0}^{k-1}|X_i|\in[1,\min\{h,k b_{\max}\}]$ and $\sigma\defeq 2^{-\lceil\log_2 m_{\mathrm{port}}\rceil}\in(1/(2m_{\mathrm{port}}),1/m_{\mathrm{port}}]$.
Define the reward weights
\begin{align*}
 \omega_i \defeq 2^{\ell_i - b_t} = \Theta(q/p_i)
 \quad\text{and}\quad
 c_i \defeq
 \begin{cases}
  \sigma\omega_i & \text{if } 0\le i<k,\\
  1 & \text{if } i=k,
 \end{cases}
\end{align*}
and the continuation value functions $V_i(x)\defeq \sum_{j=i}^k c_j (Q_{i+1:j} a_j)(x)$, which satisfy the backward recursion
\begin{align}
 V_{i-1}(x) = c_{i-1} a_{i-1}(x) + (Q_i V_i)(x). \label{eq:prep-reward}
\end{align}

\subsection{Training empirical suffix and crossing coins}

For $0\le i\le j\le k$ and $u\in X_j$, let $\pi_{iju}$ be the probability that $X_i\leftrightarrow u$ inside layers $i+1,\dots,j$ (with $\pi_{iiu}\defeq 1$).
Whenever $\pi_{iju}>0$, let $r$ denote a draw of the connectivity partition induced on $X_i\cup\{u\}$ by layers $i+1,\dots,j$ conditioned on $\{X_i\leftrightarrow u\}$ (tagging $r$ with $u$), and let $f_r(y)\in\{0,1\}$ indicate whether $s\leftrightarrow u$ upon joining $r$ with the partition of $X_i\cup\{s\}$ in a prefix $y$ through layer $i$.
Because every $s$-$u$ path visits $X_i$ for a last time before entering layers $i+1,\dots,j$, we have
\begin{align*}
 V_i(y) = \sum_{j=i}^k \sum_{u\in X_j} c_j\pi_{iju}\,\E_r[f_r(y)].
\end{align*}
Moreover, for fixed prefix $x$ through layer $i-1$ and fixed suffix partition $r$, contracting the open components of $x$ on $X_{i-1}$ and of $r$ on $X_i$ reduces $z_r(x)\defeq (Q_i f_r)(x)$ to an ordinary two-terminal connection probability in a planar minor of layer $i$ of size $O(h_i)$.

During preparation, set $\delta_{\mathrm{tr}}\defeq 2^{-\lceil 48\log_2 h\rceil}$.
Using \Cref{thm:ordinary}(a) (averaging $O(\delta_{\mathrm{tr}}^{-2})$ runs and taking medians), estimate every positive $\pi_{iju}$ to relative error $\delta_{\mathrm{tr}}$, round each coefficient $c_j\widehat\pi_{iju}$ ($j>i$) down to the grid of mesh $\delta_{\mathrm{tr}}\omega_i$ while keeping $j=i$ exact, let $R_i$ be the sum of these rounded coefficients, and draw $\softO(h^{97})$ independent conditional partition samples per $(i,j,u)$ to form an empirical mixture distribution $\rho_i$ over partition tests $r$ and the empirical approximation $v_i(y)\defeq R_i\,\E_{r\sim\rho_i}[f_r(y)]$ (note $v_0=R_0=\Theta(q)$ and $v_k=a_k=\mathbf{1}\{F_{s,t}\}$).
Similarly, for each layer $i$ learn $\widehat\alpha_i\in[\alpha_i,(1+\delta_{\mathrm{tr}})\alpha_i]$ and $\softO(h^{97})$ independent layer-$i$ partitions conditioned on $\{X_{i-1}\leftrightarrow X_i\}$, let $\widehat f_r(x)$ be the fraction passing $f_r$ when appended to $x$, and set
\begin{align*}
 t_r(x) \defeq \widehat\alpha_i\bigl(\widehat f_r(x)+\delta_{\mathrm{tr}}\bigr)
 \quad\text{and}\quad
 A_i \defeq \widehat\alpha_i(1+\delta_{\mathrm{tr}}).
\end{align*}
Because there are at most $2^{O(h\log h)}$ possible partition predicates on $X_i\cup\{s\}$, Hoeffding's inequality and a union bound ensure that with high probability, uniformly over all $i<k$ and all passing prefixes $y$ (and $x$),
\begin{align}
 v_i(y) &\ge \sigma\omega_i, &
 |v_i(y)-V_i(y)| &\le O(h\delta_{\mathrm{tr}}\omega_i), \notag\\
 R_i &= O(b_{\max}\omega_i), &
 z_r(x) \le t_r(x) &\le z_r(x) + O(\delta_{\mathrm{tr}}\alpha_i), \label{eq:prep-coins}
\end{align}
with the second row also holding at $i=k$ while $v_k=V_k$ exactly.
Flipping a Bernoulli coin of bias $v_i(y)/R_i$ or $t_r(x)/A_i$ takes $\softO(b_{\max})$ time by drawing one table entry and joining partitions on $O(b_{\max})$ ports.

\subsection{Single production pass and telescoping moments}

At a passing prefix $x$ through layer $i-1$, abbreviate $v\defeq v_{i-1}(x)$, $d\defeq c_{i-1}a_{i-1}(x)\ge \sigma\omega_{i-1}$, $t_r\defeq t_r(x)$, $z_r\defeq z_r(x)$, and set
\begin{align*}
 L \defeq d + R_i A_i
 \quad\text{and}\quad
 \mathcal Z \defeq d + R_i \E_{r\sim\rho_i}[t_r].
\end{align*}
One proposal trial at $x$ chooses the \emph{dummy} outcome with probability $d/L$ (which automatically succeeds), and with probability $R_i A_i/L$ draws $r\sim\rho_i$ and flips the $t_r/A_i$ coin.
Thus each trial succeeds with probability $\mathcal Z/L$.
Because $v_i$ and $V_i$ both vanish unless layer $i$ is crossed, combining \eqref{eq:prep-reward}, \eqref{eq:prep-coins}, and $\alpha_i\omega_i/\omega_{i-1}=O(b_{\max}^2)$ from \eqref{eq:prep-ratios} gives
\begin{align*}
 |\mathcal Z - v|
 \le |v - V_{i-1}(x)| + Q_i|v_i - V_i|(x) + O(R_i\delta_{\mathrm{tr}}\alpha_i)
 \le O\bigl(h\delta_{\mathrm{tr}}(\omega_{i-1}+\alpha_i\omega_i)\bigr)
 \le O(h^3\delta_{\mathrm{tr}}\omega_{i-1}),
\end{align*}
and dividing by $v\ge \sigma\omega_{i-1}\ge \omega_{i-1}/(2h)$ yields
\begin{align}
 \mathcal Z = \bigl(1 \pm O(h^{-37})\bigr) v \label{eq:prep-normaliser}
\end{align}
uniformly over all passing prefixes $x$.

For any coin of success probability $b/M$, let $I(b,M)$ be the average of $k$ independent geometric waiting times divided by $M$, so $\E[I(b,M)]=1/b$ and $\E[I(b,M)^2]\le (1+1/k)/b^2$.
In \Cref{alg:prep-layer}, whenever $z_r>0$, $C_r\ge 0$ denotes an independent unbiased scalar estimator of $z_r$ with $\E[C_r^2]\le (1+O(u_i^2))z_r^2$.

\begin{algorithm}[tb]
\caption{One prepared configuration draw for open probabilities in $[1/2,1]$}\label{alg:prep-layer}
\begin{algorithmic}[1]
\Require Trained tables and coins satisfying \eqref{eq:prep-coins}, layer scalar tolerances $(u_i)_{i=1}^k$
\State Initialise empty prefix $x\gets\varnothing$ and weight $Z\gets R_0$
\For{$i=1,\ldots,k$}
 \State Set $d\gets c_{i-1}a_{i-1}(x)$ and $L\gets d + R_i A_i$
 \State Run independent proposal trials at $x$ until $k+2$ trials succeed, recording trial count $N_{\mathrm{tr}}$ and first successful choice
 \If{the first successful choice is the dummy, or its test $r$ has $z_r(x)=0$ by graph search}
   \State \Return $(0,\text{arbitrary completion})$
 \EndIf
 \State Draw layer $i$ conditioned on $f_r$ given $x$ via \Cref{thm:ordinary}(a), appending it to $x$ to form $y$
 \State Independently draw scalar estimate $C_r$ of $z_r(x)$, $I(t_r(x),A_i)$, and $I(v_{i-1}(x),R_{i-1})$
 \State Update $Z \gets Z \cdot \dfrac{L(k+1)}{N_{\mathrm{tr}}-1}\cdot C_r \cdot I(t_r(x),A_i)\cdot I(v_{i-1}(x),R_{i-1})$ and $x\gets y$
\EndFor
\State \Return $(Z,x)$
\end{algorithmic}
\end{algorithm}

\begin{lemma}\label{lem:prep-moments}
If $\sum_{i=1}^k u_i^2 \le 1$, then in the idealised computation \Cref{alg:prep-layer} satisfies \eqref{eq:prep-contract}.
\end{lemma}
\begin{proof}
At step $i$, conditional on any passing prefix $x$, the first successful choice is independent of the total waiting time $N_{\mathrm{tr}}$ to the $(k+2)$-nd success and selects test $r$ with probability $R_i\rho_i(r)t_r/\mathcal Z$.
Let $p_{\mathrm{tr}}\defeq \mathcal Z/L$ and $S_{\mathrm{nb}}\defeq L(k+1)/(N_{\mathrm{tr}}-1)$.
Because $\Pr[N_{\mathrm{tr}}=n]=\binom{n-1}{k+1}p_{\mathrm{tr}}^{k+2}(1-p_{\mathrm{tr}})^{n-k-2}$ for $n\ge k+2$, absorbing $1/(n-1)$ and $1/((n-1)(n-2))$ into the binomial coefficient gives
\begin{align*}
 \E\Bigl[\frac{k+1}{N_{\mathrm{tr}}-1}\Bigr] = p_{\mathrm{tr}}
 \quad\text{and}\quad
 \E\Bigl[\frac{(k+1)k}{(N_{\mathrm{tr}}-1)(N_{\mathrm{tr}}-2)}\Bigr] = p_{\mathrm{tr}}^2,
\end{align*}
whence $\E[S_{\mathrm{nb}}]=\mathcal Z$ and $\E[S_{\mathrm{nb}}^2]\le (1+1/k)\mathcal Z^2$.

For each $r$ with $z_r>0$, multiplying the selection probability of $r$, the conditional layer kernel $Q_i(x,dy)f_r(y)/z_r$, and the expected score multiplier $\mathcal Z\cdot z_r\cdot (1/t_r)\cdot (1/v)$ cancels $\mathcal Z$, $z_r$, and $t_r$ identically:
\begin{align*}
 \frac{R_i\rho_i(r)t_r}{\mathcal Z}\cdot \frac{Q_i(x,dy)f_r(y)}{z_r}\cdot \frac{\mathcal Z z_r}{t_r v}
 = \frac{R_i\rho_i(r)f_r(y)}{v}\,Q_i(x,dy).
\end{align*}
Summing over $r$ (noting that $z_r=0$ and the dummy both contribute $0$) produces the exact transition measure $\frac{v_i(y)}{v_{i-1}(x)}\,Q_i(x,dy)$.
Across $i=1,\dots,k$, the factors $v_i$ telescope against the initial weight $R_0=v_0$ to leave $v_k(Y)\,\mu(dY) = \mathbf{1}\{F_{s,t}\}(Y)\,\mu(dY)$, giving $\E[Z f(Y)]=\mu_{F_{s,t}}(f)$ with zero bias.

Similarly, for the second-moment measure at step $i$, multiplying the selection probability $\frac{R_i\rho_i(r)t_r}{\mathcal Z}$, the conditional kernel $\frac{Q_i(x,dy)f_r(y)}{z_r}$, and the second moment of the step-$i$ multiplier (at most $(1+O(1/k+u_i^2))\frac{\mathcal Z^2 z_r^2}{t_r^2 v^2}$) cancels one power of $\mathcal Z$, $z_r$, and $t_r$:
\begin{align*}
 \MoveEqLeft
 \frac{R_i\rho_i(r)t_r}{\mathcal Z}\cdot \frac{Q_i(x,dy)f_r(y)}{z_r}\cdot \bigl(1+O(1/k+u_i^2)\bigr)\frac{\mathcal Z^2 z_r^2}{t_r^2 v^2} \\
 &= \bigl(1+O(1/k+u_i^2)\bigr)\,\frac{\mathcal Z}{v}\,\frac{z_r}{t_r}\cdot \frac{R_i\rho_i(r)f_r(y)}{v}\,Q_i(x,dy) \\
 &\le \bigl(1+O(1/k+u_i^2)\bigr)\,\frac{R_i\rho_i(r)f_r(y)}{v}\,Q_i(x,dy),
\end{align*}
where the inequality uses $z_r\le t_r$ from \eqref{eq:prep-coins} and $\mathcal Z/v = 1+O(h^{-37})$ from \eqref{eq:prep-normaliser}.
Summing over $r$ bounds the second-moment transition operator at step $i$ by $(1+O(1/k+u_i^2))\frac{v_i(y)}{v_{i-1}(x)}\,Q_i(x,dy)$.
Telescoping $\frac{v_1}{v_0}\cdots\frac{v_k}{v_{k-1}}$ against the initial squared weight $Z_0^2=v_0^2$ cancels one factor of $v_0$ and leaves $v_0 v_k(Y)=v_0\mathbf{1}\{F_{s,t}\}(Y)$, yielding
\begin{align*}
 \E[Z^2 f(Y)]
 \le v_0 \exp\Biggl(O\biggl(\sum_{i=1}^k \Bigl(\frac1k + u_i^2\Bigr)\biggr)\Biggr) \mu_{F_{s,t}}(f)
 = O(q)\,\mu_{F_{s,t}}(f),
\end{align*}
since $v_0=\Theta(q)$ and $\sum_{i=1}^k(1/k+u_i^2)\le 2$.
\end{proof}

\subsection{Probe charging, layer costs, and recombination across jumps}

To bound the expected coin-probe work of \Cref{alg:prep-layer}, observe that at any passing prefix $x$ at step $i$, the expected number of coin flips is at most $(k+2)L/\mathcal Z$ for the negative-binomial loop, $k R_{i-1}/v$ for $I(v,R_{i-1})$, and $\sum_r \frac{R_i\rho_i(r)t_r}{\mathcal Z}\cdot \frac{k A_i}{t_r} = \frac{k R_i A_i}{\mathcal Z}$ for $I(t_r,A_i)$.
By \eqref{eq:prep-ratios}, \eqref{eq:prep-coins}, and $\mathcal Z=\Theta(v)$, we have
\begin{align*}
 R_{i-1} + R_i A_i = O(b_{\max}^3 \omega_{i-1}) = O\Bigl(\frac{b_{\max}^3}{\sigma}\Bigr) d,
\end{align*}
so the total expected coin flips at $x$ are at most $O(k b_{\max}^3/\sigma)\cdot \frac{d}{\mathcal Z}$.
Crucially, $d/\mathcal Z$ is the exact conditional probability that \Cref{alg:prep-layer} selects the dummy at step $i$ and terminates immediately.
Because dummy terminations at Steps $1,\dots,k$ are mutually exclusive events of total probability at most $1$, summing conditional expectations across all $k$ steps bounds the total expected coin flips of an entire run by $O(k b_{\max}^3/\sigma)$, costing $\softO(k b_{\max}^4/\sigma)=\softO(k^2 b_{\max}^5)$ work since $1/\sigma\le 2k b_{\max}$.

For the layer draws ($C_r$ and conditional layer-$i$ configuration):
\begin{itemize}
\item On \emph{large layers} ($h_i > D_{\mathrm{sz}}$), set $M_{\mathrm{lg}}\defeq \sum_{j:\,h_j>D_{\mathrm{sz}}} h_j$ and $N_i\defeq \lceil 2M_{\mathrm{lg}}/h_i\rceil$, so that $\sum_{h_i>D_{\mathrm{sz}}} 1/N_i \le 1/2$.
Run \Cref{thm:ordinary}(a) first to height $\lceil w_i + C'\log_2 h\rceil$, falling back to full height only when $z_r < h^{-30}\alpha_i$ (which is selected with conditional probability $\le \sum_{z_r<h^{-30}\alpha_i}\frac{R_i\rho_i(r)t_r}{\mathcal Z}=O(h^{-26})$ and thus adds $o(1)$ expected work), average $N_i$ independent ordinary scalars for $C_r$ ($u_i^2=1/N_i$), and draw one conditional configuration.
By \eqref{eq:prep-width}, the total work across large layers is
\begin{align*}
 \softO\biggl(\sum_{h_i>D_{\mathrm{sz}}} N_i h_i(w_i+\log h)\biggr)
 = \softO\Bigl(h^2\Bigl(\frac{w+\log h}{D_{\mathrm{sz}}} + \frac{1}{B_{\mathrm{cut}}}\Bigr)\Bigr).
\end{align*}
\item On \emph{small layers} ($h_i\le D_{\mathrm{sz}}$), set $u_i^2\defeq 1/(2k)$, compute $C_r$ by \Cref{thm:prepared}(a) in time $\softO(h_i^{C_0} k^{s_0/2})$, and draw one conditional configuration by \Cref{thm:ordinary}(a) in time $\softO(h_i^2)$, costing $\softO(h^{1+s_0/2+C_0\theta} + h D_{\mathrm{sz}})$ across all small layers.
\end{itemize}
Together $\sum_{i=1}^k u_i^2 \le 1$, and our choices of $\theta,a,\beta$ yield expected work $\softO(h^{2-c_*})$ for
\begin{align*}
 c_* \defeq \frac12\min\bigl\{\theta-a,\ \beta,\ 2a-5\beta,\ \lambda_0-C_0\theta,\ 1-\theta\bigr\} > 0.
\end{align*}

\begin{proof}[Proof of \Cref{thm:prepared}\textup{(b)}]
For general open probabilities $p_e\in(0,1]$, apply \Cref{lem:rel-jumps} with $\gamma_0$ below half the coupling allowance.
During preparation ($\softO(h^C)$ time), compute $\widehat\tau_j\in[(1-\frac{1}{10h})\tau_j,(1+\frac{1}{10h})\tau_j]$ for all $O(h^2)$ positive arc subproblems via \Cref{thm:ordinary}(a), prepare the moderate-probability tables of \Cref{alg:prep-layer} for each arc, and compute backward-summed weights on the jump DAG so paths $W$ in \eqref{eq:rel-words} can be sampled proportionally to their estimated summands (totalling $\widehat q = \Theta(q)$).

On each production call, sample $W$ proportionally to its estimated summand in $\widehat q$, draw independent weighted configurations $(Z_j,Y_j)$ for all arcs $j\in\mathcal I(W)$, output weight $\widehat q \prod_{j\in\mathcal I(W)}(Z_j/\widehat\tau_j)$, and reassemble the full configuration by setting $W$'s jumps open, other jumps closed, series chains to their conjunctions, and unused edges independently.
Let $H_j$ be the expanded size of arc $j$, with $\sum_{j\in\mathcal I(W)} H_j = \softO(h)$.
For arcs with $H_j\ge h^\theta$, set $M_W\defeq \sum_{l\in\mathcal I(W):\,H_l\ge h^\theta} H_l$ and average $N_j\defeq \lceil M_W/H_j\rceil$ independent runs of \Cref{alg:prep-layer} (electing one configuration proportionally), which gives second-moment factor $1+O(1/N_j)$ and total cost $\softO(\sum_{H_j\ge h^\theta} (M_W/H_j) H_j^{2-c_*}) = \softO(h^{2-\theta c_*})$.
For arcs with $H_j < h^\theta$, draw an independent scalar from \Cref{thm:prepared}(a) at $u^2=1/(h+1)$ and an independent conditional configuration from \Cref{thm:ordinary}(a), giving second-moment factor $1+1/(h+1)$ and total cost $\softO(h^{1+C_0\theta+s_0/2}+h^{1+\theta})$.
Since $\sum_{j\in\mathcal I(W)} d_j = O(1)$, the arc second-moment factors multiply to $O(1)$, giving expected time $\softO(h^{2-c_\ell})$ with $c_\ell\defeq \frac12\min\{\theta c_*,1-\theta,\lambda_0-C_0\theta\}>0$.
Finally, applying \Cref{lem:ideal-complete}(b) restores the $\le \gamma_0 q$ mass omitted by \Cref{lem:rel-jumps} in the idealised experiment within the coupling budget, and mantissa-exponent arithmetic with $O(\log(h/\delta_{\mathrm{cpl}}))$ guard bits couples all discrete choices across a polynomial time cap $T$.
\end{proof}
\section{Single-source connection estimates and configuration recovery}\label{sec:stream}

We now combine the local planar samplers of \Cref{thm:prepared} with the general-graph explorer of \Cref{thm:ordinary} to obtain a global subquadratic algorithm for estimating connection probabilities from one source $s$ to \emph{all} target vertices in a plane graph of size $n$, together with recovering one weighted configuration at a subsequently chosen target (\Cref{thm:stream}).
Two obstacles prevent a naive level-by-level sweep.
First, an open path may leap across many probability levels along a single low-probability edge.
Second, even without such leaps, an open path may return across a level interface several times.
We strip away edges that leap across levels (``jumps'') first and expand reachability over ordered forward jump sequences.
Between jumps, a coarse height profile from \Cref{thm:ordinary}(b) locates narrow cuts spaced by $W=\lceil N^a\rceil$, and we keep only one previous piece available at each cut to accommodate local returns.
Short path segments use the scalar estimator of \Cref{thm:prepared}(a), small pieces use the prepared configuration samplers of \Cref{thm:prepared}(b), and the few large pieces use probability-layered explorations handed off via a unique entry-vertex rule based on directed Menger's theorem (\Cref{lem:st-good,lem:st-var}).

\begin{theorem}\label{thm:stream}
Let $n$ count vertices plus edges plus two in an undirected plane multigraph with independent edge open probabilities $(p_e)$ and product measure $\mu$.
For a source vertex $s$, let $F_v\defeq \{s\leftrightarrow v\}$ and $q_v\defeq \Pr[F_v]$.
There is an absolute constant $c_0>0$ such that for any $0<\nu,\delta_{\mathrm{cpl}}<1/8$, \Cref{alg:st-sweep} runs in expected time $\softO(n^{2-c_0})$ after reading the input once, producing nonnegative weights $W_v$ at all vertices $v$ together with ancestral pointers sufficient to draw one complete configuration at a subsequently chosen vertex $v$ within the same $\softO(n^{2-c_0})$ expected time.
In the idealised process there exist random measures $M_v$ of total mass $W_v$ such that
\begin{align*}
 &\E[M_v] \le \mu|_{F_v}, &
 &\E[W_v] \ge (1-\nu)q_v, &
 &\E[W_v^2] \le O(1)\,q_v^2,
\end{align*}
and whenever $W_v>0$ the recovered configuration at $v$ has conditional distribution $M_v/W_v$ given the stored records.
The executable computation couples to the idealised process within discrepancy probability $\delta_{\mathrm{cpl}}$ up to prescribed relative roundoff, with polylogarithmic dependence on $1/\nu$ and $1/\delta_{\mathrm{cpl}}$.
\end{theorem}

Notice that \Cref{thm:stream} bounds only the scalar second moment $\E[W_v^2]=O(q_v^2)$ at its output.
Inside the algorithm, however, the stronger second-moment guarantee \eqref{eq:prep-contract} of \Cref{thm:prepared}(b) against arbitrary downstream configuration tests is essential at every intermediate cut.
A single volume threshold $D=W^2$ will govern both when an arm is estimated directly by the scalar oracle and how much sampling effort is spent on all longer arms.

\subsection{Coarse height profile, chain subdivision, and narrow cuts}

Restrict the plane multigraph to the positive-probability connected component of $s$, returning weight $0$ at all vertices outside this component.
Let $\eta$ be a sufficiently small constant multiple of $\nu$, let $\kappa_0>0$ be a small exponent fixed in \Cref{sec:st-cost}, and set $E_0\defeq n^{\kappa_0}$.
Applying \Cref{thm:ordinary}(b) with block size $B_0=\min\{n,\lceil c_{\mathrm{ep}} n\log_2(n+2)/E_0\rceil\}$ computes in time $\softO(n^2/E_0 + n E_0)$ nonnegative integers $f(v)$ (with $f(s)=0$) within additive error $O(E_0)$ of $a_v\defeq -\log_2 q_v$ for all $v$.
As in \Cref{sec:coupling-contract}, any failed preliminary profile is replaced by an exact one in the idealised process before fresh production randomness is drawn.
Let $L_0$ be a sufficiently large integer multiple of $\lceil E_0 + \log_2((n+2)/\eta)\rceil$, and set $L\defeq 1000 L_0$.

Delete every edge $uv$ whose open probability $p_{uv}$ satisfies $-\log_2 p_{uv} > |f(u)-f(v)| + L_0$.
For any target vertex $y$, if a simple open path from $s$ to $y$ traverses $uv$ from $u$ to $v$, its prefix $s\leftrightarrow u$, the edge $uv$, and its suffix $v\leftrightarrow y$ have disjoint edge witnesses.
By the van den Berg--Kesten inequality followed by Harris's inequality ($q_y\ge q_v\Pr[v\leftrightarrow y]$), the probability of such a traversal is at most
\begin{align*}
 q_u p_{uv}\Pr[v\leftrightarrow y] \le q_y p_{uv}\frac{q_u}{q_v}.
\end{align*}
Summing over both directions of all deleted edges loses at most $\eta q_y$ at every vertex $y$.
Deleted edges are restored independently at the end of the algorithm.
In the remainder of the proof, $q_v$ and $a_v=-\log_2 q_v$ refer to the retained graph, increasing the additive error of $f$ by at most $1$.

Let $N$ be a sufficiently large integer multiple of $nL$, and set
\begin{align*}
 &W \defeq \lceil N^a\rceil, &
 &b \defeq \lceil N^\beta\rceil, &
 &D \defeq W^2,
\end{align*}
where $\kappa_0<\beta<a$ will be chosen in \Cref{sec:st-cost}.
We may assume that $W$ exceeds a sufficiently large constant multiple of $L+\log_2((N+2)/\eta)$.
Otherwise a fixed positive power of $n$ is bounded by a polynomial in $\log((n+2)/\eta)$, and running \Cref{thm:ordinary}(a) directly in $\softO(n^2)$ time already achieves the theorem.

\paragraph{Selecting cut levels.}
Set $\Lambda\defeq \max_v f(v) + 1000L$.
We measure subintervals of $[0,\Lambda]$ by their \emph{compressed length}, defined as their Lebesgue length inside the union $\bigcup_v [f(v)-1000L, f(v)+1000L]$, which has total compressed length $O(nL)=O(N)$.
In every complete block of $8W$ compressed units across $[0,\Lambda]$, inspect the subwindow between compressed offsets $3W$ and $4W$.
Skip the subwindow if more than $bW/(1000L)$ original incidences (counting vertices as well as edge-endpoint incidences) have compressed coordinates within $120L$ of that subwindow.
Otherwise, choose an integer level $\ell$ inside the subwindow having at most $b$ original incidences at ordinary distance at most $120L$ from $\ell$.
Such an integer $\ell$ exists because the subwindow contains at least $W$ integer positions inside the retained neighbourhood union, while each nearby incidence lies within ordinary distance $120L$ of at most $240L+2$ integer positions.
Sorting interval endpoints implements this selection in $\softO(n)$ time.
Adjoin $\ell_0\defeq 0$ and $\ell_k\defeq \Lambda$ to the ordered list of retained interior levels $0=\ell_0<\ell_1<\dots<\ell_{k-1}<\ell_k=\Lambda$.
Successive levels satisfy $\ell_i-\ell_{i-1}\ge 3W$.

For each interval $1\le i\le k$, let $H_i$ be a sufficiently large constant multiple of $1 + L$ times the number of original incidences lying in $[\ell_{i-1}-300L,\ell_i+300L]$.
Call interval $i$ \emph{large} if $H_i>D$ and \emph{small} if $H_i\le D$.
Merge every maximal run of consecutive large intervals into a single large interval, summing their $H_i$ bounds, and reindex the intervals as $1,\dots,k$.
After merging, large intervals are nonconsecutive, $\sum_{i=1}^k H_i = O(N)$, and $k=O(N/W)$.
Before merging, each skipped subwindow interior to an interval accounts for $\Omega(bW/L)$ distinct original incidences and hence contributes $\Omega(bW)$ to $H_i$, so every unmerged interval had compressed length $O(W + H_i/b)$.
Because there were $O(N/D)$ large intervals before merging and only $O(1)$ adjacent small intervals lie within any fixed index radius of each merged large interval, the sum of compressed lengths over all fixed-radius index neighbourhoods of large intervals (counting multiplicities) is
\begin{align}
 O\Bigl(\frac{NW}{D} + \frac{N}{b}\Bigr). \label{eq:st-span}
\end{align}

\paragraph{Jumps and series-chain subdivisions.}
Order the endpoints of each retained edge $e=(u,v)$ so that $f(u)\le f(v)$, breaking ties arbitrarily.
Call $e$ a \emph{jump} if $f(u)+100L < \ell_i < f(v)-100L$ for some interior level $\ell_i$ ($1\le i<k$).
Let $J$ denote the set of jumps and let $K_{\mathrm{gr}}$ denote the remaining graph.
By Harris's inequality ($q_v\ge q_u p_e$), every jump $e\in J$ satisfies $p_e\le 2^{-190L}$.
For every non-jump edge $e=(u,v)$ in $K_{\mathrm{gr}}$, let $r_e\defeq 1+\lfloor -\log_2 p_e\rfloor$.
The initial deletion criterion together with Harris's inequality implies $|r_e - (f(v)-f(u))|\le 2L_0$.
Regard $e$ conceptually as a series chain of $r_e-1$ fair edges ($p=1/2$) followed by one residual edge of open probability $2^{r_e-1}p_e\in(1/2,1]$, whose conjunction has open probability $p_e$.

For every interior level $\ell_i$ within $110L$ of $f(u)$ or $f(v)$, keep as explicit edges of $K_{\mathrm{gr}}$ those unit chain steps at chain offset $r\in\{0,\dots,r_e\}$ satisfying $|f(u)+r-\ell_i|\le 5L$, together with one adjacent step on each side if present.
Collapse every remaining contiguous run of chain steps back into a single edge whose open probability equals the product of its run.
Define the extended coarse height $\chi$ to equal $f$ on original vertices and $f(u)+r$ at each kept chain vertex of offset $r$.
These operations fix a single plane multigraph $K_{\mathrm{gr}}$ of size $O(N)$ prior to the finer cut calibrations below, and $K_{\mathrm{gr}}\cup J$ preserves exact connection probabilities at all original vertices.
Extend $q_w$ and $a_w=-\log_2 q_w$ to every kept chain vertex $w$ of offset $r$ on $e=(u,v)$.
Harris's inequality bounds $q_w$ from below by $\max\{q_u\cdot p_{\mathrm{left}},\,q_v\cdot p_{\mathrm{right}}\}$, while disjoint occurrence at the last visit to $\{u,v\}$ bounds $q_w$ from above by $q_u p_{\mathrm{left}} + q_v p_{\mathrm{right}}$.
Since each prefix or suffix sub-chain's negative log-probability differs from its offset length by at most $1$, we obtain at offset $r$:
\begin{align}
 \bigl|a_w - \min\{a_u+r,\ a_v+r_e-r\}\bigr| \le 2
 \quad\text{and}\quad
 |a_w - \chi(w)| \le \frac{L}{20}. \label{eq:st-height}
\end{align}

\paragraph{Admissible refined cuts.}
An \emph{admissible cut} at interior level $\ell_i$ ($1\le i<k$) places vertices $w$ on the lower side of cut $i$ according to $\chi(w)<\ell_i$ whenever $|\chi(w)-\ell_i|>2L$, and according to $\widehat a_w < \ell_i$ whenever $|\chi(w)-\ell_i|\le 2L$, where $\widehat a_w$ is any estimate of $a_w$ accurate to within a fixed absolute constant.
Because successive levels are separated by at least $3W\gg L$, the lower sides are strictly nested across $i$.
Let $X_i$ denote the set of lower-side endpoints of edges of $K_{\mathrm{gr}}$ crossing cut $i$, and set $w_i\defeq 2^{-\ell_i}$.
Assign vertices to the resulting cut intervals and assign each edge of $K_{\mathrm{gr}}$ to the higher interval of its two endpoints.
Let $G_i$ ($1\le i\le k$) consist of interval $i$'s vertices together with its assigned edges and their lower endpoints in $X_{i-1}$ (including isolated vertices, with $X_0\defeq\varnothing$).

\begin{lemma}\label{lem:st-width}
For every sequence of admissible cuts, consecutive pieces $G_i$ and $G_{i+1}$ intersect only at $X_i$, nonconsecutive pieces are vertex-disjoint, and each $G_i$ has size at most $H_i$.
Moreover, for each fixed level $\ell_i$ ($1\le i<k$), the union of $X_i$ over all admissible choices of $\widehat a$ has size $O(b)$, and every vertex $v$ in that union satisfies $q_v=\Theta(w_i)$.
\end{lemma}
\begin{proof}
Suppose an original non-jump edge $e=(u,v)$ has both $f(u)$ and $f(v)$ at distance greater than $110L$ from $\ell_i$.
Because $e\notin J$, $f(u)$ and $f(v)$ lie on the same side of $\ell_i$, and since chain coordinates overshoot $[f(u),f(v)]$ by at most $2L_0$, every kept vertex on $e$'s chain has $\chi$ at distance $>100L$ from $\ell_i$ and lies on the same side of cut $i$.
Otherwise, any sub-edge of $K_{\mathrm{gr}}$ crossing cut $i$ has at least one endpoint within $2L+L/20<5L$ of $\ell_i$ by \eqref{eq:st-height}, so it is one of the explicitly preserved unit chain edges near $\ell_i$.
Such a unit edge crosses at most one cut, and both of its endpoints lie in the refined zone $|\chi-\ell_i|\le 2L$, have true heights differing by at most $1$, and therefore satisfy $|a_w-\ell_i|=O(1)$ and $q_w=\Theta(w_i)$.
By the first inequality of \eqref{eq:st-height}, along each of the at most $b$ candidate chains within $120L$ of $\ell_i$, offsets $r$ with $|a_w-\ell_i|=O(1)$ lie in at most two bounded intervals of $O(1)$ offsets.
This bounds the deterministic union of all admissible port sets $X_i$ by $O(b)$ even when the cut choice is random.

Finally, every chain contributing vertices or sub-edges to $G_i$ must have an original endpoint inside $[\ell_{i-1}-300L,\ell_i+300L]$, because two remote original endpoints on the same side cannot enter $[\ell_{i-1}-2L,\ell_i+2L]$ while two remote original endpoints on opposite sides would form a jump in $J$.
Since each kept chain retains $O(L)$ sub-edges, the size of $G_i$ is at most $H_i$ (and the same holds with fixed $O(L)$ margins inside the $300L$ buffer).
\end{proof}

Notice also that any bounded number of consecutive pieces $G_j$ can span only $O(1+L+\text{their compressed length})$ distinct integer values of $\chi$ (and hence of $a_w$, even allowing $O(L)$ neighbourhoods around $\chi$), because original vertices contribute their own $1000L$-neighbourhoods to the compressed length while all new chain vertices lie within $6L$ of an interior level.

\subsection{Ordered jump expansion and the good-path event}

Pass to the bi-directed arc model of \Cref{sec:ord-defer}, replacing each undirected edge of $K_{\mathrm{gr}}\cup J$ by two independent opposite directed arcs of the same open probability.
For each jump $j\in J$, let $u_j^{\mathrm{low}}$ and $x_j$ be its lower- and higher-$f$ endpoints, and let $A_j$ be $1$ plus the largest interior index $i$ satisfying $\ell_i < f(x_j)-100L$.
Include $0$ as a dummy index with $x_0\defeq s$ and $A_0\defeq 1$.
For any vertex $y$ of $K_{\mathrm{gr}}$, let $B(y)$ be the smallest interior index $i$ satisfying $\ell_i > \chi(y)+100L$, or $k$ if none exists.
Notice that $B(u_j^{\mathrm{low}}) < A_j$ for every $j\in J$.

For $1\le A\le B\le k$, let $K_{A,B}$ denote the subgraph of $K_{\mathrm{gr}}$ induced by
\begin{align}
 \bigl\{w : \ell_{A-1}+10L < \chi(w) < \ell_B-10L\bigr\}, \label{eq:st-clip}
\end{align}
omitting the lower bound at $A=1$ and the upper bound at $B=k$.
For a start $x_j$ ($j\in J\cup\{0\}$) and an end $y$, we call their directed connection $x_j\to y$ inside $K_{A_j,B(y)}$ an \emph{arm}, and let $\tau_{jy}$ be its probability (taking $\tau_{jy}=0$ if $A_j>B(y)$ or either endpoint lies outside \eqref{eq:st-clip}).
Under every admissible cut sequence, $K_{A,B}$ occupies only $G_A\cup\dots\cup G_B$, with $x_j\in G_A\cup G_{A+1}$ and $y\in G_{B-1}\cup G_B$ whenever $\tau_{jy}>0$.

Let $Z_{\mathrm{jmp}}\defeq \prod_{j\in J}(1-p_j)^2$ be the probability that both directed arcs of every jump are closed, so $Z_{\mathrm{jmp}}\ge 1-\eta$.
Define recursively in increasing order of $A_j$:
\begin{align}
 &\alpha_0 \defeq 1, &
 &d(y) \defeq \sum_{j\in J\cup\{0\}} \alpha_j \tau_{jy}, &
 &\alpha_j \defeq \frac{p_j}{1-p_j}\,d(u_j^{\mathrm{low}})\quad (j\in J). \label{eq:st-rec}
\end{align}
Expanding \eqref{eq:st-rec} in increasing order of start index, each summand of $Z_{\mathrm{jmp}} d(y)$ specifies an exact set of open forward jump arcs, closes all other forward jump arcs and all reverse jump arcs, and demands the intervening arms up to $y$.
Because the interval ranges $[A_{j_m},B(u_{j_{m+1}}^{\mathrm{low}})]$ along any valid jump sequence are disjoint, their induced subgraphs \eqref{eq:st-clip} are vertex- and arc-disjoint, and the open forward jump set determines its sequence order uniquely because $A_j$ strictly increases along the sequence.
The summands of $Z_{\mathrm{jmp}} d(y)$ are therefore probabilities of pairwise disjoint events, each implying $F_y$.
Similarly, if $K_A^+$ imposes only the lower restriction $\ell_{A-1}+10L < \chi(w)$ of \eqref{eq:st-clip}, extending the final arm to $K_{A_j}^+$ preserves disjointness from all earlier arms and yields, for every vertex $v$,
\begin{align}
 Z_{\mathrm{jmp}}\sum_{j\in J\cup\{0\}} \alpha_j \Pr_{K_{A_j}^+}[x_j\to v] \le q_v. \label{eq:st-in}
\end{align}

\begin{lemma}\label{lem:st-good}
For every vertex $z$, there is an event $\mathcal G_z$ contained in the disjoint-event union of $Z_{\mathrm{jmp}} d(z)$, defined without reference to the choice of admissible cuts and having probability $\Pr[\mathcal G_z]\ge (1-O(\eta))q_z$, on which:
\begin{enumerate}
\item[(a)] no simple directed open path from $s$ to $z$ drops in true height $a_w$ by more than $L/20$ between any earlier vertex and later vertex, and
\item[(b)] under any admissible cut sequence, whenever such a path traverses $G_i$ from $X_{i-1}$ to $X_i$ with its prefix and suffix outside $G_i$'s arcs, the subgraph $G_i$ contains no two arc-disjoint directed crossings from $X_{i-1}$ to $X_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
By the bi-directed coupling and Harris's inequality, for any vertices $u,v$ we have $\Pr[u\to v]=\Pr[u\leftrightarrow v]\le \min\{q_u/q_v, q_v/q_u\}$.
If a simple path $s\to z$ visits $u$ before $v$ with $a_u-a_v > L/20$, its three arc-disjoint subpaths $s\to u$, $u\to v$, and $v\to z$ have joint probability at most $q_u(q_u/q_v)(q_z/q_v) \le 2^{-L/10} q_z$ by the van den Berg--Kesten inequality.
Summing over all pairs $(u,v)$ excludes all such height drops at total probability cost $O(N^2 2^{-L/10})q_z = O(\eta)q_z$.
An open jump arc that can be avoided by some open $s\to z$ path has probability at most $p_j q_z$ by independence, summing over $2|J|$ jump arcs to $O(\eta)q_z$, while any compulsory backward jump arc would force a height drop exceeding $180L > L/20$.
Thus, outside an event of probability $O(\eta)q_z$, every simple open $s\to z$ path uses the exact set of open jump arcs, all in the forward direction.
By \eqref{eq:st-height}, $\chi$ decreases by at most $L/20 + 2(L/20) = 3L/20$ along any subpath, so the $100L$ buffers in the definitions of $A_j$ and $B(y)$ imply \eqref{eq:st-clip} on every intervening arm.

To prove (b), exclude in addition the existence of four arc-disjoint directed open paths $s\to u_0$, $u_1\to v_1$, $u_2\to v_2$, and $v_0\to z$ across all $6$-tuples $(u_0,u_1,u_2,v_0,v_1,v_2)$ satisfying $|a_{u_1}-a_{u_0}|,|a_{u_2}-a_{u_0}|,|a_{v_1}-a_{v_0}|,|a_{v_2}-a_{v_0}|\le C_{\mathrm{int}}$ (where $C_{\mathrm{int}}=O(1)$ exceeds the interface height spread in \Cref{lem:st-width}) and $a_{v_0}-a_{u_0}\ge W/2$.
By the van den Berg--Kesten inequality, each such $6$-tuple has probability at most
\begin{align*}
 q_{u_0}\cdot \frac{q_{v_1}}{q_{u_1}}\cdot \frac{q_{v_2}}{q_{u_2}}\cdot \frac{q_z}{q_{v_0}}
 \le O(2^{-W/2})\,q_z.
\end{align*}
There are $O(N^6)$ such tuples (allowing repeated vertices and trivial end paths), contributing $O(N^6 2^{-W/2})q_z = O(\eta)q_z$ in total.
On the surviving event $\mathcal G_z$, taking $u_0\in X_{i-1}$ and $v_0\in X_i$ to be the first and last interface contacts of a traversal of $G_i$ (which satisfy $a_{v_0}-a_{u_0}\ge \ell_i-\ell_{i-1}-O(1)\ge W/2$ by \Cref{lem:st-width}) rules out two arc-disjoint crossings of $G_i$.
\end{proof}

\subsection{Computing arm contributions across cuts}

We maintain weighted lists of exploration records across cuts.
Each record stores its arm-origin index $j\in J\cup\{0\}$, a parent pointer, the arcs exposed on the current arm, and the vertices reached on the current arm.
Drawing from a list always selects proportionally to record weights.
We first describe the forward operations assuming admissible height estimates are available as each cut is reached.

Call an arm $(x_j,y)$ (with $A=A_j$ and $B=B(y)$) \emph{short} if $\sum_{i=A}^B H_i \le 6D$.
At step $B$, estimate every short arm probability $\tau_{jy}$ independently by the nonnegative scalar estimator of \Cref{thm:prepared}(a) with relative variance $u^2\defeq c_1/N$ for a small constant $c_1>0$, and multiply by $\widehat\alpha_j$.
The internal configuration of a short arm remains latent (unobserved), carrying its exact conditional distribution given $x_j\to y$ in the idealised process.
If a short arm is subsequently selected during ancestral configuration recovery, we draw its configuration conditionally via \Cref{thm:ordinary}(a) and the bi-directed coupling from $x_j$, as no downstream arm ever shares its arcs.

For all nonshort arms ($\sum_{i=A}^B H_i > 6D$), we use the following schedule.
Call an interior cut $i$ \emph{available} for saving records if $G_i$ is small ($H_i\le D$).
Let $i_{\mathrm{st}}(A)$ be the first available cut at least $A+2$, and let $i_{\mathrm{end}}(B)$ be the last available cut at most $B-2$, when they exist.
Whenever $B-A\ge 6$, nonconsecutiveness of large pieces ensures $i_{\mathrm{st}}(A)\le i_{\mathrm{end}}(B)$: we start one combined list for $A$ up to $i_{\mathrm{st}}(A)$ (imposing the lower height clip of \eqref{eq:st-clip}), advance and merge lists across successive available cuts (retaining each record's origin tag), save each list at its cut, and at step $B$ read all eligible origins in the saved list at $i_{\mathrm{end}}(B)$ and finish their arms together up to $B$ (imposing the upper height clip of \eqref{eq:st-clip}) by an ordinary layered exploration.
If $B-A<6$, any nonshort range $[A,B]$ contains a large piece, and we process all its eligible starts together directly at step $B$ by an ordinary layered exploration.

\paragraph{Stopping and restarting at an interface.}
To stop an exploration at $X_i$, exhaust all reachable vertices inside the permitted pieces up to $G_i$, revealing every permitted outgoing arc of every reached vertex, and retain the reached members of $X_i$ as \emph{active} vertices.
In a subsequent continuation from $X_i$, start from these active vertices, permit the still-untested arcs of $G_i$ together with the newly appended pieces, and retire all pieces earlier than $G_i$ (the index margins in $i_{\mathrm{st}}(A)$ and $i_{\mathrm{end}}(B)$ ensure that neither outer clip in \eqref{eq:st-clip} interferes with $G_i$).
By \Cref{lem:st-good}(a), a path on $\mathcal G_z$ cannot drop back to $X_{i-1}$ after hitting $X_i$.
Its last contact with the reached vertex set before leaving $G_i$ must occur at an active vertex in $X_i$, because any open outgoing arc from a non-active reached vertex inside the explored domain would already have reached its head.
The remainder of the path therefore uses only untested arcs, and induction maintains this invariant across every stop (including local returns within $G_i$).

\paragraph{Crossing a small piece.}
Suppose $G_i$ is small ($H_i\le D$) and we advance from the preceding cut $P=X_{i-1}$ to $Q=X_i$ across $G_i$ (or start from $P=\{x_j\}$ across an all-small initial range up to $i=i_{\mathrm{st}}(A)$).
For each supported pair $(v,w)\in P\times Q$, prepare the pair sampler of \Cref{thm:prepared}(b) on the new small subgraph together with an upper estimate $g_{vw}\in[\tau'_{vw},O(\tau'_{vw})]$ of its connection probability $\tau'_{vw}$, and set $g\defeq \sum_{v,w} g_{vw}$ (skipping $g=0$).
One \emph{pair proposal} selects $(v,w)$ with probability $g_{vw}/g$, draws $(Z_{vw},Y_{vw})$ from \Cref{thm:prepared}(b), multiplies its weight by $g/g_{vw}$, converts its undirected configuration into a bi-directed one from $v$, and zeroes the weight unless $(v,w)$ is the first connected pair in a fixed total order on $P\times Q$ in that directed configuration.
Because every choice of root $v$ induces the same unrestricted product arc distribution and the first-pair events partition $U_{\mathrm{cr}}\defeq \{P\to Q\}$, \eqref{eq:prep-contract} yields for the proposal output $(V,Y)$ and every nonnegative test $f$:
\begin{align}
 \E[V f(Y)] = \mu|_{U_{\mathrm{cr}}}(f)
 \quad\text{and}\quad
 \E[V^2 f(Y)] \le O(g)\,\mu|_{U_{\mathrm{cr}}}(f). \label{eq:st-owner}
\end{align}

Given cut effort $M'_i$, set $\lambda_i\defeq w_i/M'_i$.
From each parent record of weight $a'$, draw $\operatorname{Poi}(a'g/\lambda_i)$ independent pair proposals.
For each proposal, complete the untested arcs of the retained old piece independently, run the stopped exploration up to $X_i$ (checking the entry-ownership rule below when applicable), and on reaching $X_i$ emit $\operatorname{Poi}(V/g)$ copies of the stopped record, each assigned weight $\lambda_i$.
Because any continuation reaching $X_i$ traverses $P\to Q$ from its last old-interface contact, summing owners in \eqref{eq:st-owner} leaves a test depending \emph{only} on the stopped exploration, allowing us to discard any extra arcs probed solely to test pair ownership and complete all unexposed arcs independently in each emitted copy.

\paragraph{Ordinary layered explorations.}
We use the deferred-layer mechanism of \Cref{alg:ord-layer} for every nonshort arm ending, and also to reach $X_{i-1}$ prior to crossing a small piece $G_i$ whenever an advance to $i$ (or a start to $i=i_{\mathrm{st}}(A)$) traverses an intervening large piece.
Starts without a previous saved list attach one virtual resolved vertex of weight $\widehat\alpha_j$ with a deterministic open arc to $x_j$ for each eligible origin $j$.
Starts from a previous saved list at scale $w$ of total eligible weight $a'$ (at effort $P_*$) make $\lceil P_* a'/w\rceil$ independent proportional draws from the list (skipping $a'=0$), give each draw equal weight summing to $a'$, complete its retained old piece once, and treat that old side (including its entry interface) as one initial deferred layer saving records immediately before popping entry vertices (retaining the old context by a pointer while subsequent residual explorations avoid the old side).
Within the new subgraph, install descending dyadic scales $\theta$ at record weight $\theta/[P_*(1+d_*)]$ (for an upper bound $d_*$ on the number of scales), thinning launches by nonempty outgoing arc sets as in \Cref{sec:ord-sparse}.
By \eqref{eq:ord-refine}, this preserves the exact first-moment measure at every exit.

\paragraph{Selecting a unique entry vertex via Menger's theorem.}
When an intermediate ordinary exploration ends at $X_{i-1}$ (with $P_*=M'_i$) before crossing the next small piece $G_i$, \Cref{alg:ord-layer} leaves records attached to individual vertices $v\in X_{i-1}$ carrying privately barred vertex sets inside $G_{i-1}$.
From each record of weight $a'$ at $v\in X_{i-1}$, draw independently $\operatorname{Poi}(M'_i a'/w_{i-1})$ copies of weight $w_{i-1}/M'_i$, complete $G_{i-1}$ independently in each copy, and recompute the full unbarred stopped exploration up to $X_{i-1}$, keeping $v$ distinguished.
To prevent a completion that reaches several vertices of $X_{i-1}$ from being counted multiple times when crossing $G_i$, during the subsequent small crossing of $G_i$ we enforce the \emph{entry-ownership test}: require at least one newly active vertex $u\in X_i$, and for \emph{every} newly active $u\in X_i$, require $v$ to be the first vertex (in a fixed order on $X_{i-1}$) among all old-active vertices of $X_{i-1}$ that can reach $u$ along untested arcs of $G_{i-1}$ and arcs of $G_i$.

This test inspects only rows already exposed by the new stopped exploration at $X_i$, and clearly at most one distinguished $v\in X_{i-1}$ can pass on any completion.
Conversely, on $\mathcal G_z$, \Cref{lem:st-good}(b) and the directed edge-version of Menger's theorem guarantee that a single bottleneck arc of $G_i$ belongs to \emph{every} directed crossing from $X_{i-1}$ to $X_i$ in $G_i$.
Because every path from an old-active vertex of $X_{i-1}$ to a new-active vertex $u\in X_i$ contains such a crossing, splicing paths at this common bottleneck arc implies that the eligible subset of old-active vertices in $X_{i-1}$ is \emph{identical} for every active $u\in X_i$.
Consequently, a unique distinguished vertex $v\in X_{i-1}$ passes on $\mathcal G_z$, and from that $v$ there is an open path to \emph{every} active $u\in X_i$ (and hence onward to $z$) using only arcs uninspected at the preceding stop.

\subsection{Conditional moment bounds and online cut calibration}

Fix a target vertex $z$.
For the analysis, a \emph{forecast} integrates the remaining required arm and jump events of \eqref{eq:st-rec} over the unexposed arcs of each current record, multiplied by its weight and uncommitted jump odds (holding $Z_{\mathrm{jmp}}$ outside).
When a saved list serves multiple endings, partition its forecast across the disjoint next-jump or final-target assignments (whose residual jump-odds ratios sum to at most $1/Z_{\mathrm{jmp}}$) and update only the processed portion at each operation.
Define the \emph{upper forecast} by requiring actual arm success on unexposed permitted arcs (including the next small crossing and entry-ownership test ahead of an intermediate ordinary exploration), and define the \emph{lower forecast} by intersecting each term with $\mathcal G_z$.
Concatenation makes the upper forecast a supermartingale, while \Cref{lem:st-good}, \eqref{eq:ord-refine}, and unique ownership make the lower forecast a martingale (also when tested against any fixed nonnegative configuration test).

\begin{lemma}\label{lem:st-var}
Let $X$ be the upper forecast for $z$ divided by $q_z$, let $X'$ be its value after one operation, and let $x$ be the portion of $X$ assigned to that operation.
Conditionally on the past, a small-piece start/advance or intermediate exploration at effort $M'_i$ has conditional variance $O(x/M'_i)$ for $X'$, an ordinary ending at effort $P_*$ has conditional variance $O(x/P_*)$, and a batch of short-arm scalars adds at most $u^2 X^2$ to the conditional variance.
\end{lemma}
\begin{proof}
At a stopped interface $X_i$, any successful continuation to $z$ requires an open path from the active subset of $X_i$ to $z$ on currently uninspected arcs (including future jumps).
Restoring exposed arcs independently, reversing arc directions, and applying \eqref{eq:glue} with $q_v=\Theta(w_i)$ on $X_i$ (\Cref{lem:st-width}) bounds the total continuation probability $f$ across all disjoint remaining jump assignments by $0\le f\le O(\min\{1,q_z/w_i\})$ (absorbing $1/Z_{\mathrm{jmp}}=O(1)$).
Let $\mu_{\mathrm{pass}}$ be the continuing measure on passing records from a parent of weight $a'$, whose first-moment contribution is $a'\mu_{\mathrm{pass}}(f)$.
By the compound Poisson variance identity and \eqref{eq:st-owner}, the conditional variance of its child contributions is at most
\begin{align*}
 \frac{a'g}{\lambda_i}\,\lambda_i^2\,\E\bigl[(V/g + V^2/g^2)\mathbf{1}\{\text{pass}\}\,f^2\bigr]
 \le O(a'\lambda_i)\,\mu_{\mathrm{pass}}(f^2)
 \le O\Bigl(\frac{q_z}{M'_i}\Bigr) a'\mu_{\mathrm{pass}}(f).
\end{align*}
The intermediate Poisson-copy step at $X_{i-1}$ obeys the same bound because the entry-ownership test guarantees an uninspected continuation path starting from the distinguished vertex $v\in X_{i-1}$ itself.

In an ordinary layered exploration, let $f_m$ be the conditional probability of the assigned continuation at the $m$-th deferred pop (to the distinguished exit $v$ in an intermediate exploration, or to the jump tail or $z$ in an ending).
These events are disjoint on any common completion, and every current or later successful pop requires a path on currently unexposed rows from the current layer (or old-side entry interface) to its exit followed by its unexposed continuation to $z$.
Setting $K_\theta\defeq C'\min\{1,q_z/\theta\}$, the tower property and \eqref{eq:glue} give $\E[\sum_{r\ge m} f_r \mid \mathcal H_m]\le K_\theta$, so the ordered-index calculation of \eqref{eq:ord-moment} at $m=2$ gives
\begin{align*}
 \E\biggl[\Bigl(\sum_m f_m\Bigr)^2\biggr] \le 2 K_\theta\,\E\biggl[\sum_m f_m\biggr].
\end{align*}
Multiplying by the record weight $\theta/[P_*(1+d_*)]$ (or $\le w/P_*$ on the initial fixed-count draw layer) bounds each layer's conditional variance by $O(q_z/[P_*(1+d_*)])$ times its assigned first moment, summing across $\le 1+d_*$ orthogonal layer steps and dividing by $q_z^2$ to give $O(x/P_*)$.
Finally, each short-arm scalar multiplies an independent latent configuration integral with relative variance $u^2$, so the triangle inequality in $L^2$ across nonnegative summands bounds the batch variance by $u^2 X^2$.
\end{proof}

\paragraph{A unified effort budget along each jump sequence.}
For $1\le i\le k$, set $H'_i\defeq \sum_{1\le j\le k:\,|j-i|\le 16} H_j$, which upper-bounds the subgraph volume of every operation at step $i$ and satisfies $\sum_{i=1}^k H'_i = O(N)$.
Assign each operation $r$ at step $i$ the effort
\begin{align}
 P_r \defeq \Biggl\lceil \frac{C_1 N}{H'_i + D\,\mathbf{1}\{r\text{ is an ordinary ending}\}} \Biggr\rceil \label{eq:st-effort}
\end{align}
for a sufficiently large constant $C_1$.
Along any single jump sequence $\omega$, every ordinary ending completes a nonshort arm of volume $\sum_{j=A}^B H_j > 6D$, and because the arms of $\omega$ occupy disjoint interval ranges, their extra $D$ terms sum to $O(N)$, ensuring $\sum_{r\text{ on }\omega} 1/P_r = O(1/C_1)$.
Letting $X_\omega$ denote $\omega$'s contribution to $X$, $I_\omega$ its pending operations (determined by $\omega$ and the coarse intervals before any cut is refined), $R\defeq \sum_\omega X_\omega \sum_{r\in I_\omega} C_2/P_r$ for a constant $C_2$ covering \Cref{lem:st-var} (so $R=O(1/C_1)$ initially), and $X^-\in[0,X]$ the normalised lower forecast, define for a small constant $v_0>0$ the nonnegative potential
\begin{align}
 \Phi \defeq X^2 - 2X^- + 1 + R + v_0 = (X-1)^2 + 2(X-X^-) + R + v_0. \label{eq:st-pot}
\end{align}
Across every exploration step (subdividing a multi-layer exploration's $C_2/P_r$ charge across its fixed layer bound), $R$ drops in conditional expectation by at least $C_2 x/P_r$, compensating $\Var[X'\mid\text{past}]$ so $\E[\Phi'\mid\text{past}]\le \Phi$, while each of the $\le k\le N$ short-arm batches increases $\E[\Phi'\mid\text{past}]$ by at most $u^2 X^2 \le 2u^2(1+1/v_0)\Phi$.
Dividing cumulatively by $\le (1+2(c_1/N)(1+1/v_0))^k \le 2$ (for small $c_1$) yields a nonnegative supermartingale starting at $\Phi_0 = O(\eta + 1/C_1 + v_0)$, which can be made arbitrarily small and proves $\E[W_z^2]=O(q_z^2)$.

\begin{algorithm}[tb]
\caption{Subquadratic single-source planar connection sweep}\label{alg:st-sweep}
\begin{algorithmic}[1]
\Require Plane multigraph of size $n$, source $s$, mass deficit $\nu$, coupling tolerance $\delta_{\mathrm{cpl}}$
\State Construct coarse profile $f$, series chains $K_{\mathrm{gr}}$, and levels $\ell_0,\dots,\ell_k$, setting efforts by \eqref{eq:st-effort}
\State Start $r=\Theta(\log((N+2)/\delta'))$ synchronised replicas with $\widehat\alpha_0=1$ and empty saved lists
\For{$i=1,\ldots,k$}
    \State Estimate unknown heights through $\chi\le \ell_i+10L$ by temporary explorations from cut $m\le i-8$
    \If{$i<k$} \State Fix the common refined lower cut at $\ell_i$ (and hence $X_i$) across all replicas \EndIf
    \State Draw fresh short-arm scalars and finish nonshort arms having $B(y)=i$ by exploration
    \State Sum contributions to $\widehat d(y)$ and update $\widehat\alpha_j$ via \eqref{eq:st-rec}
    \If{$i<k$ and $G_i$ is small}
        \State Advance the preceding saved list to $X_i$, merge starts with $i_{\mathrm{st}}(A)=i$, and save at $X_i$
    \EndIf
\EndFor
\State \Return $Z_{\mathrm{jmp}}\widehat d(v)$ and ancestral pointers in replica $1$, restoring the original graph
\end{algorithmic}
\end{algorithm}

\paragraph{Online calibration of refined cuts.}
Before step $i$ of \Cref{alg:st-sweep}, all vertices with $\chi\le \ell_{i-1}+10L$ already have $O(1)$-accurate height estimates (vacuously at $i=1$).
Let $m$ be the last available cut $\le i-8$ ($m\ge i-9$ whenever $m>0$, since large pieces are nonconsecutive, and $m=0$ when $i\le 9$).
To resolve unknown vertices through $\chi\le \ell_i+10L$ without depending on cut $i$, run temporary ordinary explorations with upper domain clip $\chi\le \ell_i+25L$ at large constant effort $P_0$ from the saved list at $m$ (for starts with $i_{\mathrm{st}}(A)\le m$) and from each of the $O(1)$ remaining starts $A\le i$ in $K_A^+$.
For any unknown vertex $v$ with $a_v\le \ell_i+15L$, every path on $\mathcal G_v$ stays within $\chi\le \ell_i+16L$ and cannot use a jump with $A_j>i$ (which lands at $\chi>\ell_i+100L$), so both forecasts apply with $O(1/P_0)$ added to $R$.

Test unknown vertices with $\chi\le \ell_i+12L$ (which all satisfy $a_v\le \ell_i+15L$ by \eqref{eq:st-height}) across the descending dyadic scales $\theta$ in the union of $L$-neighbourhoods of $\chi$ through $\ell_i+11L$ (at most $J_i = O(1+L+\text{local compressed length})$ scales), resolving already-known vertices at their stored scales.
At each scale $\theta$, draw fresh pilot excursions of weight $\theta/(K_p Z_{\mathrm{jmp}})$ in each of the $r$ replicas (discarding pilot records), so an unknown vertex $v$'s pilot visit count in a replica is conditionally $\operatorname{Poi}(K_p Z_{\mathrm{jmp}} Q_v/\theta)$, where $Z_{\mathrm{jmp}} Q_v$ is its temporary forecast, and resolve $v$ when its median count across replicas is $\ge K_p$ (installing resolved vertices at weight $\theta/[P_0(1+J_i)]$).

To verify high-probability validity, stop immediately before the first inadmissible cut decision.
Because common decisions precede conditionally independent sampling across replicas, for \emph{every} subset $S\subseteq\{1,\dots,r\}$ the product of normalised potentials \eqref{eq:st-pot} over $S$ is a supermartingale.
Since $Z_{\mathrm{jmp}}Q_v/q_v\notin[1/2,3/2]$ forces a replica's potential to be $\ge 1/8$, Markov's inequality bounds the probability that all replicas in a fixed $\lceil r/8\rceil$-subset deviate by $(8\Phi_0)^{\lceil r/8\rceil}$.
For $\Phi_0<1/64$, summing over $\le 2^r$ subsets ensures that at least $7r/8$ replicas satisfy $Z_{\mathrm{jmp}}Q_v/q_v\in[1/2,3/2]$ except with probability $\exp(-\Omega(r))$, whereupon Poisson Chernoff tails exclude $q_v\le \theta/8$ and include $q_v\ge 4\theta$ across all tested scales.
Replacing any inadmissible decision by true heights in the idealised process before continuing keeps all moment and work bounds unconditional while changing the execution with probability at most $\delta'$.

\subsection{Expected work and choice of exponents}\label{sec:st-cost}

\begin{lemma}\label{lem:st-prices}
Let $h_{\mathrm{op}}$ bound the total size of the pieces in an operation (including any retained old piece), let $h'$ bound the size of the new small subgraph when using \eqref{eq:st-owner}, and let $d_*$ bound the number of dyadic scales in an ordinary exploration.
Apart from pair-table preparation and reading the old list, the expected costs at effort $P_*$ are
\begin{align*}
 &\softO\bigl(P_*\bigl(b^3 (h')^{2-c_\ell} + b^4 h_{\mathrm{op}}\bigr)\bigr) &&\text{for a small-piece crossing, and}\\
 &\softO\bigl(P_* h_{\mathrm{op}}(1 + d_* + b)\bigr) &&\text{for an ordinary layered exploration.}
\end{align*}
\end{lemma}
\begin{proof}
Applying the upper forecast \eqref{eq:st-in} unconditionally at each vertex of the $O(b)$-sized union of admissible ports at scale $w$ (\Cref{lem:st-width}) bounds a saved list's expected total mass by $O(bw)$ and its expected length at effort $P_*$ by $O(bP_*)$ (and likewise for distinguished entry copies).
Across a small piece from $X_{i-1}$ to $X_i$, Harris's inequality over $O(b^2)$ port pairs gives $g=O(b^2 w_i/w_{i-1})$ and hence $O(b^3 P_*)$ expected pair proposals (for new starts at $A$, summing \eqref{eq:st-in} over $O(b)$ exits gives $O(bP_*)$ proposals), each costing one prepared draw $\softO((h')^{2-c_\ell})$ plus $O(b)$ graph searches of cost $O(h_{\mathrm{op}})$.

In an ordinary exploration, the $O(1+bP_*)$ initial list draws and distinguished copies cost $\softO((1+bP_*)h_{\mathrm{op}})$.
At each dyadic scale $\theta$, every unresolved vertex $v$ (and outgoing menu arc $uv$, since $q_u p_{uv}\le q_v$) receives $O(P_*(1+d_*)q_v/\theta)$ expected visits, summing geometrically to $O(P_*(1+d_*))$ per incidence while $v$ is unresolved, plus $\softO(P_* h_{\mathrm{op}} d_*)$ level-scanning and pilot overhead.
Each saved list is read only $O(1)$ times across advances, endings, and temporary calibrations.
\end{proof}

\begin{proof}[Proof of \Cref{thm:stream}]
For small-piece starts and advances, \eqref{eq:st-effort} gives $P_r=O(N/H'_i)$ and $h'\le H'_i$.
By \Cref{lem:st-prices}, concavity of $x^{1-c_\ell}$ ($0<c_\ell<1$), $\sum_{i=1}^k H'_i = O(N)$, and $k=O(N/W)$, their total expected work up to $\softO(1)$ is
\begin{align*}
 O\biggl(N b^3 \sum_{i=1}^k (H'_i)^{1-c_\ell} + N b^4 k\biggr)
 \le O\bigl(N^{2-c_\ell} b^3 k^{c_\ell} + N b^4 k\bigr)
 \le O\Bigl(N^2\Bigl(\frac{b^3}{W^{c_\ell}} + \frac{b^4}{W}\Bigr)\Bigr).
\end{align*}
For ordinary explorations whose index neighbourhood meets a large piece ($O(N/D)$ indices, including temporary calibrations), $P_r=O(N/H'_i)$ and $\sum d_* = O(NW/D + N/b)$ by \eqref{eq:st-span}, giving total cost
\begin{align*}
 \softO\Bigl(N\Bigl(\frac{NW}{D} + \frac{N}{b} + \frac{Nb}{D}\Bigr)\Bigr)
 = \softO\Bigl(N^2\Bigl(\frac{W}{D} + \frac{1}{b}\Bigr)\Bigr).
\end{align*}
All other ordinary explorations are endings or temporary calibrations away from large pieces, where $P_r=O(N/D)$ and $d_*=O(W+D/b)$, summing over $\sum_i H'_i=O(N)$ to
\begin{align*}
 \softO\Bigl(\frac{N}{D}\cdot N\Bigl(W + \frac{D}{b} + b\Bigr)\Bigr)
 = \softO\Bigl(N^2\Bigl(\frac{W}{D} + \frac{1}{b}\Bigr)\Bigr).
\end{align*}
Finally, for each of the $O(N)$ arm origins, all its $O(D)$ short endings lie inside a subgraph of size $O(D)$.
Preparing all small-piece pair tables and evaluating all short-arm scalars at $u^2=\Theta(1/N)$ via \Cref{thm:prepared} therefore costs $\softO(N D^{C+1} N^{s_0/2})$ (enlarging $C$ to cover preparation and conditional draws).

Set
\begin{align*}
 &\lambda_0 \defeq 1 - \frac{s_0}{2}, &
 &a \defeq \frac{\lambda_0}{20(C+1)}, &
 &\beta \defeq \frac{a c_\ell}{8}, &
 &\kappa_0 \defeq \frac{\beta}{16}.
\end{align*}
With $W=\lceil N^a\rceil$, $b=\lceil N^\beta\rceil$, and $D=W^2$, the crossing and ordinary-exploration terms save $5\beta$, $a-4\beta$, $a$, and $\beta$ in the exponent of $N$, while short arms and preparation save $\lambda_0 - 2a(C+1) \ge \frac{9}{10}\lambda_0$.
Since $N=\softO(n^{1+\kappa_0})$ and $(1+\kappa_0)(2-\beta)<2-\kappa_0$, combining with the initial coarse profile cost $\softO(n^{2-\kappa_0}+n^{1+\kappa_0})$ gives expected work $\softO(n^{2-c_0})$ for $c_0\defeq \kappa_0/2>0$.

To recover one configuration at $v$ when $W_v>0$, follow persistent parent pointers along one proportionally elected ancestry (completing any single elected short arm via \Cref{thm:ordinary}(a)), fill unexposed arcs independently, enforce the open/closed jump sequence, project bi-directed arcs from $s$ to undirected edges, take conjunctions on series chains, and restore initially deleted edges.
Rounding positive input probabilities within relative error $O(\eta/n)$ on $\min\{p_e,1-p_e\}$ distorts densities by $\exp(\pm O(\eta))$ (scaled down by the upper factor to preserve $\E[M_v]\le\mu|_{F_v}$), rounding list-draw counts via $\lceil 2 P_* a'/w\rceil\in[P_* a'/w, 1+4P_* a'/w]$ avoids exact integer-boundary comparisons, and imposing a polynomial work cap $T$ with per-step coupling allowance $\delta_{\mathrm{cpl}}/(100 T^4)$ (including $\delta'$) bounds total coupling discrepancy by $\delta_{\mathrm{cpl}}$.
\end{proof}

\section{Simultaneous connection estimates for ordered boundary pairs}\label{sec:diagonal}

Opening an annulus along a simple cut arc produces a plane disc carrying two ordered terminal lists along its two cut banks.
Whereas \Cref{thm:stream} estimates connection probabilities from a \emph{single} source in $\softO(n^{2-c_0})$ time, our random-cut estimators require the \emph{diagonal} entries $\Pr[a_i\leftrightarrow b_i]$, where every entry has a different source and target.
In this section we prove \Cref{lem:diagonal}: planar duality and conditional negative association imply that the boundary connection matrix $K_{ij}=\Pr[a_i\leftrightarrow b_j]$ has nonnegative $2\times 2$ minors, enabling a balanced pivot recursion with geometric row scaling to resolve all $m$ diagonal entries simultaneously using only $O(\log^2 m)$ virtual-source calls to \Cref{thm:stream}.

Let $a_1,\dots,a_m,b_m,\dots,b_1$ appear in this cyclic order around the outer boundary of a plane multigraph drawn in a disc (accommodating repeated boundary vertices by attaching distinct degree-$1$ pendant terminals via deterministically open edges in the prescribed cyclic order).
For $1\le i,j\le m$, let $K_{ij}\defeq \Pr[a_i\leftrightarrow b_j]$.

\begin{lemma}\label{lem:diagonal}
For a plane disc multigraph of total size $n$ (including the $m$ boundary pairs) and $0<\delta_{\mathrm{cpl}}<1/4$, we can compute numbers $u_1,\dots,u_m$ satisfying $K_{ii}\le u_i\le 256 K_{ii}$ for all $1\le i\le m$ with probability at least $1-\delta_{\mathrm{cpl}}$ in time $\softO(n^{2-c_0})$, with polylogarithmic dependence on $1/\delta_{\mathrm{cpl}}$.
\end{lemma}
\begin{proof}
We first establish $2\times 2$ total nonnegativity of $K$, next implement approximate matrix-vector products $Kx$ and $K^{\mathsf T}x$ via virtual-source calls to \Cref{thm:stream}, and finally resolve all diagonal entries across $O(\log m)$ levels of balanced interval bisection.

\emph{Step~1: Nonnegative $2\times 2$ minors.}
We show that for all $1\le i<j\le m$ and $1\le k<l\le m$,
\begin{align}
 K_{il} K_{jk} \le K_{ik} K_{jl}. \label{eq:diag-minor}
\end{align}
In any independent bond percolation model, partition a designated collection of vertex occurrences into four sets $A,B,C,D$, and for $X\subseteq A\cup B\cup C\cup D$ let $H_{\mathrm{sep}}(X)$ denote the probability that no open cluster touches both $X$ and $(A\cup B\cup C\cup D)\setminus X$.
We claim that
\begin{align}
 H_{\mathrm{sep}}(A\cup B)\,H_{\mathrm{sep}}(A\cup C) \le H_{\mathrm{sep}}(A)\,H_{\mathrm{sep}}(A\cup B\cup C). \label{eq:diag-sets}
\end{align}
To prove \eqref{eq:diag-sets}, condition on $E\defeq \{A\nleftrightarrow D\}$, assuming $\Pr[E]>0$ since otherwise the left-hand side vanishes.
Wire $A$ into one vertex and $D$ into one vertex.
On $E$, this wiring preserves the disconnection events $X_B\defeq \{A\nleftrightarrow B\}$, $X_C\defeq \{A\nleftrightarrow C\}$, $Y_B\defeq \{D\nleftrightarrow B\}$, and $Y_C\defeq \{D\nleftrightarrow C\}$.
By van den Berg, H\"aggstr\"om, and Kahn~\cite[Theorems~1.3--1.5]{BHK06}, decreasing tests of opposite conditioned clusters ($X_C$ and $Y_B$, or $X_B$ and $Y_C$) have nonpositive conditional covariance given $E$, while decreasing tests of the \emph{same} cluster ($X_B$ and $X_C$, or $Y_B$ and $Y_C$) have nonnegative conditional covariance given $E$.
Consequently,
\begin{align*}
 H_{\mathrm{sep}}(A\cup B) &\le \Pr[E]\,\Pr[X_C\cap Y_B\mid E] \le \Pr[E]\,\Pr[X_C\mid E]\Pr[Y_B\mid E], \\
 H_{\mathrm{sep}}(A\cup C) &\le \Pr[E]\,\Pr[X_B\cap Y_C\mid E] \le \Pr[E]\,\Pr[X_B\mid E]\Pr[Y_C\mid E].
\end{align*}
Multiplying the two inequalities and recombining $\Pr[X_B\mid E]\Pr[X_C\mid E]\le \Pr[X_B\cap X_C\mid E]$ and $\Pr[Y_B\mid E]\Pr[Y_C\mid E]\le \Pr[Y_B\cap Y_C\mid E]$ yields \eqref{eq:diag-sets}.

Now surround the disc by an exterior $4$-cycle passing through $a_i,a_j,b_l,b_k$ in cyclic order, pass to its interior planar dual (declaring a dual edge open precisely when its primal edge is closed), and label the interior dual faces incident to the four successive exterior cycle arcs $(a_i,a_j)$, $(a_j,b_l)$, $(b_l,b_k)$, and $(b_k,a_i)$ by $B,A,C,D$, respectively (allowing coincident faces).
For any contiguous interval of two or one exterior arcs, dual separation of those arc faces from the complementary arc faces is equivalent to a primal open path inside the disc joining the two primal endpoints of that interval: a simple primal open path separates the two dual sides by Jordan separation, and conversely two-colouring the dual clusters by the two separated arc groups (giving the unbounded exterior face one colour) makes the bichromatic dual boundary an even subgraph whose restriction inside the disc consists of primal open edges having odd degree exclusively at the interval's two primal endpoints.
Thus $H_{\mathrm{sep}}(A\cup B)=K_{il}$, $H_{\mathrm{sep}}(A\cup C)=K_{jk}$, $H_{\mathrm{sep}}(A)=K_{jl}$, and $H_{\mathrm{sep}}(A\cup B\cup C)=K_{ik}$, so \eqref{eq:diag-sets} gives \eqref{eq:diag-minor}.

\emph{Step~2: Virtual-source matrix-vector products and interval sandwich.}
Detect zero diagonal entries by graph search and work separately inside each connected support component (where $K_{ij}>0$ on the submatrix and total size across components is $O(n)$).
Given a nonzero vector $x\in\mathbb R_{\ge 0}^m$ with $X_{\mathrm{sum}}\defeq \sum_{j=1}^m x_j$ and $0<\eta<1/8$, adjoin a virtual source outside the disc with independent spokes to $b_j$ of open probabilities $\eta x_j/X_{\mathrm{sum}}$.
Its connection probabilities $q_i$ to $a_i$ satisfy
\begin{align*}
 (1-\eta)(Kx)_i \le \frac{X_{\mathrm{sum}}}{\eta}\,q_i \le (Kx)_i,
\end{align*}
counting events with exactly one open spoke for the lower bound and applying a union bound over spokes for the upper bound.
Attaching spokes to $a_i$ instead evaluates $K^{\mathsf T}x$.
Set $D_0\defeq 2+\lceil\log_2(2m)\rceil$ and $d\defeq 1/(1000(D_0+1))$.
Taking $\eta=\nu=d/100$ and averaging $O(d^{-2})$ independent runs of \Cref{thm:stream}, followed by coordinatewise medians across $O(\log(n/\delta_{\mathrm{cpl}}))$ blocks, evaluates every entry of $Kx$ or $K^{\mathsf T}x$ within $\log_2$-error $d/4$ in $\softO(n^{2-c_0})$ time.

Start with the full component index interval (obtaining its endpoint rows and columns from unit vectors) and maintain on each active interval $[l,r]$ its endpoint rows and columns restricted to $[l,r]$ within $\log_2$-error $d$.
For every $x\in[l,r]$, \eqref{eq:diag-minor} provides the sandwich
\begin{align*}
 L_x \defeq \max\Bigl\{\frac{K_{xl}K_{lx}}{K_{ll}},\,\frac{K_{xr}K_{rx}}{K_{rr}}\Bigr\}
 \le K_{xx}
 \le \min\Bigl\{\frac{K_{lx}K_{xr}}{K_{lr}},\,\frac{K_{rx}K_{xl}}{K_{rl}}\Bigr\} \defeq U_x,
\end{align*}
whose computed estimates $\widehat L_x,\widehat U_x$ have $\log_2$-error at most $3d$.
Whenever $\widehat U_x\le 64\widehat L_x$, return $u_x\defeq 2\widehat U_x$, which resolves both endpoints $l,r$ and satisfies $K_{xx}\le u_x\le 128\cdot 2^{6d}K_{xx}<256 K_{xx}$.
If unresolved indices remain in $[l,r]$, let $y$ be their median and bisect into $[l,y]$ and $[y,r]$, terminating in at most $D_0$ levels.

\emph{Step~3: Simultaneous pivot rows via geometric decay.}
At one tree level, index the intervals requiring bisection from left to right as $[l_1,r_1],\dots,[l_s,r_s]$ with unresolved medians $y_j\in(l_j,r_j)$.
Because $\widehat U_{y_j}>64\widehat L_{y_j}$ and $2^{6d}<2$, we have $U_{y_j}>32 L_{y_j}$.
For every $a\le l_j$, \eqref{eq:diag-minor} implies that $K_{ax}/K_{y_j x}$ is nonincreasing in $x$ and drops by more than $32$ across $[l_j,r_j]$:
\begin{align*}
 \frac{K_{a r_j}/K_{y_j r_j}}{K_{a l_j}/K_{y_j l_j}}
 \le \frac{K_{l_j r_j} K_{y_j l_j}}{K_{l_j l_j} K_{y_j r_j}}
 \le \frac{L_{y_j}}{U_{y_j}} < \frac{1}{32},
\end{align*}
and reversing orders gives the symmetric $>32$ drop from right to left for every $a\ge r_j$.

Retaining finished leaves in the binary interval tree, tile each gap $[r_j,l_{j+1}]$ between consecutive split intervals by at most $2D_0+2$ maximal previously stored intervals $[s',t']$.
By \eqref{eq:diag-minor}, whenever $a\le s'\le t'\le c$, the ratio $h_{s't'}\defeq K_{s't'}/K_{s's'}$ satisfies
\begin{align*}
 \frac{K_{at'}}{K_{as'}} \le h_{s't'} \le \frac{K_{ct'}}{K_{cs'}}.
\end{align*}
Set $\beta_1\defeq 1$ and define successive pivot scales from already-stored endpoint entries by
\begin{align*}
 \frac{\beta_{j+1}}{\beta_j} \defeq \frac{\widehat K_{y_j r_j}}{\widehat K_{y_{j+1} l_{j+1}}} \prod_{[s',t']\text{ in gap}} \widehat h_{s't'}.
\end{align*}
Because total $\log_2$-error across the product is at most $(4D_0+6)d<1$, at $l_{j+1}$ the scaled row $\beta_j K_{y_j,\cdot}$ is at most $2\beta_{j+1} K_{y_{j+1},\cdot}$ (and vice versa at $r_j$), while each intervening split interval $[l_u,r_u]$ contributes a factor $<1/32$.
Multiplying step by step, a pivot $y_{j'}$ at index distance $k=|j'-j|\ge 1$ contributes at most $2^k 32^{1-k}$ times $\beta_j K_{y_j,x}$ at every $x\in[l_j,r_j]$.
Grouping active pivots by $j\bmod \lceil\log_2(100/d)\rceil$ bounds the geometric sum of all other pivots in the same group by $<(d/4)\beta_j K_{y_j,x}$ on $[l_j,r_j]$, so one call to $K^{\mathsf T}x$ per residue group (and one to $Kx$ with $K,K^{\mathsf T}$ interchanged) recovers all new endpoint rows and columns within $\log_2$-error $d$ using $O(D_0\log(2/d))$ total calls to \Cref{thm:stream}.
Because positive entries are bounded below by simple path products, scale exponents remain polynomial in $n$ and input log-costs, so mantissa-exponent arithmetic with $O(\log(n/d))$ guard bits keeps roundoff well within the comparison slack.
\end{proof}
\section{Testing candidate edges and the small-height regime}\label{sec:regimes}

We now return to the bounded-degree dual multigraph $G^*=(V^*,E^*)$ of size $n=O(|V|)$ embedded in the punctured sphere (\Cref{sec:probe}), where $F$ is the separating-cycle event, $U=\Pr[F]$, $H=-\log_2 U$, and $C_*$ is the canonical separating cycle.
Given any candidate edge $e\in E^*$ and an assigned ownership event $D_e\subseteq \{e\in C_*\}$, \eqref{eq:prim-pushforward} reduces sampling on $D_e$ to sampling the double-cover connection event $A_e$.
In this section we describe two algorithmic implementations of this edge test (\Cref{sec:test}) and combine the second implementation with Lipton--Tarjan planar separators to settle the small-height regime $H\le b_0\approx n^{0.49}$ (\Cref{sec:low}).

\subsection{Two ways to pay for an edge test}\label{sec:test}

Depending on whether we test few edges at arbitrary probability depth or many separator edges down to a prescribed probability floor, we implement \eqref{eq:prim-pushforward} in one of two ways:
\begin{enumerate}
\item \emph{Planar double-cover test.}
Run \Cref{thm:stream} on the independent double cover $\widetilde G\setminus\{e^0,e^1\}$ with mass-deficit parameter $\nu$ to obtain a weighted configuration $(W,\widetilde Y)$ for $A_e$.
Project $Y\defeq \Pi_e(\widetilde Y)$ via \Cref{lem:prim}, and output $(p_e W, Y)$ if $Y\in D_e$ and $0$ otherwise.
By \eqref{eq:prim-pushforward} and \eqref{eq:probe}, in the idealised computation the first-moment measure is dominated by $\mu_{G^*}|_{D_e}$ with missing mass at most $p_e\nu Q_e\le 2\nu U$, while dropping the test $D_e$ bounds the second moment by $\E[(p_e W)^2]\le O(p_e^2 Q_e^2)=O(U^2)$.
The expected running time is $\softO(n^{2-c_0})$, including configuration recovery.
\item \emph{Probability-scale bypass test.}
Fix a reference probability scale $u_0\in(0,1)$.
Augment $\widetilde G\setminus\{e^0,e^1\}$ by a new source $s_{\mathrm{aug}}$ joined by a private edge of open probability $p_e$ to $u^0$ and by an independent \emph{bypass} edge of open probability $u_0$ directly to the target $v^{1\oplus z_e}$ (the bypass need not preserve planarity).
By \eqref{eq:probe}, the augmented connection probability $q_{\mathrm{aug}}\defeq \Pr[s_{\mathrm{aug}}\leftrightarrow v^{1\oplus z_e}]$ satisfies
\begin{align*}
 u_0 \le q_{\mathrm{aug}} = u_0 + (1-u_0)p_e Q_e \le u_0 + 2U.
\end{align*}
Run the bounded trial \eqref{eq:ordinary-marked} of \Cref{thm:ordinary}(a) down to scale $u_0$ on this augmented connection to obtain $(Z,\widetilde Y_{\mathrm{aug}})$.
Retain the weight $Z$ (and output $(Z,\Pi_e(\widetilde Y))$) precisely when the private edge $(s_{\mathrm{aug}},u^0)$ is open, $A_e$ holds on $\widetilde Y$, and $\Pi_e(\widetilde Y)\in D_e$, allowing either state of the bypass edge, and output $0$ otherwise.
By \Cref{lem:prim} and \eqref{eq:ordinary-marked}, in the idealised computation this trial has exact first-moment measure $\mu_{G^*}|_{D_e}$ and second moment at most $64 q_{\mathrm{aug}}\Pr[D_e]\le 64(u_0+2U)\Pr[D_e]$.
The deterministic running time is $\softO(n\min\{n,1+\log_2(1/u_0)\})$.
\end{enumerate}
Both implementations apply equally well inside any subgraph of $G^*$ equipped with its own local canonical cycle and completed independently from $\mu_{G^*}$ outside the subgraph.

To localise cycles when $H$ is small (and again inside thin strips in \Cref{sec:chart,sec:geometry}), we use the planar separator theorem of Lipton and Tarjan~\cite[Sections~2 and~3]{LT79} in the following form.

\begin{lemma}\label{lem:separator}
Every bounded-degree plane multigraph of size $d$ and threshold $1\le h\le d$ admits a vertex separator of size $O(d/\sqrt h)$ whose removal leaves connected components each of size at most $h$, computable in $\softO(d)$ time.
In a full binary separator recursion down to constant-size leaves, the node sizes $m$ satisfy $\sum_{\text{nodes}} m^{3/2} = O(d^{3/2})$.
\end{lemma}
\begin{proof}
Recursively bisect components exceeding size $h$ using Lipton--Tarjan balanced vertex separators of size $O(\sqrt j)$ on $j$-vertex subgraphs, where each child inherits at most $2/3$ of its parent's vertices (bounded degree equates vertex counts and edge-incidence sizes up to constant factors).
Because the subgraphs at any dyadic size scale $[j,2j)$ are vertex-disjoint inside the parent graph, their total size is $O(d)$ and there are $O(d/j)$ nodes at scale $[j,2j)$.
Summing $O((d/j)\sqrt j)=O(d/\sqrt j)$ geometrically over scales $j\ge h$ gives $O(d/\sqrt h)$ separator vertices, and summing $O((d/j)j^{3/2})=O(d\sqrt j)$ over all scales $j\le d$ gives $O(d^{3/2})$.
\end{proof}

\subsection{The small-height regime}\label{sec:low}

We can test whether $H$ is small without knowing $U$ in advance.
Set
\begin{align*}
 &\alpha \defeq \frac{\varepsilon}{100}, &
 &b_0 \defeq \lceil n^{0.49}\rceil + \lceil\log_2(1/\alpha)\rceil^2, &
 &u_0 \defeq 2^{-b_0}.
\end{align*}
Including $\lceil\log_2(1/\alpha)\rceil^2$ in $b_0$ adds only polylogarithmic work in $1/\varepsilon$ while ensuring that whenever the small-height test fails, $\log_2(1/\alpha)\le \sqrt H$ holds throughout all subsequent random-cut regimes.

Construct the full separator recursion tree of \Cref{lem:separator} on $G^*$, taking the separator of each constant-size leaf to be that entire leaf.
At each tree node $\nu_{\mathrm{nd}}$, define its \emph{local event} to hold if the open subgraph inside $\nu_{\mathrm{nd}}$ contains an odd cycle while none of its child subgraphs contains an odd cycle.
Whenever the local event holds at $\nu_{\mathrm{nd}}$, every odd cycle in $\nu_{\mathrm{nd}}$ (and in particular the local canonical cycle of $\nu_{\mathrm{nd}}$) must intersect the node's separator.
Designate the highest-priority separator-incident edge on $\nu_{\mathrm{nd}}$'s local canonical cycle as its unique local owner.
Independently for every separator-incident candidate edge in every node $\nu_{\mathrm{nd}}$, run the probability-scale bypass test of \Cref{sec:test}(2) at bypass scale $u_0$ for that node's local event and local designation.
Let $Z_{\mathrm{sep}}$ be the sum of all returned weights across the tree.
When $Z_{\mathrm{sep}}>0$, elect one node record proportionally to weight and complete all edges outside that node independently from $\mu_{G^*}$.

For any full configuration on $G^*$, let $X_{\mathrm{nd}}$ count the tree nodes whose local event holds, and set $R_{\mathrm{sep}}\defeq Z_{\mathrm{sep}}/X_{\mathrm{nd}}$ (taking $R_{\mathrm{sep}}\defeq 0$ when $Z_{\mathrm{sep}}=0$).
By linearity and exactness of the first-moment measure in \Cref{sec:test}(2), before division by $X_{\mathrm{nd}}$ the elected weighted configuration has expected density $X_{\mathrm{nd}}$ relative to $\mu_{G^*}$.
Since $\{X_{\mathrm{nd}}>0\}=F$ (every configuration in $F$ has at least one minimal tree node containing an odd cycle), dividing by $X_{\mathrm{nd}}$ yields $\E[R_{\mathrm{sep}}]=U$.
Moreover, any two contributing nodes counted by $X_{\mathrm{nd}}$ are ancestor-incomparable in the separator tree, because an odd cycle inside a descendant precludes the local event at every ancestor, and incomparable subgraphs are edge-disjoint.
Thus $\{X_{\mathrm{nd}}\ge j\}$ requires $j$ edge-disjoint odd cycles in $G^*$, so the van den Berg--Kesten inequality gives $\Pr[X_{\mathrm{nd}}\ge j]\le U^j$ for all $j\ge 1$ and $\E[X_{\mathrm{nd}}]\le U/(1-U)$ under $\mu_{G^*}$.
Because $X_{\mathrm{nd}}\ge 1$ whenever $Z_{\mathrm{sep}}>0$, independence of the candidate trials gives
\begin{align*}
 \E[R_{\mathrm{sep}}^2]
 \le \E[Z_{\mathrm{sep}}^2]
 \le (\E[X_{\mathrm{nd}}])^2 + O(u_0+U)\,\E[X_{\mathrm{nd}}].
\end{align*}

To eliminate the factor $(1-U)^{-1}$ when $U$ is near $1$, define a combined single-trial estimator $Y_{\mathrm{low}}$ as follows: first draw two independent product configurations from $\mu_{G^*}$.
If either contains an odd cycle, draw a third independent configuration from $\mu_{G^*}$ and output $\mathbf{1}\{F\}$ on it.
Otherwise, execute the separator experiment above and output $R_{\mathrm{sep}}$.
Both branches have conditional expectation $U$, so $\E[Y_{\mathrm{low}}]=U$, while $(1-U)^2(\E[X_{\mathrm{nd}}])^2\le U^2$ and $(1-U)^2\E[X_{\mathrm{nd}}]\le U(1-U)$ yield
\begin{align*}
 \E[Y_{\mathrm{low}}^2]
 &= \bigl(1-(1-U)^2\bigr)U + (1-U)^2\E[R_{\mathrm{sep}}^2] \\
 &\le 2U^2 + U^2 + O(u_0+U)U(1-U) \\
 &= O\bigl((u_0+U)U\bigr).
\end{align*}
Evaluating $X_{\mathrm{nd}}$ on the single elected configuration takes $\softO(n)$ time by scanning the tree level by level, and running all separator-incident bypass trials costs $\softO(n^{3/2}(1+b_0))=\softO(n^{1.99})$ by \Cref{lem:separator}.

To decide whether to use this small-height estimator, take the median of $O(\log(1/\delta))$ independent constant-size block averages of $Y_{\mathrm{low}}$ and declare success if it exceeds $u_0/2$:
\begin{itemize}
\item For $U\ge u_0$, Chebyshev's inequality gives success probability $\ge 3/4$ per block (for a large constant block size), so the median succeeds with high probability.
\item For $U\le u_0/8$, Markov's inequality bounds each block's success probability by $2U/u_0\le 1/4$, so the median fails with high probability.
\item In the overlap $u_0/8 < U < u_0$, either branch works: on success we have $U>u_0/8$ and hence $\E[Y_{\mathrm{low}}^2]=O(U^2)$ on fresh blocks, whereas on failure we have $U<u_0$, meaning $H>b_0$, which guarantees both $H\ge n^{0.49}$ and $\log_2(1/\alpha)\le \sqrt H$.
\end{itemize}

\section{Random annulus cuts and the large-capacity regime}\label{sec:cuts}

Suppose the small-height test of \Cref{sec:low} failed, so that $H>b_0\ge n^{0.49}$ and $\log_2(1/\alpha)\le \sqrt H$ on valid calibration.
A \emph{cut} of the dual annulus is a simple proper arc joining one puncture boundary to the other.
Each cut recognises a subset of $F$ by inspecting how $C_*$ crosses it.
We first show how to correct for configurations missed by a single cut via truncated geometric cut-recognition trials (\Cref{lem:repeat}), next describe a linear-time stack construction of simple cut arcs at level sets of periodic height functions (\Cref{sec:arcs}), and finally handle the large-capacity regime $C\ge n^{1-\gamma}$ (\Cref{sec:high}).

\subsection{Truncated geometric correction for missed configurations}

Write $\mu=\mu_{G^*}$ for the product measure on $G^*$ and $\mu|_D$ for its restriction to $D$.
Suppose a random cut $\omega$ recognises an event $D_\omega\subseteq F$, and let $p(y)\defeq \Pr_\omega[y\in D_\omega]$ for each configuration $y\in F$.
We never need to compute $p(y)$ explicitly.

\begin{lemma}\label{lem:repeat}
Suppose a random cut $\omega$ satisfies, for every $D\subseteq F$ of mass $\mu(D)\ge \alpha U$,
\begin{align}
 \E_\omega\bigl[\mu(D\cap D_\omega)\bigr] \ge \frac{5}{16}\,\mu(D). \label{eq:captured}
\end{align}
Set $m_0\defeq 2\lceil\log_2(1/\alpha)\rceil$.
Suppose a draw at a random cut $\omega$ produces nonnegative weighted configurations of total weight $W$ satisfying $\E[W^2]=O(U^2)$, such that for every fixed cut $\omega$ their conditional first-moment measure is dominated by $\mu|_{D_\omega}$ with missing mass at most $\alpha U/m_0$.
Then averaging $m_0^2$ independent draws, using at most $m_0$ additional cut-recognition checks per positive draw, produces a block estimator whose expectation lies in $[(1-3\alpha)U,U]$ and whose second moment is $O(U^2)$.
\end{lemma}
\begin{proof}
Whenever $W>0$, elect one configuration $y$ proportionally to weight and assign it the total weight $W$ (preserving the first-moment measure).
Test independent fresh cuts on $y$ until one recognises $y$ or $m_0$ cuts have been tested, let $G\in\{1,\dots,m_0\}$ be the number of cuts tested, and output $WG$ (outputting $0$ when $W=0$).

If the conditional first-moment measure at each cut $\omega$ were $\mu|_{D_\omega}$ with zero deficit, averaging over the initial cut $\omega$ and the follow-up tests would give expected density on $F$ equal to
\begin{align*}
 p(y)\,\E[G\mid y]
 = p(y)\sum_{j=0}^{m_0-1} (1-p(y))^j
 = 1 - (1-p(y))^{m_0}.
\end{align*}
By \eqref{eq:captured}, the subset $\{y\in F : p(y)<5/16\}$ must have $\mu$-mass strictly less than $\alpha U$.
On the remaining configurations where $p(y)\ge 5/16$, the uncaptured fraction is $(1-p(y))^{m_0}\le (11/16)^{m_0}\le \alpha$ since $(11/16)^2<1/2$.
Finally, for each initial cut $\omega$, integrating $\E[G\mid y]\le m_0$ against the missing nonnegative measure of mass $\le \alpha U/m_0$ loses at most a further $\alpha U$ in expectation, placing $\E[WG]$ inside $[(1-3\alpha)U,U]$.
This step explains why domination of the full configuration measure (rather than just scalar expectation) is required even though the final output is a scalar.
Since $G\le m_0$, we have $\E[(WG)^2]\le m_0^2\E[W^2]$, and averaging $m_0^2$ independent copies reduces the variance to $O(U^2)$ and gives second moment $O(U^2)$.
\end{proof}

Crucially, only the fast $\softO(n)$-time cut-recognition check is repeated on the elected configuration $y$.
All connection probability tables and subquadratic draws are executed for the single initial cut $\omega$ alone.

\subsection{Tracing simple cut arcs at regular levels}\label{sec:arcs}

Use the simple primal $s$-$t$ path $P_{st}$ of \Cref{sec:probe} as a branch slit across the dual annulus, indexing lifts of $x\in V^*$ in the universal cyclic cover by $(x,i)$ for $i\in\mathbb Z$.
Traversing an oriented dual edge $e=xy$ changes the sheet index $i$ by its signed crossing $\sigma_e\in\{-1,0,1\}$ with $P_{st}$, so $\sigma_e\bmod 2 = z_e$.
A \emph{periodic height function} of period $P>0$ satisfies $g(x,i)=g(x,0)+iP$ for all $x\in V^*$ and $i\in\mathbb Z$.
Extend $g$ affinely along every lifted edge, and write $\Delta g$ for endpoint height difference along any lifted walk.

Given one or several distinct cut levels modulo $P$, none passing through any vertex height $g(x,0)\bmod P$, mark all crossings of these levels and their $P$-translates along every edge of $G^*$.
In each ordinary (non-puncture) face of $G^*$, treat repeated boundary vertex corners as distinct occurrences, fix a starting corner, and scan the boundary crossings as a walk on the ordered list of lifted levels.
Cancel adjacent opposite steps of the same lifted level using a stack, joining each cancelled pair by a noncrossing chord just inside the remaining face polygon.
Because an ordinary face is a disc whose boundary has zero net period displacement, all crossings around it cancel completely.
Around either puncture face, the boundary displacement is $\pm P$ (the two punctures lie in distinct dual faces because $G^*$ supports an essential cycle).
Performing the same stack cancellations in a collar around the puncture leaves exactly one uncancelled crossing of each prescribed level modulo $P$, all with the same orientation, which we join in cyclic order to the puncture boundary circle.

At each prescribed level, the resulting curves have degree $2$ internally and one endpoint on each puncture boundary.
Discarding any closed loops leaves a single simple proper cut arc joining the two puncture boundaries at each level, whose universal-cover lifts are pairwise disjoint and ordered by level, all computed in linear time in $n$ plus the number of crossings.

\subsection{The large-capacity regime}\label{sec:high}

Assign each dual edge $e\in E^*$ the integer capacity $d_e\defeq \lceil -\log_2 p_e\rceil$ (with $d_e=0$ on the deterministic degree-splitting trees), and let $C$ be the minimum capacity $\sum_{e\in\gamma} d_e$ of a simple essential cycle $\gamma$ in $G^*$.
Opening such a cycle has probability $\prod_{e\in\gamma} p_e \ge 2^{-C}$, so $H\le C$.

For a trial integer period $b\ge 0$, impose on both orientations $xy$ of every edge $e\in E^*$ the difference constraint
\begin{align*}
 g(y,0) - g(x,0) \le d_e - \sigma_e b.
\end{align*}
These constraints are feasible if and only if $b\le C$: any negative-weight directed cycle can be chosen simple, has winding $j\in\{-1,0,1\}$, and thus has reduced weight equal to its capacity minus $jb$, which is $\ge 0$ when $b\le C$ and equals $C-b<0$ on a positively oriented minimum-capacity essential cycle when $b>C$.
Adjoining a super-source with zero-length arcs to $V^*$ yields a single-source shortest-path instance with integer edge weights bounded in magnitude by $\sum_{e\in E^*} d_e = O(N_{\mathrm{in}})$ (since a positive rational of bit length $l$ has $-\log_2 p_e = O(l)$).
Binary search over $b\in[0,\sum_e d_e]$ using Bernstein, Nanongkai, and Wulff-Nilsen~\cite[Theorem~1.1]{BNW25} finds $C$ in expected bit time $\softO(n)$.
At $b=C$, replace $d_e$ by $\min\{d_e,C\}$, preserving feasibility since every essential cycle still has truncated capacity $\ge C$.
The resulting shortest-path distances give an integral periodic height function $g$ of period $C$ with $|\Delta g(e)|\le \min\{d_e,C\}$.

If $C < n^{1-\gamma}$, then $b_0 < H \le C < n^{1-\gamma}$ and we pass to \Cref{sec:chart,sec:geometry}.
Suppose in the remainder of this section that $C\ge n^{1-\gamma}$.
Draw $r\in\{0,\dots,C-1\}$ uniformly at random and construct the cut arc $J$ at level $r+1/2$ via \Cref{sec:arcs}.
Each edge $e$ crosses $J$ at most once (since $|\Delta g(e)|\le C$) and lies on $J$ with probability $|\Delta g(e)|/C \le d_e/C$.
In particular, $J$ avoids all zero-capacity splitting trees.

Set $K_{\mathrm{cap}}\defeq 100\lceil\log_2(n+2)\rceil$, calling edges with $d_e\le K_{\mathrm{cap}}$ \emph{short} and edges with $d_e>K_{\mathrm{cap}}$ \emph{long}, and set $B_{\mathrm{sh}}\defeq \max\{1,\lceil 16 n K_{\mathrm{cap}}/C\rceil\}=\softO(n^\gamma)$.
A cut containing more than $B_{\mathrm{sh}}$ short edges is declared \emph{unusable} ($D_\omega\defeq\varnothing$), which occurs with probability at most $1/16$ by Markov's inequality.
A usable cut recognises a separating configuration ($y\in D_\omega$) if $C_*(y)$ traverses at least one short edge of $J$ or crosses $J$ just once.

\begin{lemma}\label{lem:capture}
For sufficiently large $n$, this random cut satisfies \eqref{eq:captured}.
\end{lemma}
\begin{proof}
Fix $D\subseteq F$ with $\mu(D)\ge \alpha U$.
Let $E_{\mathrm{lg}}$ be the set of long edges ($p_e\le 2^{-K_{\mathrm{cap}}}$) and let $Z_{\mathrm{lg}}\defeq \sum_{e\in E_{\mathrm{lg}}} \mathbf{1}\{e\text{ open}\}\log_2(1/p_e)$.
By independence across $e\in E_{\mathrm{lg}}$,
\begin{align*}
 \log_2 \E\bigl[2^{7 Z_{\mathrm{lg}}/8}\bigr]
 \le (\log_2\mathrm{e})\sum_{e\in E_{\mathrm{lg}}} p_e^{1/8}
 \le 2n\,2^{-K_{\mathrm{cap}}/8}.
\end{align*}
Let $N_{\mathrm{lg}}$ count the open long edges lying on the independent random cut $J$.
For each $e\in E_{\mathrm{lg}}$, we have $\Pr[e\in J]\le d_e/C \le (1+1/K_{\mathrm{cap}})\log_2(1/p_e)/C$.
Using conditional Jensen's inequality on $\E[2^{7Z_{\mathrm{lg}}/8}\mid D]\le \E[2^{7Z_{\mathrm{lg}}/8}]/(\alpha U)$ together with $\log_2(1/\alpha)\le \sqrt H\le \sqrt C$, we obtain
\begin{align*}
 \E[N_{\mathrm{lg}}\mid D]
 \le \frac{1+1/K_{\mathrm{cap}}}{C}\,\E[Z_{\mathrm{lg}}\mid D]
 \le \frac{8(1+1/K_{\mathrm{cap}})}{7C}\bigl(H + \log_2(1/\alpha) + 2n\,2^{-K_{\mathrm{cap}}/8}\bigr)
 \le \frac54
\end{align*}
for large $n$, so $\Pr[N_{\mathrm{lg}}\ge 2\mid D]\le 5/8$ by Markov's inequality.
Because every cut $J$ meets $C_*$ an odd number of times, any usable cut with $N_{\mathrm{lg}}\le 1$ either meets a short edge of $J$ on $C_*$ or crosses $C_*$ once on its sole open long edge, and therefore recognises the configuration.
The failure probability is at most $\frac{1}{16}+\frac{5}{8}=\frac{11}{16}$, leaving recognition probability $\ge \frac{5}{16}$.
\end{proof}

On a usable cut $J$, assign configurations in $D_\omega$ meeting a short cut edge on $C_*$ to the highest-priority such short cut edge (testing each of the $\le B_{\mathrm{sh}}$ short cut edges via \Cref{sec:test}(1) on $G^*$).
The remaining configurations in $D_\omega$ cross $J$ once, on a unique long edge $e_i$ of $J$.
Cut the annulus open along $J$ and delete all edges crossed by $J$ to form a plane disc $D$, where the endpoint pairs $(a_i,b_i)$ of removed long edges $e_i$ appear in matching cyclic boundary order (using half-edge stubs if endpoints coincide), and let $T_i\defeq \Pr_D[a_i\leftrightarrow b_i]$.
Conditioning on $D$, if $r_{\mathrm{sum}}$ is the sum of $p_i$ over long cut edges with connected endpoints in $D$, opening at least one of them creates an odd cycle with probability $\ge 1-\mathrm{e}^{-r_{\mathrm{sum}}}\ge r_{\mathrm{sum}}/(1+r_{\mathrm{sum}})$, and since $r_{\mathrm{sum}}\le \sum_{e\in E_{\mathrm{lg}}} p_e \le n 2^{-K_{\mathrm{cap}}}$, taking expectations gives
\begin{align}
 \sum_i p_i T_i \le \Bigl(1 + \sum_{e\in E_{\mathrm{lg}}} p_e\Bigr) U \le 2U. \label{eq:long}
\end{align}
Compute $t_i\in[T_i,256 T_i]$ simultaneously via \Cref{lem:diagonal}, set $S_{\mathrm{lg}}\defeq \sum_i p_i t_i$, sample $i$ with probability $p_i t_i/S_{\mathrm{lg}}$ (if $S_{\mathrm{lg}}>0$), draw $(W,Y_D)$ for $\{a_i\leftrightarrow b_i\}$ in $D$ via \Cref{thm:stream}, force $e_i$ open, restore all other cut edges independently, and output $(S_{\mathrm{lg}}/t_i)W$ if $e_i$ is the unique crossing of $C_*$ (and $0$ otherwise), achieving missing mass $\le 2\nu U$ and second moment $\le O(S_{\mathrm{lg}})\sum_i p_i T_i^2/t_i = O(U^2)$ by \eqref{eq:long}.

Choosing uniformly among the $B_{\mathrm{sh}}$ short-edge slots and the single long-edge slot, multiplying the weight by $B_{\mathrm{sh}}+1$, and averaging $(B_{\mathrm{sh}}+1)^2$ independent trials on the same cut $J$ gives second moment $O(U^2)$ and deficit $\le 2\nu(B_{\mathrm{sh}}+1)U$.
Setting $\nu=\alpha/(2m_0(B_{\mathrm{sh}}+1))$ and applying \Cref{lem:repeat} yields a block in time $\softO(n^{2-c_0+2\gamma})$.

\section{A periodic height function from path probabilities}\label{sec:chart}

When $n^{0.49}\le H\le C<n^{1-\gamma}$, we construct a periodic height coordinate $f$ around the annulus from \emph{path} connection probabilities in the double cover (\Cref{thm:chart}) in which one complete turn has period $P\in[H-\softO(\sqrt H),H]$ and any open simple path advancing by $z$ in height has probability at most $n^{O(1)}2^{-z}+2^{-3H/2}$.
A separator recursion with \Cref{thm:ordinary}(b) first estimates $H$ within $\softO(\sqrt H)$ and recovers integer sheet displacements to build a coarse periodic potential $g_0$, after which $O(1)$ virtual-source calls to \Cref{thm:ordinary}(a) sharpen the local error from $\softO(\sqrt H)$ down to $O(\log n)$.

Use the slit $P_{st}$, universal-cover lifts $(x,i)$, signed crossings $\sigma_e$, and affine interpolation of \Cref{sec:arcs}, and write $c_e\defeq -\log_2 p_e$ for the unrounded logarithmic cost of edge $e\in E^*$.

\begin{theorem}\label{thm:chart}
Suppose $H=-\log_2 U$ lies between a fixed positive multiple of $n^{0.49}$ and $n^{1-\gamma}$.
With high probability, in expected time $\softO(n^{3/2}\sqrt H + nH)$ we can discard edges of total open probability $2^{-\Omega(H)}U$, leaving all remaining edge costs $c_e=-\log_2 p_e$ of order $O(H)$, and obtain on the remaining instance (still denoting its parameters by $U,H$) a dyadic lower bound $u_{\min}\le U$ with $-\log_2 u_{\min}=O(H)$ and a rational periodic height function $f$ of period $P$ satisfying, for every edge $e$,
\begin{align*}
 H - \softO(\sqrt H) \le P \le H
 \quad\text{and}\quad
 |\Delta f(e)| \le c_e + \frac{1}{n},
\end{align*}
with $\Delta f(e)=0$ on every deterministic edge ($p_e=1$).
Moreover, for every $z\ge 0$, under fresh edge states,
\begin{align}
 \Pr\bigl[\text{some open simple path or simple circuit has } |\Delta f|\ge z\bigr]
 \le n^{O(1)} 2^{-z} + 2^{-3H/2}. \label{eq:ch-arm}
\end{align}
\end{theorem}

\subsection{Winding-number decay in the infinite cyclic cover}

In the infinite cyclic cover of $G^*$ with all lifted copies of every edge mutually independent (an analysis-only device), let $\tau_j(x,y)\defeq \Pr[(x,0)\leftrightarrow (y,j)]$.

\begin{lemma}\label{lem:ch-power}
For every integer $j\in\mathbb Z$ and vertex $x\in V^*$, we have $\tau_j(x,x)\le U^{|j|}$.
\end{lemma}
\begin{proof}
Consider first the independent $k$-sheeted cyclic cover of $G^*$ ($k\ge 1$).
Filling in the two punctures produces a sphere branched $k$-fold over the two primal terminals $s$ and $t$.
By planar duality, the essential-cycle probability in the independent $k$-sheeted dual cover equals the probability $z_{\mathrm{pr}}$ that the lifted terminal fibres above $s$ and $t$ (each wired into a single terminal) are disconnected in the lifted primal graph, where each primal edge has $k$ independent copies permuted transitively by $\mathbb Z/k\mathbb Z$.

We bound $z_{\mathrm{pr}}\le U^k$ by induction on the number of primal edges.
Delete primal loops at the wired source $s$, stopping with $1=U^k$ if $s$ is isolated.
Otherwise select a primal edge $e$ incident to $s$ (surviving in the primal with probability $q_e=1-p_e$), and for $S\subseteq\{1,\dots,k\}$ let $z(S)$ be the lifted primal disconnection probability when precisely the copies of $e$ in $S$ survive.
Conditional on disconnection when $A\cap B$ survive, adding $A\setminus B$ preserves disconnection precisely when their heads avoid the open cluster of $t$, and adding $B\setminus A$ tests avoidance of that \emph{same} cluster.
Conditional positive association for a single conditioned cluster due to van den Berg, H\"aggstr\"om, and Kahn~\cite[Theorems~1.3--1.5]{BHK06} (and monotonicity when the conditioning event has zero probability) gives
\begin{align*}
 z(A)\,z(B) \le z(A\cap B)\,z(A\cup B).
\end{align*}
Form the $k$ cyclic translates $S_0,\dots,S_{k-1}$ of $S$, so that each row and column of the $k\times k$ incidence matrix $\mathbf{1}\{c\in S_r\}$ has $|S|$ ones.
Applying a sorting network of $2$-row comparators $(A,B)\mapsto(A\cap B,A\cup B)$ never decreases the product of $z$-values while sorting each column separately into $k-|S|$ zeros above $|S|$ ones, ending with $k-|S|$ rows equal to $\varnothing$ and $|S|$ rows equal to $\{1,\dots,k\}$:
\begin{align*}
 z(S)^k \le z(\varnothing)^{k-|S|}\,z(\{1,\dots,k\})^{|S|}.
\end{align*}
Applying the inductive hypothesis to deletion ($z(\varnothing)\le U_0^k$) and contraction ($z(\{1,\dots,k\})\le U_1^k$, as contracting all $k$ copies wires the entire head fibre into $s$ and preserves cyclic symmetry) and averaging over $|S|\sim\operatorname{Bin}(k,q_e)$ yields
\begin{align*}
 z_{\mathrm{pr}}
 \le \bigl((1-q_e)z(\varnothing)^{1/k} + q_e z(\{1,\dots,k\})^{1/k}\bigr)^k
 \le \bigl((1-q_e)U_0 + q_e U_1\bigr)^k = U^k.
\end{align*}

Now fix $j\ne 0$ and restrict $\{(x,0)\leftrightarrow (x,j)\}$ in the infinite cover to a finite sheet window of probability $r_0$.
For $m$ large enough, its $m$ translates by multiples of $j$ embed disjointly in the $(m|j|)$-sheeted cyclic cover and concatenate to an essential closed walk of winding $\pm 1$, so Harris's inequality gives $r_0^m\le U^{m|j|}$, and exhausting the infinite cover proves $\tau_j(x,x)\le U^{|j|}$.
\end{proof}

\subsection{Estimating the period and recovering integer displacements}

In the independent double cover $\widetilde G$, let $Q(x,y)$ be the connection probability between two specified sheet lifts and let $d(x,y)\defeq -\log_2 Q(x,y)$, reducing integer lift indices modulo $2$ (by Harris's inequality, $d$ satisfies the triangle inequality).
Two comparisons relate simple physical paths in $G^*$ to the independent covers (and hold in every subgraph):
\begin{enumerate}
\item Because each simple physical path uses at most one copy of any physical edge, splitting shared edge bits into independent sheet copies can only increase the union probability of simple paths (conditioning on all other edges reduces a single physical edge's dependence to a constant or a disjunction of copies).
Thus simple physical paths of displacement $j$ (or parity $j\bmod 2$) have probability at most $\tau_j$ (respectively $Q$, and likewise for simple circuits cut at a specified vertex).
\item Conversely, exploring the physical open component from $(u,0)$ by reading at each newly examined edge the double-cover copy incident to the reached lift projects to $\mu_{G^*}$ and exhausts the lifted open component unless that component contains twin lifts $w^0,w^1$ of some vertex $w\in V^*$.
By \Cref{lem:twin} and a union bound, simple physical paths of parity $p$ from $u$ to $v$ have probability at least $Q((u,0),(v,p))-O(nU)$, and when $Q\gg nU$ some single displacement $j\equiv p\pmod 2$ among the $O(n)$ simple-path displacements has probability at least $Q/n^{O(1)}$.
\end{enumerate}

Apply the full separator recursion of \Cref{lem:separator} to $G^*$, computing double-cover rows from one lift of every node's separator vertices inside that node.
By the first comparison at the highest separator meeting an odd cycle and \Cref{lem:twin}, the largest twin entry lies in $[U/O(n),2U]$.
Doubling $b$ from $\lceil n^{2/5}\rceil$ (capped above $2n^{1-\gamma}$) and estimating all row distances truncated at $8b$ to additive error $\softO(\sqrt b)$ in time $\softO(n^{3/2}\sqrt b)$ via \Cref{thm:ordinary}(b) stops once the smallest estimated twin distance is $\le 2b$, yielding $b/2\le H\le 3b$ and $u_{\min}\defeq 2^{-4b}\le U$.
Delete edges with $c_e>8b$ (total open probability $\le n 2^{-8b}=2^{-\Omega(H)}U$).
If this deletion disconnects $G^*$, make a spanning forest of deleted inter-component bridges deterministically open ($p_e=1$, $c_e=0$), keeping $G^*$ connected while altering no simple cycle.
Recomputing the separator rows on this pruned graph and subtracting $2E_{\mathrm{ch}}$ (where $E_{\mathrm{ch}}=\Theta(\sqrt b\log n)$ absorbs row and comparison errors) from the minimum twin estimate produces an integer $\lambda\in[H-O(E_{\mathrm{ch}}),H]$.

Set $R\defeq \lambda/100$.
In each separator row, retain entries with $\widehat d\le 2R$ and request constraints for entries with $\widehat d\le R$.
By the two comparisons, every retained entry has some displacement $j$ of its parity with $\tau_j\ge 2^{-3R}$, and $j$ is unique because two distinct displacements would concatenate with reversal to give a nonzero return of probability $\ge 2^{-6R}>U^2$, contradicting \Cref{lem:ch-power}.
For the same reason, every edge of cost $\le 3R$ between retained sites respects these displacements, and since paths avoiding nonretained sites and edges of cost $>3R$ lose at most $O(n)(2^{-3R}+2^{-2R+E_{\mathrm{ch}}})\ll 2^{-R-E_{\mathrm{ch}}}/n^{O(1)}$, graph search from each row source recovers the unique displacement $j$ of every requested entry.

Impose $|g_0(y,0)+j\lambda - g_0(x,0)|\le \widehat d + 2E_{\mathrm{ch}}$ on all $\softO(n^{3/2})$ requested entries together with physical edge bounds $|\Delta g_0(e)|\le c_e^+\in[c_e,c_e+1/n]$ ($c_e^+=0$ when $c_e=0$, rounded upwards on a common inverse-polynomial grid).
By Harris's inequality and \Cref{lem:ch-power}, every closed constraint walk of displacement $j$ has upper length $\ge |j|H\ge |j|\lambda$, so there is no negative cycle and~\cite[Theorem~1.1]{BNW25} computes a $\lambda$-periodic height $g_0$ in expected time $\softO(n^{3/2})$.
Splitting any path with $d(x,y)\le R/2$ at its first separator vertex and applying the van den Berg--Kesten inequality to the two requested local arms shows that for $\rho\defeq \lambda/10000$ and some computable $L_{\mathrm{loc}}=O(E_{\mathrm{ch}})$, whenever $|g_0(x)-g_0(y)|\le 5\rho$,
\begin{align}
 |g_0(x)-g_0(y)| \le d(x,y) + L_{\mathrm{loc}}. \label{eq:ch-local}
\end{align}

\subsection{Reducing the local error via virtual spokes}

\begin{proof}[Proof of \Cref{thm:chart}]
Set $\alpha_{\mathrm{sh}}\defeq 1 - 4L_{\mathrm{loc}}/\rho$, $g\defeq \alpha_{\mathrm{sh}} g_0$, and $P\defeq \alpha_{\mathrm{sh}}\lambda \in [H-\softO(\sqrt H),H]$, and define on lifted vertices
\begin{align*}
 \widetilde g(x) \defeq \min_{|g_0(y)-g_0(x)|\le 4\rho} \bigl(g(y) + d(y,x)\bigr),
\end{align*}
which has period $P$.
By \eqref{eq:ch-local}, $g-L_{\mathrm{loc}}\le \widetilde g\le g$, and every candidate $y$ improving upon $g(x)$ satisfies $|g_0(y)-g_0(x)|<\rho$.
Thus whenever $|g_0(x)-g_0(x')|\le \rho$, a minimiser at either endpoint is admissible at the other, so the triangle inequality gives $|\widetilde g(x)-\widetilde g(x')|\le d(x,x')\le c_e$.
On edges with $|\Delta g_0(e)|>\rho$, shrinking by $\alpha_{\mathrm{sh}}$ saved at least $4L_{\mathrm{loc}}$, preserving the physical edge constraints.

Partition one $g_0$-period into $10^4$ intervals of width $\rho$, enlarging each by $\pm\rho$ (width $3\rho<\lambda$, so at most one lift per physical vertex appears and every core-interval vertex has a minimiser inside).
In each nonempty enlarged interval with minimum $g_*$, attach a virtual source to the double cover with independent spokes of open probability $2^{-\lceil g(y)-g_*\rceil}$ to window lifts $y$.
A single best spoke and a union bound over spokes sandwich reachability to each core-interval site $x$ between $2^{g_*-\widetilde g(x)-1}$ and $O(n)2^{g_*-\widetilde g(x)}$ at depth $O(H)$, so \Cref{thm:ordinary}(a) estimates $\widetilde g$ everywhere to additive error $O(\log n)$ in total time $\softO(nH)$.
Using these rounded estimates as source arc lengths in one final $P$-periodic shortest-path computation~\cite[Theorem~1.1]{BNW25} with only the physical edge bounds $c_e^+$ yields $f$ differing from $\widetilde g$ by $O(\log n)$ and satisfying $|\Delta f(e)|\le c_e+1/n$ ($\Delta f(e)=0$ when $p_e=1$).

Finally, along any simple path (or simple circuit), separate individual edges with $|\Delta g_0|\ge \rho/4$ and cut remaining stretches whenever cumulative $|g_0|$-change from the previous cut reaches $\rho/2$.
Each non-individual piece changes $g_0$ by $\le 3\rho/4$, so its open probability for fixed endpoints and displacement is $\le 2^{-|\Delta f|+O(\log n)}$ (as is each separated edge's), while every completed piece or separated edge costs $\ge \rho/4-O(L_{\mathrm{loc}})$ bits.
If there are $\ge 2\times 10^5$ pieces, applying the van den Berg--Kesten inequality to the first $2\times 10^5$ pieces contributes $\le 2^{-3H/2}$ since $\lambda/H\to 1$.
Otherwise there are $O(1)$ pieces (including residuals) with $\sum|\Delta f|\ge z$, contributing $\le n^{O(1)}2^{-z}$ by the van den Berg--Kesten inequality and a polynomial union bound, proving \eqref{eq:ch-arm}.
\end{proof}

\section{Strip-and-disc decomposition at intermediate height}\label{sec:geometry}

We now resolve $n^{0.49}\le H\le C<n^{1-\gamma}$ using the pruned dual multigraph and $P$-periodic height function $f$ of \Cref{thm:chart}.
Cutting the annulus at three parallel level arcs $\tau-a,\tau,\tau+a$ surrounds the central cut $J$ by a thin strip $T$: for a typical offset $\tau$, $C_*$ traverses the cut-open disc $D$ once while confining all its remaining crossings of $J$ to a single small piece of $T$ (\Cref{lem:offset,lem:lists,lem:mass}), where \Cref{lem:join} splices independent disc and strip configurations by retaining one open disc component.

\subsection{Three level arcs, series-chain allocation, and strip separator volume}

Set $a\defeq \lceil n^\chi\rceil$, $\ell\defeq \lceil n^{\chi/2}\rceil$, and $h\defeq \lceil n^{3\chi}\rceil$.
Draw $\tau$ uniformly on a shifted rational grid of $M_{\mathrm{gr}}\defeq \lceil n^6\rceil$ points modulo $P$, choosing the shift inside a gap among the $O(n)$ forbidden vertex residues modulo $P/M_{\mathrm{gr}}$ so that $\tau-a,\tau,\tau+a\pmod P$ avoid all vertex heights.
Construct the three simple cut arcs at $\tau-a,\tau,\tau+a$ via \Cref{sec:arcs} (each edge has $O(1)$ crossings since $|\Delta f(e)|=O(H)$ and $P=\Theta(H)$).
Let $T$ be the closed strip between the outer \emph{rims} $\tau-a$ and $\tau+a$, and let $J$ be the central \emph{cut} at $\tau$.
Distinct lifts of $T$ have disjoint interiors because $2a<P$.

Subdivide every edge where it meets a rim or $J$, placing at each crossing of $J$ two adjacent vertices (one on each bank, both at height $\tau$ in that lift) joined by a deterministically open \emph{cut edge}.
Along an original edge $e$ of cost $c=c_e$ and variation $L_{\mathrm{var}}=|\Delta f(e)|>0$ subdivided at cumulative variations $0=s_0<\dots<s_m=L_{\mathrm{var}}$, set $b_{\mathrm{int}}\defeq \min\{\lfloor c\rfloor,\lfloor L_{\mathrm{var}}\rfloor\}$ and assign sub-piece $j$ independent open probability $2^{-b_j}$ (multiplying one piece by $p_e 2^{b_{\mathrm{int}}}\le 1$), where
\begin{align*}
 b_j \defeq \lfloor b_{\mathrm{int}} s_j/L_{\mathrm{var}}\rfloor - \lfloor b_{\mathrm{int}} s_{j-1}/L_{\mathrm{var}}\rfloor.
\end{align*}
The chain conjunction has open probability $p_e$, telescoping and $L_{\mathrm{var}}\le c+1/n$ ensure every contiguous run costs at least its variation minus $4$ bits (preserving \eqref{eq:ch-arm} up to $n^{O(1)}$ factors across at most two partial end-edges), and placing all non-representative chain fragments ahead of one representative per chain (which keeps $e$'s original Kruskal priority) ensures that $C_*$ expands identically for every realisation with the same original edge conjunctions.

\begin{lemma}\label{lem:volume}
We can compute in $\softO(n)$ time a vertex set $S\subseteq V(T)$ such that every connected component of $T\setminus S$ has $O(h)$ incidences and
\begin{align*}
 \E_\tau[|S|] = O\Bigl(1 + \frac{na}{H\sqrt h}\Bigr).
\end{align*}
\end{lemma}
\begin{proof}
Any portion of an original edge in $T$ containing neither original endpoint runs monotonically from one rim to the other by affine interpolation and forms an isolated constant-size path in $T$ needing no separator vertices.
The remaining size of $T$ is $O(1)$ times the number of original vertices and incidences in $T$.
Greedy circular colouring partitions the $M_{\mathrm{gr}}$ grid centres into $O(1+M_{\mathrm{gr}} a/P)$ classes of circular spacing $>2a$.
Within one class, running the stack cancellation of \Cref{sec:arcs} simultaneously on all levels produces the exact same pairings and arcs as individual triples (since cancelling adjacent opposite crossings of a given level is unaffected by inserting other levels) with pairwise disjoint strip interiors, bounding the expected number of original incidences in $T$ by $O(na/P)=O(na/H)$.
Applying \Cref{lem:separator} with threshold $h$ to the non-isolated components of $T$ yields the bound.
\end{proof}

\subsection{Height variation and localisation of crossings}

Call an offset $\tau$ \emph{good} for an oriented lift of $C_*$ (interpolated on the unsubdivided edges) if no subarc of $C_*$ of length at most one turn drops in $f$ by at least $a$ across a height interval containing a $P$-translate of $\tau$.

\begin{lemma}\label{lem:offset}
Conditional on any $D_0\subseteq F$ of mass $\mu(D_0)\ge \alpha U$ with $\log_2(1/\alpha)\le \sqrt H$, the probability over the configuration and $\tau$ that $\tau$ is bad for $C_*$ is $\softO(H^{-1/2}+1/\ell)=o(1)$.
For a good offset $\tau$, removing $J$ splits $C_*$ into intervals of which \emph{exactly one} travels forward from one lift of $J$ to the next across $D$, while all remaining intervals stay inside a single lifted copy of $T$.
\end{lemma}
\begin{proof}
Along one turn of $C_*$, isolate single steps with $|\Delta f|>2\ell$ and stop remaining stretches whenever cumulative $|f|$-change from the last stop reaches $\ell$.
Let $V_{\mathrm{var}}\ge P$ be the sum of $|\Delta f|$ across these $O(1+V_{\mathrm{var}}/\ell)$ pieces.
Grouping by $\lfloor V_{\mathrm{var}}\rfloor$ and applying \eqref{eq:ch-arm}, the van den Berg--Kesten inequality, and a union bound over piece endpoints and displacements gives
\begin{align*}
 \Pr[F,\ V_{\mathrm{var}}\ge u]
 \le \sum_{j\ge \lfloor u\rfloor} 2^{-j} n^{O(1+j/\ell)}
 \le 2^{-u(1-O(\log n/\ell))+O(\log n)}.
\end{align*}
Setting $\beta_0\defeq \mu(D_0)/U\ge \alpha$, dividing by $\beta_0 U$, and integrating the geometric tail above $H + C'(H\log n/\ell + \log(n/\beta_0))$ yields
\begin{align*}
 \E[V_{\mathrm{var}}-P \mid D_0] \le H - P + O\bigl(H\log n/\ell + \log(n/\beta_0)\bigr).
\end{align*}
Linearly interpolating consecutive stopping heights approximates $f$ along $C_*$ within $6\ell$, has descending height projection modulo $P$ of measure at most $(V_{\mathrm{var}}-P)/2$, and covers an interval of length $\ge a-12\ell$ inside every forbidden drop of $\ge a$.
Enlarging those components by $6\ell$ bounds the conditional probability of a bad grid offset $\tau$ by
\begin{align*}
 O\Bigl(\frac{H-P}{P} + \frac{\log n}{\ell} + \frac{\log(n/\alpha)}{H} + \frac{n}{M_{\mathrm{gr}}}\Bigr)
 = \softO\bigl(H^{-1/2} + 1/\ell\bigr) = o(1).
\end{align*}
On a good offset, each interval of $C_*\setminus J$ stays in one lift of $D$, changing lift index on $J$ by $0$ or $\pm 1$.
An increment of $-1$ would give a forbidden drop of $P\gg a$, and since the changes around $C_*$ sum to $+1$, exactly one interval advances by $+1$ while all others stay on one copy of $J$ and cannot reach a rim $\tau\pm a$ without dropping by $\ge a$ across $\tau$ on one half of that excursion.
\end{proof}

\subsection{Ordering candidate port pairs and bounding proposal mass}

Cycles $C_*$ meeting $S$ are assigned to their highest-priority $S$-incident edge and tested independently via \Cref{sec:test}(2) on the subdivided graph at bypass scale $u_{\min}$ from \Cref{thm:chart}, giving unbiased expectation, second moment $O(U^2)$, and expected work
\begin{align}
 \softO\Bigl(nH + \frac{n^2 a}{\sqrt h}\Bigr) \label{eq:separator-cost}
\end{align}
by \Cref{lem:volume}.
For cycles avoiding $S$, remove $S$ and its incident edges, call the connected support components of $T\setminus S$ the \emph{pieces}, remove the cut edges of $J$ to form the disc $D\setminus S$, and list the surviving left and right cut-edge endpoints $L_i,R_i$ in order along $J$.
Define
\begin{align*}
 \mathcal A_{ij} &\defeq \{L_i\leftrightarrow R_j \text{ in } D\setminus S\}, & A_{ij} &\defeq \Pr[\mathcal A_{ij}], \\
 \mathcal K_{ij} &\defeq \{L_i\leftrightarrow R_j \text{ in } T\setminus S \text{ with cut edges present}\}, & K_{ij} &\defeq \Pr[\mathcal K_{ij}].
\end{align*}

\begin{lemma}\label{lem:lists}
All pairs $(i,j)$ with $A_{ij}K_{ij}>0$ are covered by $O(h)$ lists, each in matching cyclic boundary order around $\partial D$, computable in $\softO(nh)$ time.
\end{lemma}
\begin{proof}
A path in $D\setminus S$ from $L_i$ to $R_j$ must exit the left half of $T$ through the $(\tau-a)$-rim and enter the right half through the $(\tau+a)$-rim, while $\mathcal K_{ij}$ requires $L_i$ and $R_j$ to lie in the same piece of $T\setminus S$ (which therefore joins both rims).
Because rim contacts are distinct degree-$1$ leaves in $T$ and disjoint connected pieces joining opposite rims of a strip cannot interleave their rim contacts by planarity, retained pieces occur in the identical linear order along both sides of $J$.
Ranking retained left ports and right ports separately within each piece ($O(h)$ ranks by \Cref{lem:volume}) and concatenating pairs of fixed rank difference across pieces yields $O(h)$ matching boundary lists.
\end{proof}

\begin{lemma}\label{lem:mass}
For every fixed offset $\tau$, the total proposal mass satisfies
\begin{align*}
 R_{\mathrm{prop}} \defeq \sum_{i,j} A_{ij} K_{ij} = O(h^2 U).
\end{align*}
\end{lemma}
\begin{proof}
By Harris's inequality, $R_{\mathrm{prop}}\le \E[\#\{(i,j):\mathcal A_{ij}\cap\mathcal K_{ij}\}]$.
Joint occurrence $\mathcal A_{ij}\cap\mathcal K_{ij}$ implies $F$ (the two paths differ in displacement by one turn) and produces an open rim-to-rim crossing in $(L_i,R_j)$'s piece.
If at most one piece contributes, the pair count is $O(h^2)$ on $F$ and $0$ off $F$, contributing $O(h^2 U)$.

Suppose two distinct pieces contribute.
Extract a simple odd cycle $C'$ from the first piece's paths (so all $J$-crossings of $C'$ lie in the first piece), and on a simple open rim-to-rim path $\pi$ in the second piece mark its two rim endpoints and every vertex of $\pi\cap C'$.
Some two consecutive marks along $\pi$ lie on opposite sides of $J$, so the subpath $\pi'$ between them crosses $J$ in the second piece and shares no edge with $C'$.
If either mark has height at distance $\ge a/3$ from $\tau$, $\pi'$ is an open path of $|\Delta f|\ge a/3$ edge-disjoint from $C'$.
Otherwise both marks lie on $C'$ within $a/3$ of $\tau$.
Both complementary arcs of $C'$ between them leave the second piece through a rim (having variation $\ge 2a/3$), and closing $\pi'$ with one of those two arcs forms an odd cycle (as the two arcs have opposite parities with $\pi'$), leaving the unused arc edge-disjoint.
In both cases, the van den Berg--Kesten inequality and \eqref{eq:ch-arm} bound the probability of two contributing pieces by $U n^{O(1)}2^{-a/3}$, contributing $O(n^2) U n^{O(1)}2^{-a/3}=o(U)$.
\end{proof}

\subsection{Splicing disc and strip samples and testing fresh offsets}

In a completed configuration $Y$ avoiding $S$, require $C_*(Y)$ to have just one $+1$-turn travelling interval across $D$, no $-1$-turn interval, and all remaining intervals in one copy of $T$ (satisfied on good offsets avoiding $S$ by \Cref{lem:offset}).
Let $C'$ be the open component of the travelling interval in $D\setminus S$, and mark all intervals of $C_*(Y)\setminus J$ belonging to $C'$.
Because unmarked intervals return to their own bank of $J$ while $C_*$ crosses $J$ an odd total number of times, select the first maximal group of cut edges and unmarked intervals between consecutive marked intervals (starting after the travelling interval) that contains an \emph{odd} number of cut edges.
Its endpoints $L_i,R_j$ lie on opposite banks of $J$ inside $C'$, and the group supplies an open path in $T\setminus S$ whose disc edges have no endpoint in $C'$.
Let $D_{ij}$ denote this disjoint ownership event (\Cref{fig:join}).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.94cm,y=.85cm,thick,font=\small]
\draw[figcharcoal] (0,0) rectangle (5.4,3);
\draw[figcharcoal,densely dashed] (2.7,0)--(2.7,3);
\node[above] at (0,3) {$\tau-a$};
\node[above] at (2.7,3) {$J$};
\node[above] at (5.4,3) {$\tau+a$};
\draw[figblue,line width=1.4pt] (0,2.45)--(2.6,2.45) (2.8,.55)--(5.4,.55);
\draw[figrose,line width=1.4pt] (2.6,2.45)--(3.4,2.45) .. controls (4.25,2.45) and (4.25,1.5) .. (3.4,1.5) --(2,1.5) .. controls (1.15,1.5) and (1.15,.55) .. (2,.55)--(2.8,.55);
\fill (2.6,2.45) circle (2.2pt) node[below left] {$L_i$};
\fill (2.8,.55) circle (2.2pt) node[above right] {$R_j$};
\node[below] at (2.7,0) {A crossing of $T$};
\begin{scope}[shift={(7.1,0)}]
\draw[figcharcoal] (0,0) rectangle (5.4,3);
\draw[figcharcoal,densely dashed] (1.3,0)--(1.3,3) (4.1,0)--(4.1,3);
\node[above] at (0,3) {right bank};
\node[above] at (5.4,3) {left bank};
\draw[figblue,line width=1.4pt] (0,.55)--(1.3,.55).. controls (2.65,.55) and (2.75,2.45) ..(4.1,2.45)--(5.4,2.45);
\draw[figrose,line width=1.4pt] (0,2.45).. controls (1.3,2.45) and (1.3,1.5)..(0,1.5) (5.4,1.5)..controls (4.1,1.5) and (4.1,.55)..(5.4,.55);
\fill (0,.55) circle (2.2pt) node[above right] {$R_j$};
\fill (5.4,2.45) circle (2.2pt) node[below left] {$L_i$};
\node[below] at (2.7,0) {The disc $D$};
\end{scope}
\end{tikzpicture}
\caption{A separating cycle crossing the central cut $J$ three times.
Left: inside the strip $T$ between rims $\tau-a$ and $\tau+a$ around $J$ (dashed), the long travelling arc (blue) enters at $R_j$ and leaves at $L_i$, while the short odd-crossing group (rose) joins $L_i$ to $R_j$ inside $T$.
Right: in the cut-open disc $D$ (with dashed rims), the blue travelling path belongs to a single open disc component $C_{Y_D}$, whereas the two rose bank-return arcs avoid $C_{Y_D}$ and are supplied by the independent configuration $Y_{\mathrm{str}}$.}\label{fig:join}
\end{figure}

\begin{lemma}\label{lem:join}
Draw independent product configurations $Y_D$ on $D\setminus S$ and $Y_{\mathrm{str}}$ on the full subdivided graph, let $C_{Y_D}$ be the open component of $L_i$ in $Y_D$, and form $Y$ by keeping from $Y_D$ all edges of $D\setminus S$ incident to $C_{Y_D}$ and taking every other edge state from $Y_{\mathrm{str}}$.
Then $Y$ has the product distribution on the full subdivided graph, and for every nonnegative test $g\ge 0$,
\begin{align*}
 \E\bigl[g(Y)\,\mathbf{1}\{\mathcal A_{ij}(Y_D),\ \mathcal K_{ij}(Y_{\mathrm{str}}),\ D_{ij}(Y)\}\bigr]
 = \E\bigl[g(Y)\,\mathbf{1}\{D_{ij}(Y)\}\bigr].
\end{align*}
\end{lemma}
\begin{proof}
Exploring $C_{Y_D}$ from $L_i$ in $D\setminus S$ reveals precisely the open edges of $C_{Y_D}$ and the closed $(D\setminus S)$-edges leaving $C_{Y_D}$.
Conditional on this exploration all remaining edges are uninspected, so replacing them by independent bits from $Y_{\mathrm{str}}$ preserves the full product distribution while keeping $L_i$'s open component in $D\setminus S$ equal to $C_{Y_D}$.
Whenever $D_{ij}(Y)$ holds, that component is $C'$ and contains $R_j$ (certifying $\mathcal A_{ij}(Y_D)$), while every cut edge and every disc edge of the chosen group lies outside $C'=C_{Y_D}$ and came from $Y_{\mathrm{str}}$ (certifying $\mathcal K_{ij}(Y_{\mathrm{str}})$).
\end{proof}

Obtain $a_{ij}\in[A_{ij},256 A_{ij}]$ in $O(h)$ calls to \Cref{lem:diagonal} via \Cref{lem:lists}, obtain $k_{ij}\in[K_{ij},O(K_{ij})]$ via \Cref{thm:ordinary}(a) in each piece, set $R_0\defeq \sum_{i,j} a_{ij}k_{ij}$, and run \Cref{alg:join} with $\nu=c'\alpha/(m_0 h^2)$.

\begin{algorithm}[tbp]
\caption{One importance-spliced estimate from the disc and strip}\label{alg:join}
\begin{algorithmic}[1]
\Require $D,T,S$, priorities, upper-estimate tables $(a_{ij}),(k_{ij})$ summing to $R_0$, deficit $\nu$
\If{$R_0=0$} \State \Return $0$ \EndIf
\State Choose $(i,j)$ with probability $a_{ij}k_{ij}/R_0$
\State Draw $(V,Y_D)$ for $\mathcal A_{ij}$ in $D\setminus S$ by \Cref{thm:stream} with deficit $\nu$
\State Independently draw $(V',Y_{\mathrm{str}})$ for $\mathcal K_{ij}$ in its piece of $T\setminus S$ by \Cref{thm:ordinary}(a)
\If{$V V' = 0$} \State \Return $0$ \EndIf
\State Complete $Y_{\mathrm{str}}$ independently on the rest of the graph, including edges incident to $S$
\State Find $C_{Y_D}$ in $D\setminus S$ and copy from $Y_D$ to $Y_{\mathrm{str}}$ all $(D\setminus S)$-edges incident to $C_{Y_D}$, forming $Y$
\If{$D_{ij}(Y)$ holds} \State \Return $\bigl(R_0 V V'/(a_{ij}k_{ij}),\ Y\bigr)$ \EndIf
\State \Return $0$
\end{algorithmic}
\end{algorithm}

By \Cref{lem:join,lem:mass}, the first-moment measure of \Cref{alg:join} is dominated by $\sum_{i,j}\mu|_{D_{ij}}$ with missing mass at most $\nu R_{\mathrm{prop}}\le \alpha U/m_0$, while dropping $D_{ij}(Y)$ bounds the second moment by
\begin{align*}
 O(R_0)\sum_{i,j:\,a_{ij}k_{ij}>0} \frac{A_{ij}^2 K_{ij}^2}{a_{ij}k_{ij}}
 \le O(R_0 R_{\mathrm{prop}}) = O(h^4 U^2).
\end{align*}
Average $h^4$ independent trials of \Cref{alg:join} on the fixed tables at offset $\tau$, add the independent $S$-incident estimator, and project subdivided chains back to their conjunctions on $G^*$.
An offset $\tau$ recognises $y\in F$ ($y\in D_\tau$) whenever $C_*(y)$ meets $S$ or satisfies the crossing requirements above while avoiding $S$.
By \Cref{lem:offset}, $D_\tau$ satisfies \eqref{eq:captured}, the combined weighted configuration has second moment $O(U^2)$ and deficit $\le \alpha U/m_0$, and because the fragment priority rule makes the expansion of $C_*(y)$ depend only on original edge conjunctions, testing $y\in D_{\tau'}$ at $m_0$ fresh offsets $\tau'$ in \Cref{lem:repeat} takes $\softO(n)$ time per offset with no new tables.

\section{Complete approximation scheme and bit-complexity analysis}\label{sec:assembly}

The small-height separator test settles $H\le b_0$.
When it fails, the minimum cycle capacity $C$ selects between the capacity-based height cut of \Cref{sec:high} and the path-probability height chart of \Cref{sec:chart,sec:geometry}.
\Cref{alg:main} states one constant-confidence run, and median amplification proves \Cref{thm:main}.

\begin{algorithm}[htbp]
\caption{One constant-confidence estimate of planar two-terminal unreliability}\label{alg:main}
\begin{algorithmic}[1]
\Require Planar multigraph $G=(V,E)$, distinct terminals $s,t$, failure probabilities $(p_e)$, $0<\varepsilon<1/4$
\State Bundle parallel edges, round probabilities, build $G^*$ (\Cref{sec:probe}), returning $0$ or $1$ if deterministic
\State Fix priorities, $\gamma\gets c_0/32$, $\chi\gets \gamma/40$, $\alpha\gets \varepsilon/100$, and $b_0\gets \lceil n^{0.49}\rceil+\lceil\log_2(1/\alpha)\rceil^2$
\If{$n$ is below the fixed asymptotic threshold} \State \Return exact sum over disconnecting configurations \EndIf
\State Run the small-height separator test of \Cref{sec:low} at scale $u_0=2^{-b_0}$
\If{the small-height test passes}
 \State Use fresh independent evaluations of $Y_{\mathrm{low}}$ (\Cref{sec:low}) as blocks
\Else
 \State Compute the minimum simple essential cycle capacity $C$ (\Cref{sec:high})
 \If{$C \ge n^{1-\gamma}$}
    \State Form each block via \Cref{lem:repeat} on the single-level cut estimator of \Cref{sec:high}
 \Else
    \State Compute the pruned graph and periodic height function $f$ of \Cref{thm:chart}
    \State Form each block via \Cref{lem:repeat} on the $S$-sum plus $h^4$-average of \Cref{alg:join} (\Cref{sec:geometry})
 \EndIf
\EndIf
\State \Return the average of $\lceil C_{\mathrm{blk}}/\varepsilon^2\rceil$ independent blocks of the chosen branch
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:main}]
Bounded-size instances after bundling are solved by finite enumeration, allowing $n$ to be assumed larger than any fixed constant required by polynomial-versus-logarithmic comparisons.
The small-height branch costs $\softO(n^{1.99})$ per block (saving $0.01$), while the large-capacity branch $C\ge n^{1-\gamma}$ costs $\softO(n^{2-c_0+2\gamma})$ per block (saving $c_0-2\gamma$).
In the remaining intermediate branch $n^{0.49}\le H\le C<n^{1-\gamma}$, the expected operation counts per block (suppressing $\softO(1)$ factors) are bounded as follows:

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Step in intermediate branch & Expected work & Saving below $2$ \\
\midrule
Height chart (\Cref{thm:chart}) and subdivision & $n^{3/2}\sqrt H + nH + n$ & $\ge \gamma/2 = 20\chi$ \\
Separator-incident tests on $S$ \eqref{eq:separator-cost} & $nH + n^2 a/\sqrt h$ & $\ge \chi/2$ \\
Strip piece tables on $O(nh)$ pairs & $n h^2$ & $1 - 6\chi$ \\
Disc lists and $h^4$ draws (\Cref{thm:stream}) & $(h + h^4)n^{2-c_0}$ & $c_0 - 12\chi$ \\
Strip draws, completions, and $m_0$ cut checks & $h^4(h^2 + n)$ & $\min\{2-18\chi, 1-12\chi\}$ \\
\bottomrule
\end{tabular}
\end{center}

With $\gamma=c_0/32$ and $\chi=\gamma/40=c_0/1280$, every branch saves at least $\min\{0.01,\chi/2\} > c\defeq \chi/16 = c_0/20480$ in the exponent of $n=O(|V|)$.
Because \Cref{lem:repeat} multiplies block work only by $\operatorname{poly}(\log(1/\varepsilon))$, the sole power of $1/\varepsilon$ is the $\lceil C_{\mathrm{blk}}/\varepsilon^2\rceil$ block average.
On valid preliminary data, each idealised block has expectation in $[(1-\varepsilon/8)U, U]$ (absorbing the $2^{-\Omega(H)}U=o(\varepsilon U)$ pruning loss in \Cref{thm:chart}) and second moment $O(U^2)$, so Chebyshev's inequality bounds the idealised estimation error by $\frac12\varepsilon U$ except with probability at most $1/16$ for $C_{\mathrm{blk}}$ large enough.

\emph{Input bundling and floating-point arithmetic.}
We construct a planar embedding of the reduced simple primal graph in $O(|V|)$ time using the algorithm of Chiba, Nishizeki, Abe, and Ozawa~\cite{CNAO85}.
During one $O(N_{\mathrm{in}})$-bit scan of the input rationals, exact $0$ and $1$ values are preserved while for $0<p_e<1$ we approximate $\min\{p_e,1-p_e\}$ within relative error $\varepsilon/(1000|E|)$ (subtracting numerator from denominator during the scan when $p_e$ is close to $1$), storing the smaller probability by an $O(\log((N_{\mathrm{in}}+2)/\varepsilon))$-bit mantissa and signed integer binary exponent and the complementary probability implicitly so gaps near $1$ never expand.
Parallel primal edges are bundled by balanced trees combining $(p,p')\mapsto 1-((1-p)+p(1-p'))$ with $O(\log((N_{\mathrm{in}}+2)/\varepsilon))$ guard bits per operation, keeping total logarithmic distortion across all configurations below $\varepsilon/20$.
Logarithms to fixed precision on $[1,2]$ are evaluated via $2\operatorname{arctanh}((x-1)/(x+1))$.
Exact dyadic arithmetic is used in \Cref{sec:additive,sec:relative}, while elsewhere all quantities combine via positive sums, products, and ratios over exponent magnitudes polynomial in $N_{\mathrm{in}}$ and the work cap $T$.

\emph{Trace coupling, deterministic stopping, and confidence amplification.}
Fix a polynomial operation cap $T=\operatorname{poly}(|V|,\log N_{\mathrm{in}},1/\varepsilon)$ exceeding a large constant multiple of the proved expected work, and allocate coupling and rounding tolerance $\le 1/(1000 T^3)$ per discrete sampling or comparison step along the trace (for instance, sampling $\operatorname{Poi}(\mu_{\mathrm{poi}})$ for $\mu_{\mathrm{poi}}\le 4T$ via unit-rate exponential arrivals evaluated to precision $T^{-10}$ in $O(\log T)$ bits perturbs any of the first $T+1$ comparisons with probability $O(T^{-8})$).
By a union bound over $\le T$ trace operations together with Markov's inequality on the deterministic work cap (returning $0$ on timeout), the executable run diverges from the unrestricted idealised run with probability at most $1/8$, giving single-run failure probability at most $\frac{1}{16}+\frac{1}{8}<1/4$.
Taking the median of $O(\log(1/\delta))$ independent runs achieves failure probability at most $\delta$ in worst-case bit time $\softO(N_{\mathrm{in}}+|V|^{2-c}\varepsilon^{-2}\log(1/\delta))$.
\end{proof}

\end{document}